\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,amssymb,bm,mathrsfs,enumitem}
\usepackage{lmodern,microtype,tikz}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164A66}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Wenbo Li},pdftitle={Strong maximum-norm instability of the Ritz projection in every dimension at least two and every positive polynomial degree}}
\title{\bfseries Strong maximum-norm instability\\
of the Ritz projection in every dimension $d\ge2$\\
and every polynomial degree $k\ge1$}
\newcommand{\leanrepo}{\url{https://github.com/liwenbo92/Ritz-projection-instability}}
\author{Wenbo Li\textsuperscript{1,2}\\[3pt]
  \small\textsuperscript{1}Academy of Mathematics and Systems Science, CAS\\
  \small\textsuperscript{2}State Key Laboratory of Mathematical Sciences\\[1pt]
  \small\href{mailto:liwenbo@lsec.cc.ac.cn}{\texttt{liwenbo@lsec.cc.ac.cn}}}
\date{}
\begin{document}
\maketitle
\vspace{-3em}
\begin{abstract}
For the Dirichlet Laplacian in every dimension $d\ge2$ and every fixed degree $k\ge1$, we construct uniformly shape-regular simplicial meshes on any fixed bounded nonempty open set admitting a fitted affine triangulation. On these meshes the full conforming Ritz projection amplifies nonnegative smooth inputs of maximum norm one by more than any power of the logarithm of the inverse minimum diameter. For any $\Lambda>0$ and $\nu>1$ the meshes can be chosen with $h_{\min}\ge\Lambda h_{\max}^{\nu}$ and $h_{\max}\to0$. In dimensions at least three the input energies can simultaneously tend to zero. On Lipschitz domains we obtain both nested spaces on the exact domain and straight meshes with every boundary vertex on the true boundary. For piecewise smooth boundaries we give higher-order position and normal estimates under a condition on the joins between pieces. The spaces on the approximate domains can be chosen nested after pullback. The instability proof uses the response of a perforated finite element mesh to boundary data and an expanding weighted sum of its child trace maps. In the plane we obtain expansion from a polynomial transport problem. In higher dimensions we use moment identities on three disjoint regions and a determinant estimate.
The mathematical results in this paper were obtained under the help of GPT-6 Astra.
\end{abstract}

\section{Introduction}\label{sec:statement}

\subsection{The Dirichlet problem and the Ritz projection}
Let $\Omega\subset\mathbb R^d$, $d\ge2$, be a bounded nonempty open set. Consider the Poisson problem with homogeneous Dirichlet boundary conditions
\begin{equation}\label{eq:poisson}
 \begin{aligned}
 -\Delta u&=f &&\text{in }\Omega,\\
 u&=0 &&\text{on }\partial\Omega .
 \end{aligned}
\end{equation}
For $f\in H^{-1}(\Omega)$ its weak solution is the unique $u\in H_0^1(\Omega)$ satisfying
\[
 a_\Omega(u,v)=\langle f,v\rangle\qquad(v\in H_0^1(\Omega)),
 \qquad a_D(w,v)=\int_D\nabla w\cdot\nabla v\,dx .
\]
Here $H_0^1(\Omega)$ is the closure of $C_c^\infty(\Omega)$ in $H^1(\Omega)$. This convention also specifies the boundary condition when the boundary is irregular.

For the moment let $\mathcal T_h$ be a conforming affine simplicial mesh of $\Omega$. For a fixed integer $k\ge1$ we use the full conforming space
\[
 V_h=\{v\in H_0^1(\Omega): v|_T\in\mathbb P_k(T)
                 \text{ for each }T\in\mathcal T_h\}.
\]
Here $\mathbb P_k$ denotes the polynomials of total degree at most $k$, and equality on each element is understood almost everywhere. We suppress the fixed degree in the notation for the space and the projection. The Galerkin solution $u_h\in V_h$ satisfies the same variational equation with tests in $V_h$. Thus $u_h=R_hu$, where the \emph{Ritz projection}
$R_h\colon H_0^1(\Omega)\to V_h$ is defined for every $w\in H_0^1(\Omega)$ by
\begin{equation}\label{eq:ritz}
 a_\Omega(R_hw,v_h)=a_\Omega(w,v_h)
 \qquad(v_h\in V_h).
\end{equation}
Poincaré's inequality makes the energy form an inner product equivalent in norm to $H^1$ on $H_0^1(\Omega)$. Orthogonality gives
\[
 \|\nabla(u-u_h)\|_2
 =\inf_{v_h\in V_h}\|\nabla(u-v_h)\|_2 .
\]
How much of this best approximation property survives when the error is measured by its largest value?

\subsection{Maximum-norm error and stability}
All maximum norms below are essential suprema. Put
$E_h(w)=\inf_{v_h\in V_h}\|w-v_h\|_\infty$.
For $w\in H_0^1(\Omega)\cap L^\infty(\Omega)$ the two estimates
\begin{align}
 \|R_hw\|_\infty &\le C_{\rm stab}\|w\|_\infty,\label{eq:stab}\\
 \|w-R_hw\|_\infty &\le C_{\rm best}E_h(w)\label{eq:best}
\end{align}
are equivalent up to an additive one in the constants, which may depend on the mesh. Indeed $R_hv_h=v_h$ gives
\[
 w-R_hw=(I-R_h)(w-v_h).
\]
Taking the infimum gives $C_{\rm best}\le 1+C_{\rm stab}$ for the optimal constants. Conversely, $E_h(w)\le\|w\|_\infty$ and the triangle inequality give $C_{\rm stab}\le1+C_{\rm best}$.

For each element $T$ let $h_T=\operatorname{diam}T$ and let $\rho_T$ denote its inradius. We use
\[
 h_{\max}=\max_{T\in\mathcal T_h} h_T,\qquad
 h_{\min}=\min_{T\in\mathcal T_h} h_T,\qquad
 L_h=1+|\log h_{\min}|.
\]
Lengths are measured in fixed units. Shape regularity means that $h_T/\rho_T$ is uniformly bounded. Quasi-uniformity requires in addition a uniform bound on $h_{\max}/h_{\min}$.

\paragraph{Quasi-uniform meshes.}
The classical estimates distinguish linear elements from higher degrees. On a planar polygon, for example, Schatz \cite[Assumption A.1 and Theorem 2, p.~80]{Schatz} proved, for sufficiently small $h_{\max}$ and functions $w\in H_0^1(\Omega)\cap C(\overline\Omega)$,
\begin{equation}\label{eq:classical}
 \|w-R_hw\|_\infty
 \le C\,E_h(w)
 \begin{cases}
  1+|\log h_{\max}| & k=1,\\
  1 & k\ge2 .
 \end{cases}
\end{equation}
His argument assumes that the triangulations admit a quasi-uniform extension to a larger convex polygon containing $\overline\Omega$ in its interior. For $k=1$, insertion of the nodal interpolant in \eqref{eq:classical} yields, for $u\in W^{2,\infty}(\Omega)\cap H_0^1(\Omega)$,
\begin{equation}\label{eq:smooth}
 \|u-u_h\|_\infty
 \le C h_{\max}^2 (1+|\log h_{\max}|)\|u\|_{W^{2,\infty}(\Omega)} .
\end{equation}
The logarithm is sharp in general. On a uniform family on the unit square, Haverkamp \cite[Sätze 1--3, pp.~395--396]{Haverkamp} constructed, for each mesh size, a $C^2$ function with zero boundary values giving a matching lower bound in terms of its second derivatives. Since $E_h(u)\le C h_{\max}^2 |u|_{W^{2,\infty}}$, the same example forces logarithmic growth of the best approximation constant and hence of the stability constant.

Earlier pointwise estimates include Natterer's $O(h_{\max}^{2-\varepsilon})$ bound at a fixed interior point for the Dirichlet problem on a convex polygon with $f\in L^2$ bounded near that point \cite[p.~68, (1.3)]{Natterer} and Scott's Green function proof of the $h_{\max}^2 (1+|\log h_{\max}|)$ error bound for the piecewise linear approximation of the Neumann problem associated with $-\Delta+1$ on a smooth convex planar domain \cite[Theorems 1 and 2, pp.~683--684]{Scott}. For smooth domains in arbitrary dimension, Schatz and Wahlbin \cite[(1.3), Theorem 5.1 and Section 3]{SW} established maximum-norm quasi-optimality under their quasi-uniform mesh, boundary approximation and space hypotheses. In three-dimensional convex polyhedra, Leykekhman and Li \cite[Assumption (A) and Theorem 5.1]{LL} proved uniform maximum-norm stability for degrees at least two under a quasi-uniform extension hypothesis.

\subsection{What changes under mesh grading?}
Refining near a corner can improve the accuracy of a finite element solution even when the global ratio $h_{\max}/h_{\min}$ becomes large. The location and rate of refinement enter the available estimates. For the Dirichlet problem, Apel, Rösch and Sirch \cite{ARS} obtained an $O(h_{\max}^2 (1+|\log h_{\max}|))$ maximum-norm error bound for linear elements with suitable corner grading and regularity of the data. For a formulation in terms of the Hölder norm of $f$, see \cite[p.~1535, (1.10)]{Li}.

A related stability result is due to Buyang Li \cite[Sections 2.1--2.2, Theorem 2.1]{Li}. On a possibly nonconvex polygon he considers the \emph{Neumann} Ritz projection $R_h^N$, tested against the full $H^1$ finite element space and normalized by $\int_\Omega R_h^N w=\int_\Omega w$. For a corner $z_j$ of interior angle $\theta_j$, the local diameter near $z_j$ satisfies, in fixed units,
\[
 h(x)\asymp h_{\max}\big(|x-z_j|+h_{\max}^{1/\gamma_j}\big)^{1-\gamma_j},
 \qquad 0<\gamma_j\le1,\qquad \gamma_j<\pi/\theta_j .
\]
The mesh is locally quasi-uniform and $h(x)\asymp h_{\max}$ away from the corners. Under these conditions
\[
 \|R_h^N w\|_\infty\le C\|w\|_\infty\begin{cases}1+|\log h_{\max}|& k=1,\\1&k\ge2,\end{cases}
 \quad w\in H^1(\Omega)\cap C(\overline\Omega).
\]
A lower bound on the smallest element alone places no such restriction on where the small elements occur.

\paragraph{An estimate for smooth solutions.}
Rannacher \cite[pp.~289--291, (5) and Definition 2]{Rannacher} states that in two dimensions the linear-element estimate \eqref{eq:smooth} on a convex polygon extends to shape-regular meshes satisfying
\begin{equation}\label{eq:area}
 \min_{T\in\mathcal T_h}|T|\ge c h_{\max}^\alpha
 \qquad\text{for some fixed }\alpha\ge2 .
\end{equation}
Here $|T|$ is area. We read the report's $h$ as the maximum mesh size. Its radii are comparable to our diameters under shape regularity. The report attributes this assertion to the analysis of Schatz and Wahlbin \cite{SW78} and refers to a March 2005 preprint for further results on irregular meshes \cite[p.~291, reference~9]{Rannacher}. The Oberwolfach report is public. To our knowledge the separate preprint, \emph{On the $L^\infty$ stability of the finite element method on irregular meshes}, has not appeared in a journal.

The distinction between \eqref{eq:best} and \eqref{eq:smooth} matters here. The interpolation argument leading to \eqref{eq:smooth} uses an upper bound for $E_h(u)$. Reversing it would require control of derivatives that the maximum norm alone cannot provide. A unit-height smooth bump of width $s\ll h_{\max}$, for example, has best approximation error at most one, while $h_{\max}^2\|u\|_{W^{2,\infty}}$ is of order $(h_{\max}/s)^2$.

\paragraph{The open question.}
To our knowledge, the following Dirichlet stability question has remained open even on a square. For uniformly shape-regular triangulations with arbitrary refinement, does there exist a fixed $p\ge0$ such that
\begin{equation}\label{eq:question}
 \|R_hw\|_\infty\le C L_h^p\|w\|_\infty
 \qquad(w\in H_0^1(\Omega)\cap L^\infty(\Omega))?
\end{equation}
Here $C$ may depend on the domain, degree, length unit and shape bound, but must be independent of the mesh and the input. Using $h_{\min}$ in place of $h_{\max}$ allows the logarithm to account for even the finest scales. We give a negative answer for every fixed degree, even with a polynomial lower bound on $h_{\min}$.

\subsection{Main result}
An affine mesh is \emph{fitted} if its finite simplicial complex has carrier $\overline\Omega$, the interiors of its top-dimensional cells lie in $\Omega$, and $\partial\Omega$ is a union of faces. The unit cube, for instance, admits such a mesh. On a sequence of meshes $\mathcal T_{h_J}$ we write $h_{\min,J}$ and $h_{\max,J}$ for the extreme diameters, so that $L_{h_J}=1+|\log h_{\min,J}|$.

\begin{theorem}[Strong instability]\label{thm:main}
Let $d\ge2$ and $k\ge1$ be integers. Let $\Omega\subset\mathbb R^d$ be a bounded nonempty open set admitting a fitted affine simplicial mesh. There exist a compact set $K\Subset\Omega$ and constants $c>0$, $\gamma>1$, $0<\kappa<\infty$, $0\le C_E<\infty$ such that for every $\Lambda>0$, $\nu>1$ there exist fitted affine meshes $\mathcal T_{h_J}$ and functions $w_J$, $J=1,2,\ldots$, with the following properties. The meshes satisfy
\begin{align}
 &\sup_{J\ge1}\max_{T\in\mathcal T_{h_J}} h_T/\rho_T\le\kappa,
 \qquad h_{\max,J}\longrightarrow0,\label{eq:mesh}\\
 &h_{\min,J}\ge\Lambda h_{\max,J}^\nu,\qquad
 L_{h_J}\le C_{\Lambda,\nu}(1+J).\label{eq:grading}
\end{align}
The inputs and their Ritz projections satisfy
\begin{align}
 &0\le w_J\in C_c^\infty(\Omega),\qquad
 \operatorname{supp}w_J\subset K,\qquad \|w_J\|_\infty=1,\label{eq:positive}\\
 &\|R_{h_J}w_J\|_\infty\ge c\gamma^J.\label{eq:signal}
\end{align}
In particular, the same sequence satisfies
\begin{equation}\label{eq:strong}
 \lim_{J\to\infty}\frac{\|R_{h_J}w_J\|_\infty}{L_{h_J}^p}=+\infty
 \qquad\text{for every }p\in\mathbb R .
\end{equation}
For $d\ge3$ the inputs can simultaneously be chosen with
\begin{equation}\label{eq:small}
 \|\nabla w_J\|_{L^2(\Omega)}\le C_E2^{-J}.
\end{equation}
For every fixed $u\in H^1_0(\Omega)$ both the best approximation error in $H^1(\Omega)$ and $\|u-R_{h_J}u\|_{H^1(\Omega)}$ tend to zero.
\end{theorem}

Throughout, $a\lesssim b$ means $a\le Cb$ with a constant
independent of the running mesh level, and $a\asymp b$ denotes
both inequalities. A structural constant is fixed before the
grading parameters $\Lambda,\nu$.
The constants $c,\gamma,\kappa,C_E$ can depend on $d,k$ and the fixed geometry. The construction allows large shape bounds. We make no assertion at $\nu=1$. The logarithmic constant $C_{\Lambda,\nu}$ may also depend on the two grading parameters. Rescaling lengths by a fixed factor $a>0$ changes $L_h$ by at most $|\log a|$ and replaces $\Lambda$ by $a^{1-\nu}\Lambda$.

To see the strength of \eqref{eq:strong}, observe that \eqref{eq:grading} bounds the denominator by a polynomial in $J$ for $p\ge0$, and by one otherwise. The error has maximum norm at least $c\gamma^J-1$, while $E_{h_J}(w_J)\le1$ by comparison with zero. Hence even an arbitrary fixed logarithmic loss in \eqref{eq:best} cannot restore the estimate.

\paragraph{Lean formalization.}
The complete Lean~4 source code formalizing the results of this paper
is available at
\begin{center}
 \leanrepo
\end{center}
\noindent
The file \texttt{RESULTS.md} links the numbered results to their Lean
declarations. Theorem~\ref{thm:main} corresponds to
\texttt{RitzPk.strongInstability} with the reference length set to one.
Sections~\ref{sec:response}--\ref{sec:assembly} give the mathematical argument.
The geometric extensions and Appendix~\ref{sec:smooth} are separate results.

\paragraph{Two conclusions on the same triangulations.}
Take $k=1$ on the unit square. Since $|T|\ge c h_T^2$ under shape regularity, \eqref{eq:grading} implies \eqref{eq:area} with $\alpha=2\nu$. Thus the counterexamples meet the polynomial size condition for any prescribed $\alpha>2$. They rule out the extension of \eqref{eq:classical} to this class, even with any fixed power of $L_h$.

At the same time, the smooth-solution bound \eqref{eq:smooth} holds on these triangulations. In Appendix~\ref{sec:smooth} we prove, for every shape-regular affine triangulation of a convex polygon and $k=1$,
\[
 \|u-R_hu\|_\infty
 \le C h_{\max}^2L_h\|D^2u\|_\infty .
\]
Under \eqref{eq:area} the logarithm is bounded by a constant times $(1+|\log h_{\max}|)$. This proves the planar shape-regular assertion about \eqref{eq:smooth} in Rannacher's report. It also pinpoints why a smooth-solution estimate cannot settle the stability question.
The dimension restriction is essential. Theorem~\ref{corner:main}
gives a counterexample to this smooth-solution bound on every
cube $(0,1)^d$ with $d\ge3$, even with $L_h$ replaced by $L_h^p$
for an arbitrary fixed $p$.

\paragraph{Which domain and which spaces?}
The following guide records which spaces can be compared directly.
All the constructions listed here retain the growth in \eqref{eq:signal}
and the grading in \eqref{eq:grading}. In each row the energy form
is integrated on the actual computational domain.
\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.27\linewidth}p{.45\linewidth}l@{}}
\hline
Domain & Geometric or space property & Result\\
\hline
Exact, fixed maps & Nested spaces, affine interior cells
 & Thm.~\ref{thm:layer}\\
Exact, updated maps & Nested after transport, $C^m$ maps
 & Thm.~\ref{thm:transport}\\
Fitted at boundary nodes & Position and normal error bounds
 & Thm.~\ref{thm:poly}\\
Lipschitz boundary & Fitted nodes, $O(h_{\max})$ position error
 & Thm.~\ref{thm:straight}\\
Piecewise smooth & Fitted seams, higher-order accuracy
 & Thm.~\ref{thm:mixed}\\
Strictly inside & Nested domains, zero extension
 & Thms.~\ref{thm:exhaust}, \ref{thm:inner}\\
\hline
\end{tabular}
\end{center}
In the two boundary constructions of Theorems~\ref{thm:straight}
and~\ref{thm:mixed}, the full spaces lifted to $\Omega$ are nested
and dense in $H_0^1(\Omega)$.
For an already prescribed mesh, Appendix~\ref{sec:host} explains
when changing just one interior element suffices.

\subsection{Outline of the paper}
The construction starts inside one element. We prescribe boundary values on a region containing several smaller copies of itself, minimize energy, and record the traces on the copies. The total weighted energy of these traces contracts. The key to the counterexample is that a signed sum of the trace maps can nevertheless have an eigenvalue of modulus greater than one.

Section~\ref{sec:response} turns this spectral property into a lower bound for the Ritz projection by testing against smooth functions supported in successive generations of copies. Sections~\ref{sec:plane} and~\ref{sec:limit} construct the two planar copies and prove expansion by analyzing a limiting polynomial transport problem. Section~\ref{sec:higher} gives a different construction in dimensions three and higher, where moment cancellation and a determinant estimate produce expansion. Section~\ref{sec:assembly} inserts a single finite construction into each background mesh and proves Theorem~\ref{thm:main}. Section~\ref{sec:consequences} treats nested meshes and fixed inputs.

Sections~\ref{sec:exact}--\ref{sec:inner} address exact curved domains,
polynomial boundary interpolation and inner approximations in turn.
Section~\ref{sec:conclusion} summarizes the main result.
Appendix~\ref{sec:smooth} proves the planar smooth-solution estimate
and constructs its higher-dimensional counterexample.
Appendices~\ref{sec:charts} and~\ref{sec:background} give the flow
coordinates and the affine insertion argument.
Appendix~\ref{sec:host} treats prescribed maps and available mesh
sizes. Appendix~\ref{sec:criteria} gives further tests for approximation
and explains the role of the available boundary scales.
Appendices~\ref{sec:fitgeometry} and~\ref{sec:fitrefine} construct
the fitted boundary meshes and the nested reference refinements
used in Section~\ref{sec:polynomial}.
\section{From expanding traces to a large Ritz value}\label{sec:response}
The argument is local. First we compute the least energy needed
to extend a boundary trace through a finite number of generations.
Next we turn that extension into a test against the global Ritz
projection. The last step chooses smooth data for which the test
is large. Only this last step requires a spectral assumption.

\subsection{A finite mesh with holes}
Let $P$ be a bounded connected polyhedral open set with Lipschitz boundary, with finitely many disjoint closed copies $F_i(\overline P)$ in its interior. Each $F_i$ is a Euclidean similarity of ratio $0<t_i<1$. Put
\[
 \mathcal F=P\setminus\bigcup_i F_i(\overline P),\qquad r_i=t_i^{d-2}.
\]
We use connected frames $\mathcal F$ with conforming triangulations. The root mesh on $\partial P$ is copied exactly onto each child boundary. A \emph{cap} is a fixed triangulation filling $P$ with that boundary mesh. A collar fills the region between $\partial P$ and the boundary of an enclosing simplex $Q$, matching the root and leaving the outer facets of $Q$ whole. We may first construct a collar up to a homothetic simplex $Q'$ strictly inside $Q$, allowing subdivisions on $\partial Q'$. Indeed, the region between two homothetic simplices splits radially into convex frusta over the facets. Triangulate the lateral faces in order of dimension, coning from relative interior points whenever a face needs filling. The prescribed inner triangulation and whole outer faces are left intact. The same coning fills the frusta.

On each of these meshes take all continuous piecewise $\mathbb P_k$ functions. Write $X$ for the root trace space and $E=X/\mathbb R$, the quotient by the constant functions. We denote the class of a trace $g$ by $[g]$. The trace maps $\tau_{\partial},\tau_i$ to the root and child boundaries take values in $X$ after pullback. All trace data can be prescribed simultaneously by the degree-$k$ barycentric nodes. Indeed the lattice is unisolvent by restriction to facets and division by the product of the barycentric coordinates for a polynomial vanishing there, followed by induction on the interior lattice. Choose a linear section $\iota:E\to X$. For a positive semidefinite form $A$ on $E$, define
\begin{equation}\label{eq:response}
 \Phi(A)(x)=\min_{\tau_{\partial}U=\iota x}
 \left\{ a_{\mathcal F}(U,U)+\sum_i r_i A([\tau_i U])\right\}.
\end{equation}
We write $A(x)=A(x,x)$ and use two arguments for the polarization. The bare gradient form is positive definite on the space of functions with zero outer trace by connectedness. Thus the minimizer is unique, linear in $x$, and continuous in $A$ by inversion of a positive definite matrix. Changing the representative adds the same constant everywhere. In particular each child's constant relative to the root remains a variable of the minimization.

\paragraph{Pairing with a minimizer.}
We will use the same observation for mesh energies here and for
an integral over trajectories in Section~\ref{sec:limit}.
Let $a$ be a symmetric nonnegative bilinear form on a real vector
space and $L$ a linear map. Suppose the minimum
$A(x)=\min_{Lu=x}a(u,u)$ is attained for each $x$ in the range of $L$.
If $u_x$ attains it, then
\begin{equation}\label{eq:minpair}
 \begin{aligned}
 a(u_x,v)&=A(x,Lv) &&\text{for every }v,\\
 a(v,v)-A(x)&=a(v-u_x,v-u_x) &&\text{if }Lv=x.
 \end{aligned}
\end{equation}
Indeed $u_x$ is orthogonal to $\ker L$ by first variation.
Hence $u_x+t u_y$ is also orthogonal to $\ker L$ and minimizes
at $x+t y$ by nonnegativity. The pairing $a(u_x,u_y)$ is independent
of the chosen lifts since minimizers for the same data differ by
a kernel element. It is therefore bilinear in $x,y$ and polarizes $A$. Subtract $u_{Lv}$ from an arbitrary $v$
to get the first identity. The second follows by expansion.

\begin{lemma}[Stationary response and finite fillings]\label{lem:cap}
There is a positive definite fixed point $S$ of $\Phi$. Let $U_*x$ denote the minimizer in \eqref{eq:response} for $A=S$ and $T_i x=[\tau_i U_*x]$. For some $0<\theta<1$,
\begin{equation}\label{eq:contract}
 \sum_i r_i S(T_i x)\le\theta S(x).
\end{equation}
Let $S_{\rm cap}$ be the response of the cap, obtained by minimizing its energy at fixed root. Put $S_D=\Phi^D(S_{\rm cap})$. Then $S_D\to S$. Fill $D$ generations of frames by the actual caps at depth $D$. Let $v_D(x)$ minimize on this mesh and let $u_D(x)$ use the stationary minimizer at every frame and cap minimizers at the leaves. Both have root $\iota x$. There exists $C_{\rm cap}\ge1$ independent of $D$ such that
\begin{equation}\label{eq:field}
 S_D\le C_{\rm cap} S,\qquad
 \|\nabla(u_D(x)-v_D(x))\|_2^2\le C_{\rm cap}\theta^D S(x).
\end{equation}
\end{lemma}
\begin{proof}
The map is monotone, with lower bound $\Phi(0)>0$ and a common upper bound given by a lift with all child traces zero. Iteration from zero increases to a fixed point by finite dimensionality and continuity. Choose $\theta$ so $\Phi(0)\ge(1-\theta)S$. Subtracting the bare energy at the stationary minimizer yields \eqref{eq:contract}. As an infimum of affine functions the response is concave, so for $0\le a\le1$,
$\Phi(aS)\ge [1-(1-a)\theta]S$. Hence $\Phi^D(S_{\rm cap})\ge(1-\theta^D)S$.

Energy under similarity scales by $r_i$. At every gluing restore the full trace by adding its missing constant to the entire child field. Successive minimization therefore gives precisely $S_D$. Take $S_{\rm cap}\le C_{\rm cap} S$. With terminal load $S$ the stationary field has energy including this load equal to $S(x)$, of which at most $\theta^D S(x)$ is terminal by iteration of \eqref{eq:contract}. Replacing the load by actual cap minimizers gives energy at most $[1+(C_{\rm cap}-1)\theta^D]S(x)$. Subtract the lower bound for $S_D$. By \eqref{eq:minpair} with $L$ the root trace modulo constants,
the excess is the squared gradient distance. A constant shift
restores the chosen representative without changing any energy.
\end{proof}

\subsection{Testing against the entire finite element space}
Extend $v_D(x)$ across the collar by a fixed linear lift of $\iota x$ with zero outer trace. Denote the result by $Z_Dx$. For every continuous piecewise $\mathbb P_k$ function $v$ on the filled simplex, including those with nonzero outer trace,
\begin{equation}\label{eq:react}
 |a_Q(v,Z_Dx)|\le C_R\|v\|_{L^\infty(Q)}\|x\|_S,\qquad \|x\|_S=S(x)^{1/2}.
\end{equation}
Indeed, with $y=[v|_{\partial P}]$, the pairing on $P$ is
$S_D(x,y)$ by \eqref{eq:minpair}. By \eqref{eq:field} its modulus
is at most $C_{\rm cap}\|x\|_S\|y\|_S$. On the fixed boundary mesh,
$\|y\|_S\lesssim\|v\|_{L^\infty(Q)}$. The collar pairing satisfies
the same bound by finite dimensionality on its fixed mesh, even for
arbitrary data on $\partial Q$.

For $f\in H^1(Q)$ define $(\mathcal A_D f)(x)=a_Q(f,Z_Dx)$.
Use $\|\cdot\|_{S,*}$ for the dual norm induced by $\|\cdot\|_S$.
When $Q$ is an interior part of a larger mesh of $\Omega$,
the zero extension of $Z_Dx$ belongs to the full Dirichlet space. A global Sobolev finite element function restricts to a continuous piecewise polynomial there. Indeed the two polynomial traces agree across each internal facet by Sobolev conformity, and the incident simplices at a lower face connect through facets in its star inside the simplex. Thus for every $w\in H_0^1(\Omega)$ the Ritz identity and \eqref{eq:react} give
\begin{equation}\label{eq:local}
 C_R\|R_hw\|_\infty\ge \|\mathcal A_D(w|_Q)\|_{S,*}.
\end{equation}
This estimate applies after any similarity placement of $Q$ with the input pulled back on the right. The common factor from the two gradient pairings cancels.

\subsection{A criterion for strong instability}
\begin{proposition}\label{prop:criterion}
Suppose that for real $|\beta_i|\le1$, $\max_i|\beta_i|=1$,
\begin{equation}\label{eq:seed}
 M=\sum_i r_i\beta_i T_i,\qquad
 \rho(M)>1,\qquad \sum_i r_i|\beta_i|t_i\le1 .
\end{equation}
For each $J\ge1$ a filling of depth $D_J=2(D_0+bJ)$ admits a nonnegative $\widehat w_J\in C_c^\infty(Q)$ of maximum norm one such that
\[
 \|\mathcal A_{D_J}\widehat w_J\|_{S,*}\ge c_0\gamma^J,\qquad
 \|\nabla \widehat w_J\|_2\le C_0 B^J,\qquad B^2=\sum_i r_i\beta_i^2
\]
for constants $\gamma>1$, $c_0,C_0>0$. All elements have uniformly bounded shape and diameter at least $a_0\rho_0^J$ for some $a_0>0$, $0<\rho_0<1$.
\end{proposition}
\begin{proof}
Choose a complex eigenvector $x$ of $M$ of Hermitian $S$-norm one, with eigenvalue $\lambda$, $|\lambda|=\gamma>1$. We claim that some nonnegative real $\psi\in C_c^\infty(\mathcal F)$, $\|\psi\|_\infty=1$, satisfies
\[
 \ell(y)=a_{\mathcal F}(\psi,U_*y),\qquad |\ell_{\mathbb C}(x)|=c_\psi>0.
\]
Indeed, on any connected triangulated open set, a continuous
piecewise polynomial that pairs to zero in gradient energy with
every nonnegative smooth compactly supported test is a single
harmonic polynomial. To see this, write any real test as a difference
of two such tests by adding a large smooth cutoff. Weak harmonicity
gives harmonicity on each cell and matching normal derivatives on
interior facets by integration by parts. Across a facet the difference
of the two polynomials has zero value and first normal derivative.
The Laplace equation gives all higher normal derivatives recursively,
so the polynomials agree. Perturbing paths off the codimension-two
skeleton gives facet connectivity.

If the claim failed, applying this argument to the real and imaginary
parts would give $U_*x=p$ for one complex harmonic polynomial $p$.
The polynomial $\lambda p-\sum_i r_i\beta_i p\circ F_i$ has constant boundary value by the trace eigenrelation and is harmonic by similarity. Dirichlet uniqueness makes it constant throughout $P$. Taking gradient maxima yields
$\gamma\max_{\overline P}|\nabla p|\le\sum_i r_i|\beta_i|t_i\max_{\overline P}|\nabla p|$, impossible since $x\ne0$.

For each word $w=i_1\ldots i_J$ let $F_w=F_{i_1}\circ\cdots\circ F_{i_J}$, $\beta_w=\prod_j\beta_{i_j}$ and $\psi_w=\psi\circ F_w^{-1}$ extended by zero. For $D>J$ the signed sum $g_J=\sum_{|w|=J}\beta_w\psi_w$ satisfies
\[
 \|\nabla g_J\|_2^2=B^{2J}\|\nabla\psi\|_2^2,\qquad
 a_P(g_J,u_D(y))=\ell(M^Jy).
\]
The supports are disjoint and the transfer on the word is $T_{i_J}\cdots T_{i_1}$. Summing over all ordered words gives the power without commuting any factors. Writing $x=x_1+\mathrm i x_2$ gives $\|x_1\|_S^2+\|x_2\|_S^2=1$. Thus the squared modulus obtained by evaluating any real functional at $x$ is bounded by its squared dual norm. Evaluation at $x$ and \eqref{eq:field} now give
\[
 \|\mathcal A_D g_J\|_{S,*}\ge c_\psi\gamma^J-
 \sqrt{C_{\rm cap}}\|\nabla\psi\|_2 B^J\theta^{D/2}.
\]
Choose integers $b\ge2$, $D_0\ge1$ with $B\theta^b\le\gamma$ and $\sqrt{C_{\rm cap}}\|\nabla\psi\|_2\theta^{D_0}\le c_\psi/2$.

For $D=D_J$ this gives a lower bound of $c_\psi\gamma^J/2$. There is a coefficient of modulus one by repetition of a maximizing letter. Let $\eta_0$ be its sign. Both $V=\sum|\beta_w|\psi_w$ and $U=\sum_{\eta_0\beta_w>0}|\beta_w|\psi_w$ have maximum norm one and gradient norm at most that of $g_J$. Since $g_J=\eta_0(2U-V)$, one has response norm at least $c_\psi\gamma^J/6$. In particular we may take $c_0=c_\psi/12$ and use this function for $\widehat w_J$. Finally every element is similar to one of finitely many fixed elements and its scale is at least $(\min_i t_i)^{D_J}$. This proves the geometric bounds.
\end{proof}

Why does the contraction \eqref{eq:contract} allow expansion?
It bounds a sum of \emph{squares}, whereas the test collects a
signed sum of traces. Cauchy--Schwarz gives only
\[
 \|Mx\|_S^2\le
 \Big(\sum_i r_i\beta_i^2\Big)\sum_i r_i S(T_i x)
 \le B^2\theta S(x).
\]
In the plane we take $B^2=2$ and prove expansion by computing
the trace of $M$. In higher dimensions we take $B^2=3$ and
estimate a determinant instead. The two constructions are independent.
\section{A planar frame with two children}\label{sec:plane}

The first child nearly fills a quadrilateral. The narrow region around it
transmits a small change in the boundary data. At one corner a second,
much smaller copy receives this change. We shall compute both transfers
to first order in the width of the surrounding bands. The key feature is
that, after subtracting an affine function, the data reaching the second
copy depend to first order on a single scalar.

\subsection{The parent and the two similarities}

Take \(0<\alpha<1/3\), put \(\delta=1-\alpha\), and choose in order
\(0<u<1/8\) and small positive \(\eta,\zeta,\varepsilon\).
Here \(u\) sets the short edge length, \(\eta\) controls the
shape of the receiver, \(\zeta\) opens a gap around its child,
and \(\varepsilon\) sets the width of the bands. We first let
\(\varepsilon\) tend to zero with the other parameters fixed.
Section~\ref{sec:limit} explains how to choose a single positive
set of parameters from these limits.

Set \(s=(1-u)/3\). The parent \(P_u\) has vertices in cyclic order
\[
 a=(1,0),\quad r=(0,s+u),\quad v=(0,s),\quad p=(u,s).
\]
The two triangles \(arp,rvp\) fill it and give an ordinary cap. Each
edge carries one polynomial. Write \(X\) for the continuous trace space
and \(E=X/\mathbb R\). For \(x\in X\), denote its traces on \(rv,ra,pa,vp\),
parametrized from first to second vertex on \([0,1]\), by \(F,U,V,p_B\),
respectively. Fix the representative by \(F(\alpha)=0\). The remaining
coordinates are
\begin{align*}
 q&=U-V\in(1-t)\mathbb P_{k-1},\qquad
 c=U-F(0)\in t\mathbb P_{k-1},\\
 \widetilde b&=p_B-(1-t)F(1)-t(F(0)-q(0))\in t(1-t)\mathbb P_{k-2}.
\end{align*}
They enforce precisely the four corner matches. Thus \(\dim E=4k-1\),
with \(\mathbb P_{-1}=0\).

We use \(F_i\) for similarities and the unsubscripted \(F\) for the trace on \(rv\). Let \(O=v+u\delta(\eta,1-\eta)\), \(\lambda_v=\delta(1+\eta)/2\).
The central child is the image under
\(F_0(z)=O+(1-\varepsilon)(z-O)\). Write \(C_i=F_0(i)\) for
\(i=a,r,v,p\). The four determinants
\(\det(i-O,j-i)\), for successive cyclic pairs \(ij\), are
\begin{gather*}
 u\{\alpha+\delta\eta(1-s-u)\},\qquad u^2\delta\eta,\qquad
 u^2\delta(1-\eta),\\
 u(1-u)\{2/3-\alpha-2\delta\eta/3\}.
\end{gather*}
These are positive. The four successive angles at \(O\) therefore lie
in \((0,\pi)\) and sum to \(2\pi\), the only possible positive multiple
below \(4\pi\). The four radial trapezoids \(ijC_jC_i\) fill the band
between the two boundaries without overlaps.

Split each trapezoid along \(jC_i\). In the two trapezoids meeting \(v\)
insert the points
\[
 E_v^+=(v+C_v)/2+\varepsilon\lambda_v(p-v),\qquad
 E_v^-=(v+C_v)/2+\varepsilon\lambda_v(r-v).
\]
Their barycentric coordinates in \(vpC_v\) and \(vC_vC_r\) are, respectively,
\[
 (\tfrac12-\varepsilon\lambda_v,\varepsilon\lambda_v,\tfrac12),\qquad
 \left(\tfrac12,\tfrac12-\frac{\varepsilon\lambda_v}{1-\varepsilon},
             \frac{\varepsilon\lambda_v}{1-\varepsilon}\right).
\]
They are interior for small \(\varepsilon\). Cone each triangle from its
new point and remove the two triangles incident to \(vC_v\). We call
their union the receiver. The remaining band has ten triangles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.22,every node/.style={font=\small,inner sep=2pt}]
 \coordinate (a) at (3,0); \coordinate (r) at (3,3);
 \coordinate (v) at (0,3); \coordinate (p) at (0,0);
 \coordinate (ca) at (2.2,.8); \coordinate (cr) at (2.2,2.2);
 \coordinate (cv) at (.8,2.2); \coordinate (cp) at (.8,.8);
 \coordinate (em) at (.8,2.6); \coordinate (ep) at (.4,2.2);
 \fill[blue!13] (ca)--(cr)--(cv)--(cp)--cycle;
 \fill[orange!28] (cv)--(em)--(v)--(ep)--cycle;
 \draw[gray] (a)--(ca)--(r)--(cr)--(v) (p)--(cv) (p)--(cp)--(a)
 (cr)--(em) (p)--(ep);
 \draw[thick] (a)--(r)--(v)--(p)--cycle (ca)--(cr)--(cv)--(cp)--cycle
 (cv)--(em)--(v)--(ep)--cycle;
 \node[below] at (a) {\(a\)}; \node[above] at (r) {\(r\)};
 \node[above] at (v) {\(v\)}; \node[below] at (p) {\(p\)};
 \node[below right] at (cv) {\(C_v\)};
 \node[above] at (.94,3.02) {\(E_v^-\)};
 \draw[thin] (.94,3.02)--(em);
 \node[left] at (0,2.05) {\(E_v^+\)};
 \draw[thin] (0,2.05)--(ep);
 \node at (1.55,1.38) {\(F_0(P_u)\)};
 \begin{scope}[xshift=47mm]
  \coordinate (q0) at (3,0); \coordinate (q1) at (3,3);
  \coordinate (q2) at (0,3); \coordinate (q3) at (0,0);
  \coordinate (q4) at (2.4,1.2); \coordinate (q5) at (1.18,1.76);
  \coordinate (q6) at (1,.95); \coordinate (q7) at (1.65,1.13);
  \fill[orange!28] (q0)--(q1)--(q2)--(q3)--cycle;
  \fill[blue!13] (q4)--(q5)--(q6)--(q7)--cycle;
  \draw[gray] (q0)--(q4)--(q1) (q5)--(q2)--(q4) (q2)--(q6)--(q3)--(q7)--(q0);
  \draw[thick] (q0)--(q1)--(q2)--(q3)--cycle (q4)--(q5)--(q6)--(q7)--cycle;
  \node[below] at (q0) {\(0=A\)}; \node[above] at (q1) {\(1=N\)};
  \node[above] at (q2) {\(2=C\)}; \node[below] at (q3) {\(3=B\)};
  \node at (2.62,1.17) {4}; \node at (1.35,2.26) {5};
  \node at (.8,1.05) {6}; \node at (1.73,.81) {7};
 \end{scope}
\end{tikzpicture}
\caption{Incidence diagrams of the bands and the enlarged receiver.
The two blue regions are the children. The drawing records adjacency only.
The actual parent is nonconvex and the receiver is rotated on insertion.}
\label{fig:receiver}
\end{figure}

In separate receiver coordinates the outer vertices numbered \(0,1,2,3\)
are
\[
 A=(1,0),\quad N=(1+3\eta/2,-\eta/2),\quad C=(2\eta,1),
 \quad B=(\eta/2,-\eta/2).
\]
Let \(\bar z_\eta\) be the arithmetic mean of the images of \(a,r,v,p\)
under \(G_\eta\), where
\begin{equation}\label{eq:receivermap}
 G_\eta(z)=(1-2\eta)z+(11\eta/4,-\eta/4),\qquad
 G_{\eta,\zeta}(z)=(1-\zeta)G_\eta(z)+\zeta\bar z_\eta.
\end{equation}
Number the images under \(G_{\eta,\zeta}\) of \(a,r,v,p\) by \(4,5,6,7\).
Use the oriented triangles
\begin{equation}\label{eq:receiver}
 (4,1,2),\ (3,0,7),\ (3,7,6),\ (2,3,6),\
 (2,6,5),\ (4,2,5),\ (0,4,7),\ (0,1,4).
\end{equation}
For the first six, direct evaluation of the determinants at \(\zeta=0\)
gives in order
\begin{gather*}
 \frac{\eta(1+\eta)}2,\quad
 \frac{(1+\eta)[4(1-u)+\eta(8u-11)]}{12},\quad
 \frac{u(1-2\eta)[4(1-u)+\eta(8u-5)]}{12},\\
 \frac{\eta[7+2u+\eta(7-4u)]}4,\quad
 \frac{3\eta u(1-2\eta)}4,\quad
 \frac{(1-2\eta)[4(1-u)+\eta(5u+4)]}6.
\end{gather*}
The last two at positive gap are
\(\zeta u(1-\zeta)(1-2\eta)^2(1-u)/12\) and
\(\zeta\eta u(1-2\eta)/8\). Thus all eight are positive for small
\(\eta\) followed by small \(\zeta\).

To prove embedding, fill the child temporarily with \((4,5,7),(5,6,7)\).
The list gives opposite orientations along every interior edge,
circular links at the four interior vertices and interval links at the
boundary vertices. The outer boundary is simple and positive since
\(ANC,ACB\) have determinants \(\eta(1+\eta),1-\eta^2\) and lie
on opposite sides of \(AC\). Off the images of the edges the sum
of the triangle winding numbers equals the winding number of this
boundary by cancellation. Thus multiplicity is one inside and zero
outside. Moreover every neighborhood of an interior point maps onto
a neighborhood of its image. Along an edge the incident triangles
lie on opposite sides, and at an interior vertex the rays in its link
turn through a positive multiple of \(2\pi\) in steps strictly between
zero and \(\pi\). Any second preimage would therefore give points of
multiplicity at least two off the edges, by taking disjoint neighborhoods
and using nearby triangle interiors. Boundary injectivity handles a pair
of boundary points. Compactness now gives exact coverage, with the child
strictly inside.

The similarity
\[
 \Psi(z)=C_v+\varepsilon J_{\alpha,u}(z-A),\qquad
 J_{\alpha,u}=\frac{u\delta}{2}
 \begin{pmatrix}-1&-1\\1&-1\end{pmatrix}
\]
maps \(A,N,C,B\) to \(C_v,E_v^-,v,E_v^+\). Inserting the eight
triangles via \(\Psi\) gives the promised eighteen triangles, with
\(F_1=\Psi\circ G_{\eta,\zeta}\). The two ratios satisfy
\[
 t_0=1-\varepsilon,\qquad
 t_1=\varepsilon u\delta(1-2\eta)(1-\zeta)/\sqrt2,\qquad
 t_0+t_1<1.
\]
Both energy weights are one. All parent and child edges are whole.
For the collar, first fill the missing triangle \(vap\) to complete
the triangle \(arv\). Indeed \(p\) lies strictly inside \(arv\), since
its height \(s\) at abscissa \(u\) lies strictly between
\(s(1-u)\) and \((s+u)(1-u)\). Dilate \(arv\) by four about
its centroid to obtain \(Q\). Split each of the three trapezoids
between the triangles by a diagonal. This gives a seven-triangle
collar with no new vertices on either boundary.

\subsection{Normal energy of a polynomial strip}

Use material coordinates \((t,y)\in[0,1]^2\), split along \(y=1-t\).
We allow one refinement, joining the midpoint of a vertical side to
the opposite vertex of its triangle. The diagonal stays whole.
For continuous piecewise \(\mathbb P_k\) fields \(W\) with bottom and
top traces \(0,b(t)\), respectively, the minimum of \(\int W_y^2\) is
\begin{equation}\label{eq:stripnorm}
 N_k(b)=\int_0^1 b^2\,dt+
 \frac{k+1}{k(2k+1)\binom{2k}{k}^2}([t^k]b)^2.
\end{equation}
The minimizing side traces are \(yb(0),yb(1)\).

Indeed, let \(l(t)\) be the diagonal trace. Since \(l(0)=b(0)\)
and \(l(1)=0\), the two mean slopes
\(a_-=l/(1-t),\,a_+=(b-l)/t\) have degree at most \(k-1\).
Writing \(p_*=a_+-a_-\), we have \(a_-=b-tp_*\),
\(a_+=b+(1-t)p_*\), and \([t^{k-1}]p_*=[t^k]b\).
For each vertical fibre Cauchy--Schwarz gives the lower bound
\[
 (1-t)a_-^2+ta_+^2=b^2+t(1-t)p_*^2.
\]
Conversely, for any such \(p_*\in\mathbb P_{k-1}\) the fields
\(ya_-\) below the diagonal and \(b+(y-1)a_+\) above it are admissible
and attain this bound, including after the indicated refinement.
To minimize the last term, let \(m=k-1\), \(f=t^k(1-t)^k\).
Integration by parts \(m\) times shows that \(f^{(m)}/(t(1-t))\)
is orthogonal in weight \(t(1-t)\) to all lower degrees. Its leading
coefficient is \(a_m=(-1)^m(2k)!/(k+1)!\), so its monic version
has squared norm
\[
 \frac{(-1)^m m!}{a_m}\int_0^1 f\,dt
 =\frac{(k-1)!(k+1)!(k!)^2}{(2k)!(2k+1)!}.
\]
This proves \eqref{eq:stripnorm}. Reversing \(t\) reflects the diagonal
and leaves the form invariant.

Write \(N_k(\cdot,\cdot)\) for the polarized form. With the shifted
Legendre polynomial \(\widehat P_k=(d/dt)^k[t^k(t-1)^k]/k!\), set
\[
 D_k=k(k+1),\qquad \sigma=(-1)^{k+1},\qquad K_1=t\widehat P_k',
 \qquad K_0=\sigma(1-t)\widehat P_k',\qquad \phi=K_0/D_k .
\]
Then
\begin{equation}\label{eq:stripend}
 N_k(b,K_i)=b(i),\qquad K_i(i)=D_k,\qquad K_i(1-i)=0
 \quad(i=0,1).
\end{equation}
For \(K_1\) take \(W=0\) below the diagonal and
\(W=(y+t-1)\widehat P_k'\) above it. Pairing its normal derivative with
that of any admissible field of datum \(b\) gives
\(\int_0^1(b-l)\widehat P_k'=b(1)\) by integration by parts and Legendre
orthogonality, which follows from the displayed derivative formula.
This pairing vanishes on homogeneous variations, proving minimality.
Equation~\eqref{eq:minpair} now identifies the pairing with \(N_k(b,K_1)\).
Reflection gives the other endpoint and expansion at \(t=1\) yields
\(\widehat P_k'(1)=D_k\).

\subsection{The full first variation in width}

In this subsection \(S\) is any positive semidefinite form on \(E\),
used for both children. Denote the resulting response by
\(\Phi_\varepsilon(S)\). On the edge \(x_0+te\), let \(n_e\) be the
outward unit normal, \(p_e(t)\) the trace of \(x\), and put
\[
 a_e=\frac{(O-x_0)\cdot e}{|e|^2},\qquad
 \ell_e=\frac{|\det(x_0-O,e)|}{|e|^2},\qquad
 O-x_0=a_e e-\ell_e|e|n_e .
\]
The absolute value is important on \(ra\), whose direction reverses
the cyclic orientation. For a trace velocity \(\dot x\in X\), with edge restrictions \(\dot x_e\), put
\begin{equation}\label{eq:bandH}
 \mathcal E_{u,\eta}(x,\dot x)=\sum_e
 \left\{\ell_e\int_0^1(p_e')^2\,dt+
   \ell_e^{-1} N_k\big(\dot x_e+(t-a_e)p_e'\big)\right\}.
\end{equation}
Fix \(u,\eta,\zeta\) in the order and ranges specified above.
For \(S\) in any compact subset of the positive semidefinite cone
we claim, uniformly in \(S\) as \(\varepsilon\downarrow0\),
\begin{equation}\label{eq:bandexp}
 \Phi_\varepsilon(S)([x])=S([x])+
 \varepsilon\min_{\dot x\in X}
 \{\mathcal E_{u,\eta}(x,\dot x)+2S([x],[\dot x])\}
 +O(\varepsilon^2)\|[x]\|^2.
\end{equation}
Let \(\dot x_S\) denote the unique minimizing velocity. The minimum includes
the common constant of \(\dot x\).

To verify the claim, map the strip piecewise affinely to the band by
\[
 x_0+(t+\varepsilon \xi_e(t,y))e-\varepsilon y\ell_e|e|n_e .
\]
Here \(\xi_e=0\) on the bottom, \(\xi_e=a_e-t\) on the top and
\(\xi_e=y(a_e-t_0)\) on an ordinary side \(t=t_0\).
The two sides meeting the receiver are modified by
\[
 \xi_B(0,y)=ya_B+\lambda_v\chi(y),\qquad
 \xi_F(1,y)=y(a_F-1)-\lambda_v\chi(y),
\]
where \(\chi\) is the linear hat at \(1/2\) vanishing at both endpoints.
These vertex prescriptions give exactly the triangulation above with the
reflected diagonal for \(U\). The tangential Jacobian \(1+\varepsilon \xi_{e,t}\)
is positive for small width.

A conforming lift of \(x\) is \(p_e(t)\) on each strip and \(x(v)\)
throughout the receiver. Write the general field on each strip as
\(p_e+\varepsilon V_e\) and the central trace as \(x+\varepsilon\dot x\).
Suppressing edge subscripts, the exact strip energy divided by
\(\varepsilon\) is
\[
 \int_{[0,1]^2}\left\{
 \frac{\ell(p'+\varepsilon V_t)^2}{1+\varepsilon \xi_t}
 +\frac{1+\varepsilon \xi_t}{\ell}
 \left(V_y-\frac{\xi_y(p'+\varepsilon V_t)}{1+\varepsilon \xi_t}\right)^2
 \right\}\,dt\,dy .
\]
The deviation \(\tau_{\rm rec} V\) on the outer boundary of the receiver is supplied by the two modified
sides. For any such trace minimize on all eight triangles with child
load \(S\), writing the minimum as \(\mathcal C_S(\tau_{\rm rec} V)\). All continuous piecewise polynomial
traces of degree at most \(k\) extend by nodal interpolation. The bare energy is positive
definite on fields with zero outer data by connectedness, even with
the relative child constant free. Hence the minimizing field and its
trace depend continuously on \(S\) with bounded operator norms on our
compact set. By similarity invariance and invariance under addition of
constants, the extra terms in the objective after subtracting \(S([x])\)
and dividing by \(\varepsilon\) are precisely
\[
 2S([x],[\dot x])+\varepsilon S([\dot x])+\varepsilon\mathcal C_S(\tau_{\rm rec} V).
\]

At zero width \(W_e=V_e-\xi_ep_e'\) is piecewise \(\mathbb P_k\) and
has traces \(0,\dot x_e+(t-a_e)p_e'\). Its normal energy therefore gives
the second term of \eqref{eq:bandH}. These separate strip minima can be
attained together. On an ordinary side the optimal deviation is
\(V_e(t_0,y)=y \dot x_e(t_0)\), which agrees across the radial interfaces.
On the receiver boundary its trace is affine on each edge, with values
in order \(A,N,C,B\)
\begin{equation}\label{eq:cornerplane}
 \left(\dot x(v),\ \tfrac12 \dot x(v)-\lambda_v F'(1),\
 0,\ \tfrac12\dot x(v)+\lambda_v p_B'(0)\right).
\end{equation}
This supplies compatible data for the receiver.

Finally the homogeneous quadratic part at width zero on the band
variables is positive definite. A zero normal derivative forces a single
polynomial in \(t\) throughout each strip, since every interior edge
projects onto an interval of positive length. The zero bottom trace forces this polynomial to vanish. Thus the homogeneous matrix at zero is
invertible and independent of \(S\). All entries of the divided problem
vary by \(O(\varepsilon)\) uniformly on the indicated compact set, by
the explicit formulas. Matrix inversion gives an \(O(\varepsilon)\|[x]\|\)
change in the entire minimizing deviation and an
\(O(\varepsilon)\|[x]\|^2\) change in the divided minimum. This proves
\eqref{eq:bandexp} and controls both child traces to second order in
the original variables. All these error constants may depend on
\(u,\eta,\zeta\).

\subsection{The scalar sent to the second child}

Now take \(S\) to be the actual stationary response for this geometry.
For every affine function \(l\) it satisfies
\[
 S([l],[b])=\int_{\partial P_u} b\,\partial_n l\qquad (b\in X).
\]
Indeed, on each finite filling the affine function minimizes for
its trace. Pair it with any lift of \(b\) in \eqref{eq:minpair}
and integrate by parts. Lemma~\ref{lem:cap} gives the identity
in the limit. On the receiver the resulting child flux cancels
the inner boundary term, so the affine field is stationary and
hence the unique minimizer for its outer trace.

Define \(G_vx\in\mathbb R^2\) by its scalar products with the independent
vectors \(p-v,v-r\), namely \(p_B'(0),F'(1)\), respectively. With
\(\dot x=\dot x_S\), define
\begin{equation}\label{eq:sourcec}
 \mathcal R_S(x)=\dot x(v)-(O-v)\cdot G_vx
 =\dot x_F(1)+\delta(1-\eta)F'(1)-\delta\eta p_B'(0).
\end{equation}
The receiver solution with piecewise linear outer values
\(g=(0,1/2,1,1/2)\) at \(A,N,C,B\) has child trace class
\(\kappa_S\in E\), pulled back by \(G_{\eta,\zeta}\).
Define \(C_{\rm aff}x\) as the trace class on \(P_u\) of
\[
 z\longmapsto (1-\zeta)(1-2\eta)(G_vx)\cdot J_{\alpha,u}z .
\]
Both \(C_{\rm aff}\) and \(\mathcal R_S\) annihilate constants and thus act on \(E\). The full transfer maps satisfy in operator norm
\begin{equation}\label{eq:transferplane}
 \begin{aligned}
 T_0[x]&=[x]+\varepsilon[\dot x_S]+O(\varepsilon^2)\|[x]\|,\\
 T_1[x]&=\varepsilon\big(C_{\rm aff}x-\kappa_S \mathcal R_S(x)\big)
             +O(\varepsilon^2)\|[x]\|.
 \end{aligned}
\end{equation}
Indeed, subtract \(x(v)+(G_vx)\cdot(X-v)\) at physical position \(X\).
Its first-order corner values are \eqref{eq:cornerplane} with \(\dot x(v)\)
replaced by \((O-v)\cdot G_vx\). The difference is \(\mathcal R_S(x)(1-g)\),
giving the minus sign in the quotient. The trace bounds just proved
control the remainder whenever the stationary loads lie in the indicated
compact set. Since \(G_v\) recovers the gradient of every affine function,
cyclicity for rectangular products gives
\[
 \operatorname{tr} C_{\rm aff}
 =(1-\zeta)(1-2\eta)\operatorname{tr} J_{\alpha,u}
 =-u\delta(1-\zeta)(1-2\eta).
\]
\section{Expansion in the plane}\label{sec:limit}

\begin{proposition}\label{prop:plane}
For each $k\ge1$ some strictly positive choice of the parameters in Section~\ref{sec:plane} satisfies \eqref{eq:seed} with $M=T_0+\sigma T_1$, $\sigma=(-1)^{k+1}$.
\end{proposition}

We prove the proposition by making $\operatorname{tr}(I-M)$ negative. The sign comes from the last term in \eqref{eq:transferplane}. It requires only one column of a limiting quadratic form, although we need bounds on the entire form to take the limit.

\subsection{A uniform bound before passage to the limit}
Choose $0<\alpha<1/3$ so small that
\begin{equation}\label{eq:alpha}
 \sigma K_1'(t)\ge D_k/2\qquad (0\le t\le\alpha).
\end{equation}
This is possible by \eqref{eq:stripend} since $K_1'(0)=\widehat P_k'(0)=\sigma D_k$.
Let $u\downarrow0$, $\eta/u\to0$. The gap $\zeta$ and width $\varepsilon$ will be chosen successively at each $u,\eta$. Use normalized coordinates
\[
 z=\mathcal D_u[x]=(F,q,c,b),\qquad b=\sqrt u\,\widetilde b,\qquad
 \widehat S(z)=uS(\mathcal D_u^{-1}z).
\]
Here $\mathcal D_u$ is the coordinate isomorphism on $E$, and $\widehat S$ is the rescaled stationary response. Its dependence on $\eta,\zeta,\varepsilon$ is suppressed. Norms on the fixed coefficient spaces are Euclidean.

On the four edges we use subscripts $F,U,V,B$ in the order $rv,ra,pa,vp$. In \eqref{eq:bandexp} use $\dot z=\mathcal D_u[\dot x]$ and take the free variables to be $v_0=(\dot q,\dot c,\dot b)$ in the polynomial spaces determined by the endpoint conditions and the entire polynomial
$w=\dot x_F+(t-\alpha-\delta\eta)F'$. Then
\begin{align*}
 \dot x_F(\alpha)&=w(\alpha)+\delta\eta F'(\alpha),\\
 \dot F&=-(t-\alpha)F'+\delta\eta(F'-F'(\alpha))+w-w(\alpha),\\
 \dot x_U&=\dot c+\dot x_F(0),\qquad \dot x_V=\dot x_U-\dot q,\\
 \dot x_B&=(1-t)\dot x_F(1)+t(\dot x_F(0)-\dot q(0))+u^{-1/2}\dot b .
\end{align*}
In particular $\dot x_F(\alpha)$ need not vanish, even though $\dot F(\alpha)=0$. For a rescaled comparison form $\widetilde S$ the expression to be minimized is
\begin{equation}\label{eq:pre}
 u \mathcal E_{u,\eta}(x,\dot x)+2\widetilde S(z,\dot z)
 =\frac{u}{\delta\eta}N_k(w)+\mathcal Q_{u,\eta,\widetilde S}(z,v_0,w).
\end{equation}
The coefficients of $\mathcal Q$ have finite limits whenever $\widetilde S$ converges. To see this, write
\[
 f=\dot q+tq',\quad g_0=\dot c+tc'+\alpha F'(0),\quad
 A_0=\frac{10}{9\alpha},\qquad B_0=\frac{10}{9(2/3-\alpha)} .
\]
At $\eta=0$ the relative heights of the long edges $\ell_U,\ell_V$ are $\alpha u/(1+(s+u)^2)$ and $9u(2/3-\alpha)/(10(1-u))$, respectively, with changes $O(u\eta)$, and $a_U,a_V=O(u)$. Thus $u/\ell_U\to A_0$, $u/\ell_V\to B_0$. The mismatches on the two long edges tend to $g_0+w(0)$ and $g_0+w(0)-f$. On $B$ we have $\ell_B=\delta(1-\eta)$, $a_B=\delta\eta$, and on $F$ we have $\ell_F=\delta\eta$. Substitution into \eqref{eq:bandH} leaves, at $w=0$, the limiting running cost
\begin{equation}\label{eq:cost}
 Q=A_0 N_k(g_0)+B_0 N_k(g_0-f)
       +\delta\int_0^1(b')^2\,dt+\delta^{-1}N_k(\dot b+tb').
\end{equation}
For general $w$ only the indicated mismatches on the two long edges change in this cost. The term $2\widetilde S(z,\dot z)$ is added separately.

Use the trial $w=0$, $v_0=-(q,c,b)$. Its generator tends to a stable matrix $A_{\rm tr}$, since the $F$ block has eigenvectors $(t-\alpha)^j$ with eigenvalues $-j$, $1\le j\le k$. Its normalized running cost is bounded by $C|z|^2$ by the coefficient calculation. In a fixed eigenbasis for $A_{\rm tr}$ the squared coefficient norm has derivative at most minus twice that norm squared along the limiting trial. By equivalence of norms, a sufficiently large positive multiple $\overline S$ of this quadratic form gives
\[
 u\mathcal E_{u,\eta}(x,\dot x)+2\overline S(z,\dot z)\le -|z|^2
\]
along the trial for all sufficiently small $u,\eta$. For fixed $u,\eta,\zeta$, use the minimizing strips for this velocity and extend their data to the receiver with constant child trace by nodal interpolation. The receiver energy is $O(\varepsilon^2)|z|^2$ with a constant allowed to depend on this triple. The central load has the exact quadratic expansion used in \eqref{eq:bandexp}. Thus for $A([x])=\overline S(\mathcal D_u[x])/u$ and small positive $\varepsilon$ we have $\Phi_\varepsilon(A)\le A$. Iteration from zero proves
\begin{equation}\label{eq:compact}
 0\le \widehat S\le\overline S.
\end{equation}
This order of argument gives a compact interval on which to apply the expansions to the unknown stationary response.

\subsection{The limiting minimization}
Take $u_j\downarrow0$, $\eta_j/u_j\le1/j$. We impose additional
conditions on $\eta_j$ and $\zeta_j$ in the receiver estimate below.
The last parameter chosen is always $\varepsilon_j$. For each
fixed triple the expansions of Section~\ref{sec:plane} are uniform
for loads whose rescalings satisfy \eqref{eq:compact}. Choose
$0<\varepsilon_j\le1/j$ small enough to ensure that bound and the
following error estimates.
\begin{itemize}[nosep]
\item After multiplication by $u_j/\varepsilon_j$, the remainder
in \eqref{eq:bandexp} is bounded by $|z|^2/j$.
\item After conjugation by $\mathcal D_{u_j}$ and division by
$\varepsilon_j$, the transfer remainders have operator norm
at most $1/j$. Require also the corner error bound \eqref{eq:finitecut}.
\end{itemize}
For the second assertion we first bound the errors in the minimizing
deviations and their traces uniformly. The identification of the
affine part in \eqref{eq:transferplane} is used only at the stationary
load. The constants may grow with $j$ before the width is chosen.

Write $\widehat S_j$ for the resulting rescaled stationary response and take a subsequence $\widehat S_j\to \widehat S_\infty$. By stationarity the minimum of \eqref{eq:pre} with $\widetilde S=\widehat S_j$ has absolute value at most $|z|^2/j$. The limiting quadratic part in $v_0$ is
\[
 A_0 N_k(\dot c)+B_0 N_k(\dot c-\dot q)+\delta^{-1}N_k(\dot b),
\]
which is positive definite. Boundedness of all other coefficients outside the penalty and Young's inequality give a lower bound
\[
 c_1|v_0|^2+(c_2u_j/\eta_j-C)|w|^2-C|z|^2
\]
with $c_1,c_2>0$. Consequently the minimizing controls satisfy
\begin{equation}\label{eq:control}
 |v_0|^2+(u_j/\eta_j)|w|^2\le C|z|^2.
\end{equation}
At each fixed $z$, comparison with any $v_0,w=0$ gives a nonnegative limiting expression. Conversely take a converging subsequence of minimizing controls there and drop the nonnegative penalty. Since $w\to0$, the limit attains a value at most zero. Thus
\begin{equation}\label{eq:bellman}
 \min_{v_0}\{Q+2\widehat S_\infty(z,\dot z)\}=0,\qquad
 \dot F=-(t-\alpha)F'.
\end{equation}

Dots now denote differentiation in time $\tau$. We claim that $\widehat S_\infty$ is the minimum of $\int_0^\infty Q\,d\tau$ over $C^1$ trajectories with given initial state, satisfying the displayed dynamics, whose states and velocities decay exponentially. The minimizing controls in \eqref{eq:bellman} are linear. On a complex eigenvector of the resulting generator with exponent $\lambda$ the Hermitian extensions satisfy $Q+2\operatorname{Re}(\lambda) \widehat S_\infty=0$. If $\operatorname{Re}\lambda\ge0$, the characteristic equation gives $F=0$, and $Q=0$ forces $b=0$, $f=g_0=0$. The equations $\lambda q=-tq'$, $\lambda c=-tc'$ leave only possible constants, killed by $q(1)=c(0)=0$. Hence the minimizing flow is exponentially stable. Integration of $Q+\frac{d}{d\tau}\widehat S_\infty\ge0$, with equality along that flow, proves the claim.

\subsection{A mixed entry with a prescribed sign}
Put $C_0=A_0+B_0$, $\vartheta=B_0/C_0=3\alpha/2$, $m=A_0 B_0/C_0=5/3$, and $\omega=\sqrt{1-\vartheta}$. The long part of \eqref{eq:cost} equals $C_0N_k(g_0-\vartheta f)+mN_k(f)$.
For $a=(1-t)p$, $\deg p\le k-1$, set
\[
 \mathcal J(a)=\int_0^1\frac{a^2}{1-t}\,dt,\qquad
 \mathcal L a=ta'+a/(1-t)=(1-t)(p+tp').
\]
Since $2ta'p+p^2=[t(1-t)p^2]'$ and addition of $p$ leaves the top coefficient unchanged,
\[
 N_k(\dot a+ta')+\frac{d}{d\tau}\mathcal J(a)
 = N_k(\dot a+\mathcal L a).
\]
Applying this to $q,b$ and integrating gives
\begin{equation}\label{eq:floor}
 \widehat S_\infty(z)\ge m\mathcal J(q)+\delta^{-1}\mathcal J(b).
\end{equation}

For trajectories with $F=b=0$ put $\xi(\tau)=q(\tau,0)$, $\kappa_0=(B_0\omega-m)/D_k$. Since $N_k(p,\phi)=p(0)/D_k$ for every $p\in\mathbb P_k$ and $g_0(0)=0$, expansion gives
\begin{align}
 Q+\frac{d}{d\tau}\{m\mathcal J(q)+\kappa_0 \xi^2\}
 &=mN_k\big(\dot q+\mathcal L q-(1-\omega)\xi\phi\big)\notag\\
 &\quad+C_0N_k(g_0-\vartheta f-\vartheta\omega \xi\phi).\label{eq:squares}
\end{align}
Indeed the terms linear in $\dot \xi$ on the right after subtracting $Q+\frac d{d\tau}m\mathcal J(q)$ have coefficient $2\kappa_0 \xi$, and the $\xi^2$ terms cancel by $m=B_0\omega^2$.

Both squares vanish along an admissible path from arbitrary $q_0,c_0$. Set $\xi(\tau)=q_0(0)e^{-\omega\tau}$, solve $\dot q=(1-\omega)\xi\phi-\mathcal L q$, and then solve $\dot c=\vartheta f+\vartheta\omega \xi\phi-tc'$. Since $\phi(0)=1$ and $\phi(1)=0$, the first equation preserves
$q(\tau,1)=0$ and the discrepancy $e=q(\tau,0)-\xi(\tau)$ solves
$\dot e=-e$ with $e(0)=0$. Thus $f(\tau,0)=-\omega\xi(\tau)$,
so the second equation preserves $c(\tau,0)=0$.
The homogeneous generators are diagonal on $(1-t)t^{j-1}$ for
$q$ and $t^j$ for $c$, with eigenvalues $-j$, $1\le j\le k$.
Solving the equations in this order gives exponential decay.

This path minimizes the full cost for its initial state.
Indeed, the $F$ equation in \eqref{eq:bellman} is autonomous, so
every competitor starting at $F=0$ has $F=0$ throughout. The
$b$ terms in \eqref{eq:cost} are independent and nonnegative,
and vanish for $b=0$. Integration of \eqref{eq:squares} now proves
minimality, since the endpoint term vanishes at infinity.

To compute the mixed value we need only one test path. For any
$F$ with $F(\alpha)=0$, take
\[
 y(\tau)=(F_\tau,0,0,0),\qquad
 F_\tau(t)=F\big(\alpha+e^{-\tau}(t-\alpha)\big).
\]
This solves the transport equation and decays exponentially,
as is clear on the basis $(t-\alpha)^j$, $1\le j\le k$.
Apply \eqref{eq:minpair} to the integrated cost with $L$ evaluation
at time zero. We can pair our minimizing path $z=(0,q,c,0)$
with $y$ even though $y$ need not minimize. Write $Q[z,y]$ for
the polarized running cost, including velocities. Along $z$ we have
$g_0-\vartheta f=\vartheta\omega\xi\phi$ by \eqref{eq:squares},
whereas along $y$ we have $f=0$ and $g_0=\alpha F_\tau'(0)$.
Consequently
\[
 Q[z,y]=C_0 N_k(\vartheta\omega\xi\phi,\alpha F_\tau'(0))
       =\frac{B_0\omega\alpha}{D_k}\xi F_\tau'(0).
\]
Insert $\xi=q_0(0)e^{-\omega\tau}$ and
$F_\tau'(0)=e^{-\tau}F'(\alpha(1-e^{-\tau}))$ and integrate with
$r=e^{-\tau}$. Since $B_0\omega=m/\omega$, this gives
\begin{equation}\label{eq:mixed}
 \widehat S_\infty((0,q,c,b),(F,0,0,0))=q(0)I(F),\qquad
 I(F)=\frac{m\alpha}{D_k\omega}\int_0^1 r^\omega F'(\alpha(1-r))\,dr .
\end{equation}
Here $q,c,b$ denote initial data. We have included arbitrary $b$
because reversing its sign preserves the cost and hence the minimum,
so its mixed terms vanish.
In particular $\widehat K=K_1-K_1(\alpha)$ satisfies
$\sigma I(\widehat K)\ge m\alpha/(2\omega(1+\omega))>0$ by \eqref{eq:alpha}.

\subsection{What reaches the second child}
For the receiver with outer data $g$ let $w_{\rm rec}$ be its minimizing field multiplied by $\eta$ and set $z_j=\eta_j\mathcal D_{u_j}\kappa_{S_j}$, with $S_j$ the stationary response. We show that the positive parameters can be chosen so that
\begin{equation}\label{eq:obs}
 u_j\int_{\rm rec}|\nabla w_{\rm rec}|^2+\widehat S_j(z_j)\le C,\qquad
 \mathcal O z_j\to(0,-\tfrac13(1-t)),
 \quad \mathcal O z=(F,c+F(0)-q),
\end{equation}
where we used $s_j=(1-u_j)/3\to1/3$. The integral is over the eight receiver triangles in the coordinates $(X,Y)$ of \eqref{eq:receiver}.

First use a piecewise affine trial with outer values $\eta g$, inner values $G=(X-1)/3$ at nodes $4,7$ and $b_\eta(Y)=\eta(Y+1+\eta)/(2+\eta)$ at $5,6$. It equals $G$ on the last two triangles of \eqref{eq:receiver} and $b_\eta$ on the fourth and fifth. Their energies vanish as $\zeta\to0$ then $\eta\to0$ at fixed $u$. On $(4,1,2)$ at zero gap the edge from $4$ to $1$ is $(3\eta/4,-\eta/4)$ with value difference $\eta/4$. Dividing this edge equation by $\eta$ gives a nonsingular limiting gradient system by its determinant, so the energy vanishes there too. The three remaining fields on $(3,0,7),(3,7,6),(4,2,5)$ tend to $-Y,-sX/u,0$, with total energy $s/2+s^3/(2u)$. Multiplication by $u$ bounds this uniformly. The trial child coordinates are bounded, with $b=0$, so \eqref{eq:compact} and minimization give the first estimate with fixed slack.

On the fourth and fifth triangles use $X=\eta x$. As $(\eta,\zeta/\eta)\to(0,0)$ at fixed $u$ the limiting triangles have vertices
\[
 ((2,1),(1/2,0),(11/4,s)),\qquad
 ((2,1),(11/4,s),(11/4,s+u)).
\]
Subtract $b_\eta$, which matches the whole outer edge $CB$. The $x$-derivative seminorm is a norm on this anchored pair of polynomial spaces. Indeed its kernel consists of polynomials in $Y$, equal across the shared edge by its nontrivial $Y$ projection and zero on $CB$. In nodal coordinates the smallest eigenvalue thus stays positive near the nondegenerate limit. Scaling back bounds the coefficient error on the inner edge $rv$ by $C_{u,k}\sqrt\eta\|\nabla w_{\rm rec}\|_2$.

For the last two triangles subtract $G$, matching the entire edge $AN$. Use
\[
 \xi=(3X-Y)/\sqrt{10},\qquad y=(X+3Y-1)/\Delta,\qquad
 \Delta=\zeta u(1-2\eta)/4 .
\]
The outer and inner edges have $y=0,1$, respectively. At fixed $u,\eta$ the two transformed determinants tend to $\sqrt{10}(1-2\eta)(1-u)/3$ and $\sqrt{10}\eta/2$. The shared edge has limiting $\xi$ length $5\eta/(2\sqrt{10})$. The same kernel argument, now for $\partial_y$, bounds the coefficient error on the inner $pa$ edge by
$C_{u,\eta,k}\sqrt{\Delta/\sqrt{10}}(\|\nabla w_{\rm rec}\|_2+\|\nabla G\|_{L^2(\mathrm{contact})})$.
The pullback of $G$ there equals
\[
 -s(1-t)+\frac{\eta}{3}\{11/4-2(u+(1-u)t)\}+O(\zeta).
\]
The pullback of $b_\eta$ is $O(\eta)$, so subtracting the value of the trace on $rv$ at $\alpha$ gives the second assertion of \eqref{eq:obs}.

More precisely, at each $u_j$ choose $\eta_j$ for the estimate on $rv$ with $\|\nabla w_{\rm rec}\|_2\le\sqrt{C/u_j}$, the $O(\eta)$ target errors, and $\eta_j/u_j\le1/j$. Then choose $\zeta_j$ for the contact estimate, the remaining target error and $\zeta_j/\eta_j\le1/j$. Require errors at most $1/j$ and retain the trial slack, stretched-mesh neighborhoods and strict determinant inequalities throughout. The trial bound used here needs only the known upper form $\overline S$. The final $\varepsilon_j$ choice described above ensures that bound. Thus no uniformity of the two anchor constants in the earlier parameters is required.

By \eqref{eq:floor}, $\widehat S_\infty+\|\mathcal O\,\cdot\,\|^2$ is positive definite. Indeed, zero cost forces $q=b=0$ by the
lower bound, and then $\mathcal O z=0$ gives $F=c=0$.
This persists with a uniform lower bound along the converging subsequence. Writing $z_j=(F^{(j)},q^{(j)},c^{(j)},b^{(j)})$, we obtain from \eqref{eq:obs} that $z_j$ stays bounded, $F^{(j)}\to0$ and $q^{(j)}(0)\to1/3$ because $c^{(j)}(0)=0$. With $z_K=(\widehat K,0,0,0)$, \eqref{eq:mixed} gives the same
pairing for every cluster point of $z_j$. Thus
\begin{equation}\label{eq:column}
 \widehat S_j(z_j,z_K)\longrightarrow I(\widehat K)/3 .
\end{equation}

\subsection{Returning to positive widths}
By \eqref{eq:sourcec}, $\mathcal R_S(x)=w(1)-\delta\eta p_B'(0)$. Vary the minimizing velocity in \eqref{eq:pre} by
\[
 (\Delta\dot x_F,\Delta\dot x_U,\Delta\dot x_V,\Delta\dot x_B)
 =(K_1,0,0,D_k(1-t)).
\]
This direction matches all corners and induces $\Delta\dot z=z_K$, including the effect of the physical component $\Delta\dot x_F(\alpha)=K_1(\alpha)$. Writing $w_B=\dot x_B+(t-\delta\eta)p_B'$, the first variation divided by two gives
\[
 0=\frac{u}{\delta\eta} w(1)
   +\frac{uD_k}{\ell_B}N_k(w_B,1-t)+\widehat S_j(z,z_K).
\]
Since \eqref{eq:control} gives $\|p_B'\|+\|w_B\|\le C u^{-1/2}|z|$, multiplication by $\delta$ yields
\begin{equation}\label{eq:leadingrow}
 \frac{u_j}{\eta_j}\mathcal R_{S_j}(\mathcal D_{u_j}^{-1}z)
 =-\delta \widehat S_j(z,z_K)+O(\sqrt{u_j})|z| .
\end{equation}
Here and below we evaluate trace functionals on the chosen representatives.

We now isolate this row on the actual mesh. For corner values
$y=(y_A,y_N,y_C,y_B)$ put
\[
 \mathcal C_\eta y=
 \frac{\eta y_C+(2-2\eta)y_N+2\eta y_B-(2+\eta)y_A}{1+\eta}.
\]
Substitution of the receiver coordinates shows that $\mathcal C_\eta$
annihilates all affine functions and $\mathcal C_\eta g=1$.
Let $y_j(z)$ be the four values of the stationary minimizer with
root $\mathcal D_{u_j}^{-1}z$. Define
\[
 \lambda_j(z)=-\frac{u_j}{\varepsilon_j\eta_j}\mathcal C_{\eta_j} y_j(z).
\]
The expansion \eqref{eq:cornerplane} after subtraction of the affine
part gives
\begin{equation}\label{eq:finitecut}
 \left|\lambda_j(z)-\frac{u_j}{\eta_j}
 \mathcal R_{S_j}(\mathcal D_{u_j}^{-1}z)\right|\le u_j |z|.
\end{equation}
Indeed the corner remainder is $O(\varepsilon_j^2)|z|$ at each fixed
triple. If $C_j$ bounds its coefficient after applying $\mathcal C_{\eta_j}$, it suffices to require $C_j\varepsilon_j\le\eta_j$ in the final choice of width. By \eqref{eq:column} and
\eqref{eq:leadingrow},
$\lambda_j(z_j)\to-\delta I(\widehat K)/3$.

It remains to take a matrix trace. In the normalized coordinates
the rank-one part of $T_{1,j}/\varepsilon_j$ in \eqref{eq:transferplane}
is
\[
 -\frac{z_j}{u_j}\otimes
 \left(\frac{u_j}{\eta_j}\mathcal R_{S_j}\circ\mathcal D_{u_j}^{-1}\right).
\]
Here $(v\otimes\lambda)z=v\lambda(z)$ and
$\operatorname{tr}(v\otimes\lambda)=\lambda(v)$.
Replacing the row in parentheses by $\lambda_j$ changes the trace
by at most $|z_j|=O(1)$ by \eqref{eq:finitecut}. The affine part
has bounded trace by the explicit formula for $\operatorname{tr}C_{\rm aff}$.
The first transfer contributes a bounded trace after subtracting
the identity and dividing by $\varepsilon_j$, by \eqref{eq:control}
and the formula for $\dot F$. Thus for $M_j=T_{0,j}+\sigma T_{1,j}$,
\[
 \frac{u_j}{\varepsilon_j}\operatorname{tr}(I-M_j)
 =\sigma\lambda_j(z_j)+O(u_j)
 \longrightarrow -\delta\sigma I(\widehat K)/3<0.
\]
For a sufficiently late positive member $\operatorname{tr}M_j>\dim E$. Some eigenvalue has real part greater than one. The ratios already satisfy $t_0+t_1<1$, proving Proposition~\ref{prop:plane}. We fix this one geometry for all subsequent depths.
\section{Three thin regions in dimensions at least three}\label{sec:higher}

\begin{proposition}\label{prop:hdseed}
For every $d\ge3$ and $k\ge1$ there is a frame with equal ratios
$t_i=t<1/8$, $\sum_i r_i=3$ and $\beta_i=1$ for which
$M=\sum_i r_iT_i$ has an eigenvalue of modulus greater than one.
In particular $\sum_i r_i|\beta_i|t_i=3t<1$.
\end{proposition}

The proof occupies this section. We shall measure a difference of traces
on two patches of the root. Imagine three conducting regions connecting
the patches in series, with half the children across each of the two
successive pairs. A trial potential with values $0,1/2,1$ pays only
$3(1/2)^2=3/4$ of the root response in the children. Summing the two successive \emph{differences} with their respective
weights gives $3/2$ times the root difference. In the actual construction
the potentials of vanishing normal energy can be polynomials of all
degrees up to $k$. A moment identity will cancel the middle polynomial
exactly, and a determinant estimate will recover expansion at positive
thickness.

\subsection{A row of similar copies}

Write $(z,s)\in\mathbb R^m\times\mathbb R$, $m=d-1$. Take a sufficiently
large integer $N>100^{d+2}$ divisible by $2^{k+1}$, and put
\[
 t=N^{-1},\quad A_j=4(N/100)^{m-j},\quad
 B=\prod_{j=1}^m[-A_j,A_j],\quad B_*=[-2,2]^{m-1}\times[2,4].
\]
Cut a notch opening at $z_m=4$ in a rectangular box. The parent and
the two patches on the floor of its notch are
\begin{align*}
 P&=\big(\operatorname{int} B\times(-2,2)\big)
       \setminus\big(B_*\times[0,1]\big),\\
 \Gamma_j&=[c_j-1/8,c_j+1/8]\times[-1/8,1/8]^{m-2}
                 \times[3,4]\times\{0\},\qquad c_j=(-1)^j,\quad j=0,1 .
\end{align*}
Here and below an empty coordinate block is omitted. For
$0\le i<n_c=3N^{d-2}$ define
\[
 O z=(z_m,-z_1,z_2,\ldots,z_{m-1}),\qquad
 a_i=40t\big(i-(n_c-1)/2\big)\mathbf e_1,\qquad
 F_i(z,s)=(a_i+tOz,ts).
\]
These similarities have energy weight $r=t^{d-2}$. Their tangential
boxes $B_i=a_i+tOB$ have half-widths $4t$ along the row and
$tA_{j-1}=A_j/100$ in coordinates $j\ge2$. The last half-width
is $0.04$. Even the closed $2t$ enlargements in the maximum norm
are disjoint and away from $B_*$, and lie strictly inside $B$.
Indeed the center spacing is $40t$, and the length of the row is at most
$120N^{d-3}=o(A_1)$. Require all enlarged boxes to lie in
$|z_1|<A_1/2$, and take $A_1>8$, $t<1/8$ and
$tA_1+8t<A_2/2$.

The open frame $\mathcal F=P\setminus\bigcup_i\overline{F_i(P)}$
is connected. Any point above $s=2t$ can first move $z_m$ to $-2$
at fixed height and then descend to the lower slab $s<-2t$
inside $P$. If the level meets the root notch, this tangential
segment avoids it since the initial point is outside its footprint.
For $|s|\le2t$ a point outside all closed child projections can
descend directly. A frame point inside a child box at these heights
is in the open notch or its mouth. Increasing the child's local last
tangential coordinate to $5$ leads out at first-coordinate offset $5t$,
clear of every box, and descent is again possible. The lower slab
is connected. The same detour without children shows connectivity of $P$.

Divide the indices into consecutive packets of length $2^{k+1}$.
Within each packet assign positions $0,\ldots,2^{k+1}-1$ of even
binary digit sum to class I and the others to class II. For
$p\in\mathbb P_k(\mathbb R^m)$ put $A_i^*p(z)=p(a_i+tOz)$. Then
\begin{equation}\label{eq:hdmoment}
 G:=r\sum_{i\in{\rm I}}A_i^*
   =r\sum_{i\in{\rm II}}A_i^*,\qquad G\mathbf 1=W\,\mathbf 1,\quad W=3/2,
\end{equation}
where $\mathbf 1$ denotes the constant polynomial one. Indeed, for fixed $z$ the summand is polynomial of degree at most
$k$ in the packet position. Up to sign the difference of sums in a
packet is its $(k+1)$-fold difference with steps $1,2,4,\ldots,2^k$
evaluated at zero. Each class contains half the children.

\subsection{Connections between entire patches}

We construct three closed polyhedral regions $V_0,V_*,V_1$ in
$\overline{\mathcal F}$, with connected interiors and disjoint
tangential projections. Their contacts with the true frame boundaries
will be precisely those in the following table. Entries give the regions
meeting the two patches in the local coordinates of the indicated copy.
\[
\begin{array}{c|cc}
 & \Gamma_0 & \Gamma_1\\ \hline
 \text{root} & V_0 & V_1\\
 \text{class I} & V_0 & V_*\\
 \text{class II} & V_* & V_1
\end{array}
\]
First work in the tangential projection. Set $X=A_1/2+1$ and
$Y=tA_1+8t$. Use the lower and upper tracks
$z_2=\mp Y$, $|z_1|\le X$, with remaining coordinates zero, for
$V_0,V_1$, respectively. For $V_*$ use a graph in the same plane,
horizontal for $|z_1-(a_i)_1|\le9t$ at height
$tA_1+4t$ for class I and $-tA_1-4t$ for class II. Connect these
pieces linearly in the $22t$ gaps, stopping at the two outermost ends.

The projected tips of the child entrances are
$a_i+(5t,-c_jt,0,\ldots,0)$. From each tip travel horizontally to
offset $7t$, then vertically to the track prescribed by the table.
These vertical segments are disjoint even for the same child, lie
beyond its half-width $4t$ and stay under the horizontal span of its
middle-track piece. Transitions between pieces clear all boxes.
Figure~\ref{fig:hdtracks} shows the two possible connections.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.76cm,font=\small,line join=round]
 \foreach \x/\name in {2/I,7/II}{
   \draw[fill=black!5] (\x-0.76,-0.98) rectangle (\x+0.76,0.98);
   \node at (\x,0) {\name};
   \foreach \y in {-0.34,0.34}{
     \fill (\x+1,\y) circle (1.6pt);
   }
 }
 \draw[thick] (0,-2.2) -- (10,-2.2) node[right] {$V_0$};
 \draw[thick,dashed] (0.4,1.5) -- (3.6,1.5) -- (5.4,-1.5) -- (8.6,-1.5)
    node[right] {$V_*$};
 \draw[very thick] (0,2.2) -- (10,2.2) node[right] {$V_1$};
 \draw[thick] (3,-0.34) -- (3.3,-0.34) -- (3.3,-2.2);
 \draw[thick,dashed] (3,0.34) -- (3.3,0.34) -- (3.3,1.5);
 \draw[thick,dashed] (8,-0.34) -- (8.3,-0.34) -- (8.3,-1.5);
 \draw[very thick] (8,0.34) -- (8.3,0.34) -- (8.3,2.2);
\end{tikzpicture}
\caption{Tangential routing near two consecutive children, drawn
schematically. Dots mark entrance tips beyond the shaded boxes.
The middle track changes height in the gap.}
\label{fig:hdtracks}
\end{figure}

The projected root tips are $b_j=(c_j,0,\ldots,0,3/2)$.
Extend the lower track at the right to $z_1=X+1$ and the upper track
at the left to $z_1=-X-1$. At these outside coordinates, if $m=2$,
move to $z_2=3/2$, beyond both tracks in height since $tA_1=0.04$
in this case. If $m\ge3$, move first to $z_2=0$, then to $z_m=3/2$.
Finish horizontally to $b_0$ on the right and $b_1$ on the left.
Thus the routes avoid all other tracks, the boxes and the root notch,
and the two finishing segments stop short of one another.

Take $\xi=t/8$ and $\delta=t^2/256$, so $0<\delta<t\xi/16$.
At the root take the convex hull of each \emph{whole} $\Gamma_j$
and $(b_j,-\delta)$. At each child use the base $F_i(\Gamma_j)$ and
its specified projected tip at height $s=\delta$. Away from its base
the root pyramid lies strictly below the floor and inside the parent.
A child pyramid has local last tangential coordinate from $3$ to $5$,
with all others strictly inside the notch bounds. Its nonbase points
are above the floor and below the ceiling, passing through the open
mouth at local coordinate $4$. The two pyramids at each copy have
separated projections. Lift the tracks to $s=0$, interpolating the
heights to the tips along the connectors. Outside the pyramids these
paths lie in the open frame. Thicken them by narrow polyhedral tubes
and small boxes at bends, branches and tips, overlapping in positive
volume at each join, including with the pyramid interiors. The strict
separations just proved allow this with disjoint projected regions,
no further boundary contacts and $|s|<t\xi/4$ throughout.

\subsection{A trial function and the change of thickness}

Let $\chi_0(x)=\min(1,\max(0,1/2-x))$ and let $e_0$ be the complete
root trace of $\chi_0(z_1)$. Prescribe the complete child traces in
child coordinates as $e_0/2$ in class I and $(1+e_0)/2$ in class II.
We need a piecewise affine trial $U_0$ which is independent of $s$ on
$|s|\le2\xi$ and constant on relative neighborhoods of the three
regions, there taking values $0,1/2,1$, respectively.

To construct it, prescribe a tangential function on $B$. Impose
$\chi_0(z_1)$ on $\partial B\cup B_*$, precisely the projection of
the root boundary in the stated slab. On each entire $B_i$ impose
the specified child function using $O^{-1}(z-a_i)/t$ as tangential
argument. Finally impose the three constants on small closed polyhedral
neighborhoods of the projected regions. The prescriptions agree because
each entrance hull remains in the flat part of the corresponding
ridge, with local first coordinate within $1/8$ of $c_j$.
The other paths avoid the prescribed boxes and the root boundary
projection with positive clearance. Resolve these sets and all affine
breaks by a common polyhedral subdivision, triangulate, and interpolate
the given vertex data with arbitrary free values. Use this function
throughout the slab. Outside it extend the remaining full boundary
data and the values on the slab faces by the same procedure in the
frame. Denote by $\mathcal W_j$ disjoint relatively open neighborhoods
of $V_j$ on which $U_0$ is constant, contained in $|s|<t\xi/2$.

We use $\varepsilon$ for the compression factor in this section, independently of the planar parameters. For a thickness parameter $0<\varepsilon\le1$ define an odd function of $s$ by
\[
 \phi_{b,\varepsilon}(s)=
 \begin{cases}
 \varepsilon s&0\le s\le b,\\
 (2-\varepsilon)s-2(1-\varepsilon)b&b\le s\le2b,\\
 s&s\ge2b .
 \end{cases}
\]
With $\operatorname{dist}_\infty$ denoting distance in the maximum
norm and $x_+=\max(x,0)$, set
\begin{align*}
 \omega_i(z)&=\big(1-\operatorname{dist}_\infty(z,B_i)/(2t)\big)_+,\\
 b(z)&=\xi\Big[\big(1-\operatorname{dist}_\infty(z,B)\big)_+
                       -(1-t)\sum_i\omega_i(z)\Big],\\
 \Psi_\varepsilon(z,s)&=(z,\phi_{b(z),\varepsilon}(s)).
\end{align*}
The supports of the $\omega_i$ are disjoint inside $B$.
On $B$ we have $t\xi\le b\le \xi$, with $b=t\xi$ on each
$B_i$ and $b=\xi$ on $\partial B\cup B_*$. The function $b$ is
nonnegative, piecewise affine and compactly supported. The strictly
increasing fibre maps give an ambient homeomorphism, equal to the
identity outside a fixed compact set. A finite partition independent
of $\varepsilon$ resolves the affine pieces of $b$ and the graphs $s=\pm b(z)$,
$s=\pm2b(z)$, making $\Psi_\varepsilon$ affine on every cell with positive
determinant.

Every true fibre endpoint is fixed, since its height is zero or
has modulus at least $t$. Thus the parent, children and frame are
preserved. Moreover
\[
 \Psi_\varepsilon F_i=F_i\Psi_\varepsilon\quad\text{on }\partial P,\qquad
 U_0\circ\Psi_\varepsilon^{-1}=U_0\quad\text{on }\mathcal F .
\]
For the first identity, horizontal faces are fixed on both scales,
and the other faces use $\phi_{tb,\varepsilon}(ts)=t\phi_{b,\varepsilon}(s)$.
For the second, all motion preserves $z$ within the slab on which
the trial is tangential.

\subsection{A fixed material triangulation}

Choose a simplex $Q'$ containing $\overline P$ and the support of the
displacement strictly in its interior, with the desired shape for
the outer shell. On the frame, the filled parent and the collar between
$P$ and $Q'$ take finite convex subdivisions resolving the compression
partition and all relevant faces. In the frame also resolve the three
regions and every affine piece of the trial. Arrangements of the finitely
many supporting hyperplanes suffice. On $\partial P$ form a common
triangulated refinement of the induced partitions from these three
meshes and the pullbacks of all child boundary partitions. Prescribe
this triangulation at the root and its images by $F_i$ at the children.
Within each convex complex, cone the boundary of every remaining face
from a relative interior point, in increasing dimension, leaving the
prescribed subdivisions intact. Apply equally many barycentric
subdivisions to all three meshes until every frame simplex incident to
a vertex in $V_j$ lies in $\mathcal W_j$. This is possible by compactness
and decreasing maximum diameter. The operation respects all similarities.

A final shear ensures polynomial continuation within each region.
Interpolate the scalar $\eta$ with value $s$ at the vertices in
$\bigcup_j V_j$ and zero elsewhere. All its boundary values vanish
since the only contacts have $s=0$. Its zero extension is globally
Lipschitz by restriction to line segments. The map
\[
 (z,s)\longmapsto (z+\eta(z,s)v,s)
\]
is a bi-Lipschitz homeomorphism for $|v|\operatorname{Lip}(\eta)<1$,
by solving the inverse equation by contraction. It fixes every actual
boundary. On each $V_j$ the shear uses $\eta=s$. Any internal facet
of $V_j$ whose tangential projection has deficient rank has the
vertical axis in its direction space and projects onto a hyperplane
of directions. Taking $v$ outside those finitely many hyperplanes
gives full rank, and a sufficiently small choice preserves all previous
full ranks. Every moved simplex stays in the same constant neighborhood
for small $v$, so the transported trial coincides pointwise with
$U_0$. On every such simplex the compression is still affine,
since it equals $(z,s)\mapsto(z,\varepsilon s)$ throughout $|s|<t\xi$ over $B$.

Freeze this triangulation and use $V_j$ henceforth for the sheared
regions. Attach the outer shell beyond $Q'$ keeping its inner
triangulation fixed. Applying $\Psi_\varepsilon$ to the material meshes produces
straight nondegenerate simplices, with complete matching by the
boundary identity. Pullback identifies all full degree-$k$ coefficient
spaces with fixed spaces, including their trace maps, for every $\varepsilon>0$
in the indicated range. In particular the trace quotient $E$ has
fixed dimension.

\subsection{A separating functional and the spectrum}

Write $[\tau_{\partial}U]$ and $[\tau_i U]$ for the root and pulled-back child trace classes
of a material frame function $U$. Put
\[
 \mathcal N(U)=\sum_{j\in\{0,*,1\}}\int_{V_j}|\partial_sU|^2,\quad
 \mathcal B U=\sum_i r[\tau_i U]-W[\tau_{\partial} U],\quad e=[e_0]\in E.
\]
For the physical frame energy $a_\varepsilon$ expressed in these coordinates,
\begin{equation}\label{eq:hdnormal}
 a_\varepsilon(U)\ge \varepsilon^{-1}\mathcal N(U).
\end{equation}
Indeed the compression on each $V_j$ gives density
$\varepsilon|\nabla_z U|^2+\varepsilon^{-1}|\partial_sU|^2$ in material coordinates.

We claim $e\notin\mathcal B(\ker \mathcal N)$. If $\mathcal N(U)=0$, every cell
polynomial in $V_j$ is independent of $s$. Adjacent polynomials agree
on a facet projecting onto a set with nonempty interior and hence
agree identically in $z$. The interior is connected, so a path avoiding
the codimension-two skeleton propagates one polynomial throughout
each region. Write these three polynomials as $p_0,p_*,p_1$.
If $\mathcal B U=e$, the identity for raw traces holds up to a
single constant. Restrict it to each whole patch, identifying the
resulting polynomials by their values on open sets in the common
$z$ coordinates. Subtract the identity on $\Gamma_0$ from that on
$\Gamma_1$. The constant disappears and the ridge difference is one.
By the contact table and \eqref{eq:hdmoment} this gives
\[
 G(p_*-p_0)+G(p_1-p_*)-W(p_1-p_0)=1.
\]
At a maximum of $p_1-p_0$ on $B$ the left side is nonpositive,
since all the pullbacks map $B$ into $B$ and their weights in $G$
sum to $W$. This proves the claim.

Choose a real functional $f$ on $E$ annihilating
$\mathcal B(\ker \mathcal N)$ with $f(e)=1$. Positivity of $\mathcal N$ on a fixed
complement of its kernel gives
\[
 |f(\mathcal B U)|^2\le C_f \mathcal N(U)
\]
with $C_f$ independent of $\varepsilon$. Let $S_\varepsilon$ be the stationary response,
$U_{\varepsilon,x}$ its minimizing frame extension in material coordinates and
$M_\varepsilon=\sum_i rT_{i,\varepsilon}$. The trial has fixed physical energy $C_0>0$
and every child trace has class $e/2$. Hence
\[
 S_\varepsilon(e)\le C_0+\tfrac34 S_\varepsilon(e),\qquad S_\varepsilon(e)\le4C_0.
\]
For the actual minimizer, stationarity and weighted Cauchy--Schwarz give
\begin{align*}
 \|M_\varepsilon x\|_{S_\varepsilon}^2&\le 3\sum_i rS_\varepsilon(T_{i,\varepsilon}x)\le3S_\varepsilon(x),\\
 |f((M_\varepsilon-WI)x)|^2
 &=|f(\mathcal B U_{\varepsilon,x})|^2
 \le C_f \varepsilon\,a_\varepsilon(U_{\varepsilon,x})\le C_f \varepsilon S_\varepsilon(x).
\end{align*}
The last line uses \eqref{eq:hdnormal}. Since
$\|f\|_{S_\varepsilon,*}\ge(4C_0)^{-1/2}$, in $S_\varepsilon$-orthonormal coordinates
with first coordinate $f/\|f\|_{S_\varepsilon,*}$ the first row of
$M_\varepsilon-WI$ has norm at most $\sqrt{4C_0C_f \varepsilon}$. The permutation formula for the determinant,
with $n=\dim E$, yields
\[
 |\det(M_\varepsilon-WI)|
 \le n!\sqrt{4C_0C_f \varepsilon}\,(\sqrt3+W)^{n-1}.
\]
Indeed each product uses one entry of the first row. Each other entry has modulus at most $\sqrt3+W$ by the operator norm estimate. If every eigenvalue were in the closed unit disk, this determinant
would have modulus at least $(W-1)^n$. Choose and fix one positive
$\varepsilon$ making the upper bound smaller. This proves
Proposition~\ref{prop:hdseed}. All later copies use this same
geometry, so no uniform shape bound as $\varepsilon\downarrow0$ is needed.
\section{Realization on the full domain}\label{sec:assembly}

\subsection{A sequence of background triangulations}
Choose a fitted affine mesh. We first describe the uniform subdivisions used as backgrounds. Give the vertices real heights distinct within each simplex and extend them affinely on the underlying straight mesh. In increasing height order $\theta_0<\cdots<\theta_d$ let $y_j$ be the sum of barycentric coordinates with indices $0,\ldots,j-1$. Thus
\[
 0\le y_1\le\cdots\le y_d\le1,\qquad
 \text{height}=\theta_d+\sum_{j=1}^d(\theta_{j-1}-\theta_j)y_j .
\]
Use the dyadic Cartesian grid of spacing $2^{-n}$ in these coordinates and split each small cube by ordering the fractional parts of its scaled coordinates. The ordered simplex is a union of these grid simplices. On a face one coordinate is fixed at zero or one, or two consecutive coordinates agree, giving precisely the induced lower-dimensional rule. Thus the grids match across faces. Along a grid simplex the vertices form a chain adding one positive coordinate step at a time. Height strictly decreases, so the new cumulative coordinates give the same grid up to translation, scale and permutation. In particular repeated refinement gives the direct finer grid, since the old separating hyperplanes $y_i-y_j=\mathrm{const}$ and grid planes persist. Relative to any simplex where the rule starts, descendants $n$ steps later have diameters comparable to $2^{-n}$ times its diameter, with shape controlled by a single affine change of variables.

The construction preserves every original face as a union of faces, including any faces belonging to an internal part of $\partial\Omega$. After a fixed initial subdivision choose a closed simplex $K\Subset\Omega$. Write $p_*$ and $v_*$ for the vertices with coordinates zero and all ones in $K$. At each level $n\ge1$ choose the simplex
\[
 A_n=p_*+2^{-n}(v_*-p_*)+2^{-n}(K-p_*).
\]
Indeed $A_n$ is one of the two opposite corner simplices in the subdivision of $p_*+2^{1-n}(K-p_*)$. All the $A_n$ are translates of scaled copies of $K$.

\subsection{Inserting one finite tree}
By Propositions~\ref{prop:plane} and \ref{prop:hdseed} choose a frame for the given $d,k$ and apply Proposition~\ref{prop:criterion}. Fix a similarity placing the enclosing simplex $Q$ strictly inside $K$. Fill the intervening region with a fixed triangulation leaving both simplex boundaries intact. For example, reserve thin homothetic shells at the two boundaries. Subdivide the middle region by the supporting hyperplanes of its faces and triangulate by coning. Complete the shells by the frustum construction of Section~\ref{sec:response}.

At stage $J$ start with the level-$n_J$ background and replace only $A_{n_J}$ by this construction with depth $D_J$. The similarity carrying $Q$ to its position in $A_{n_J}$ has ratio $s_J=s_*2^{-n_J}$ for fixed $s_*>0$. The unsplit facets of $A_{n_J}$ ensure conformity. The background is chosen afresh at each stage.

Let $w_J$ denote the copy of $\widehat w_J$ extended by zero. In particular $w_J\in C_c^\infty(\Omega)$ is nonnegative, supported in $K$ and has maximum norm one. From \eqref{eq:local} and similarity scaling, for structural positive constants $a,b_0,c,C_E$ and $0<\rho_0<1$,
\begin{align}
 h_{\min,J}&\ge a\,2^{-n_J}\rho_0^J,\qquad
 h_{\max,J}\le b_0\,2^{-n_J},\label{eq:sizes}\\
 \|R_{h_J}w_J\|_\infty&\ge c\gamma^J,\qquad
 \|\nabla w_J\|_2\le C_E 2^{-n_J(d-2)/2}B^J .\label{eq:placed}
\end{align}
Indeed the background cells have diameters comparable to $2^{-n_J}$. Inside the replacement all cells are similar to members of a fixed finite list, and Proposition~\ref{prop:criterion} gives the additional factor $\rho_0^J$ in the lower bound. Similarity multiplies both sides of the Ritz identity by $s_J^{d-2}$. This factor cancels from the maximum-norm estimate, while its square root enters the gradient norm.

\subsection{Choice of levels and convergence}
Choose an integer $M_0\ge2$ so large that
\[
 2^{(\nu-1)M_0}\rho_0>1,\qquad
 2^{-M_0(d-2)/2} B\le\tfrac12\quad(d\ge3).
\]
Set $n_J=N+M_0J$ for $J\ge1$. Choose $N\ge1$ with
$a\,2^{(\nu-1)N}\ge\Lambda b_0^\nu$ and $b_0 2^{-N}\le1$.
Indeed \eqref{eq:sizes} gives
\[
 \frac{h_{\min,J}}{h_{\max,J}^\nu}
 \ge \frac{a}{b_0^\nu}\,2^{(\nu-1)N}
       \big(2^{(\nu-1)M_0}\rho_0\big)^J\ge\Lambda .
\]
For $d\ge3$, \eqref{eq:placed} gives \eqref{eq:small}. Since $h_{\min,J}\le1$,
\[
 L_{h_J}\le 1-\log a+n_J\log2+J|\log\rho_0|.
\]
The three indices $J,D_J,n_J$ count source generations, frame depth and exterior refinements respectively. Their linear relation is what keeps the actual logarithmic cost small.

For $u\in C_c^\infty(\Omega)$ let $I_hu$ denote its continuous piecewise linear nodal interpolant on the final mesh. Its support lies within distance $h_{\max,J}$ of $\operatorname{supp}u$, hence compactly inside $\Omega$ for large $J$. It then belongs to the full space $V_{h_J}$ for every $k\ge1$. Taylor's formula and the bound $C/h_T$ for the gradients of the barycentric coordinates give
\[
 \|u-I_hu\|_\infty+h_{\max,J}\|\nabla(u-I_hu)\|_\infty
 \le C h_{\max,J}^2\|D^2u\|_\infty .
\]
Density, energy best approximation and Poincaré's inequality now prove the two convergence statements. This completes the proof of Theorem~\ref{thm:main}.

\section{Nested meshes, curved boundaries and fixed inputs}\label{sec:consequences}
\subsection{Refining previous insertions}\label{sec:nested}
The preceding proof uses only the current insertion. We describe an extension that retains all earlier ones. We also give its mapped version. A one-sided Lipschitz boundary means that locally, after rigid motion, the open set lies above the graph of a Lipschitz function and coincides with this epigraph in a neighborhood.

\begin{lemma}\label{lem:charts}
A bounded nonempty open set with one-sided Lipschitz boundary admits a finite fitted mesh obtained from an affine mesh by one ambient bi-Lipschitz map equal to the identity on an interior ball. For one-sided $C^m$ boundary the restrictions to closed cells extend to regular $C^m$ maps in neighborhoods, also for $m=\infty$.
\end{lemma}
The proof in Appendix~\ref{sec:charts} first represents the boundary as a graph along a smooth transverse flow. It then maps a polyhedral approximation to the exact domain along the same flow.

On a mapped cell $T$ let $X_T$ be the map from a standard simplex. The maps on shared faces agree up to affine face identifications. Take all $v\in H_0^1(\Omega)$ with $v\circ X_T\in\mathbb P_k$ almost everywhere on each reference simplex. Equation~\eqref{eq:ritz} still uses the physical Dirichlet integral.

\begin{theorem}\label{thm:nested}
All conclusions of Theorem~\ref{thm:main} hold with $V_{h_J}\subseteq V_{h_{J+1}}$. They also hold, including this inclusion, on any bounded nonempty open set with one-sided Lipschitz boundary if one allows exact mapped meshes. The maps satisfy
\[
 |X_T(x)-X_T(y)|\asymp h_T|x-y|
\]
with constants independent of the grading parameters. For one-sided $C^m$ boundary the cell maps can be taken regular of class $C^m$, $1\le m\le\infty$.
\end{theorem}
\begin{proof}
In the mapped case choose the fixed coordinates of Lemma~\ref{lem:charts} before $k$, and take $K$ in the interior ball on which they are the identity. Refine in these coordinates throughout. In the affine case use the identity everywhere.

For any strictly increasing positive levels $n_J$, starting at level zero, refine the preceding mesh $n_J-n_{J-1}$ times before inserting the new filling. Ordinary dyadic refinement evaluates the existing piecewise affine height at all new grid vertices. Assign generic heights only to the vertices introduced by the local replacement and extend affinely on its simplices. Each new simplex starts its own ordered refinement. Since later sites are contained in the opposite corner simplex at each earlier step, earlier replacements leave the later sites available. The entire spaces are nested by restriction of polynomials.

An element inserted at stage $i$ has diameter at least a constant times $2^{-n_i}\rho_0^i$. A descendant at stage $J$ gains a factor comparable to $2^{-(n_J-n_i)}$, and $\rho_0^i\ge\rho_0^J$. The comparison is made directly with the creation cell, so the constants do not accumulate. The finite list of initial shapes, the ordered grid and the fixed bi-Lipschitz map give uniform metric bounds. These imply the inradius bound by mapping an interior ball and using the inverse Lipschitz estimate on its boundary. Thus \eqref{eq:sizes} and \eqref{eq:placed} still hold and the same choice of $n_J$ works.

\paragraph{Interpolation in fixed coordinates.}\label{par:tangent}
We record the argument for later use. On any fixed reference
simplex let $f$ be Lipschitz and $I_q f$ its nodal interpolant of
fixed degree $q\ge1$ on shape-regular subdivisions of vanishing
maximum diameter. Subtracting a constant on a cell of diameter $a$
gives $\|I_q f-f\|_\infty\le C a\operatorname{Lip} f$ there and
$\|D I_q f\|_\infty\le C\operatorname{Lip} f$. At almost every point
$f$ is differentiable and the point avoids all subdivision faces.
Subtract the affine tangent at that point. The nodal remainders on
its cell are $o(a)$, while the basis gradients are $O(a^{-1})$.
Since interpolation reproduces the tangent,
\begin{equation}\label{eq:tangent}
 D I_q f\longrightarrow Df\quad\text{almost everywhere and in }
 L^p\quad(1\le p<\infty)
\end{equation}
by dominated convergence. This works componentwise for vector maps.

Apply this with $q=1$ to the pullback of $u\in C_c^\infty(\Omega)$
on each fixed macro simplex. The interpolants match on shared faces
and have compact interior support for large $J$. The fixed
bi-Lipschitz changes of variables give $H^1$ convergence in the
physical domain. Density and best approximation finish the proof.
\end{proof}

\subsection{Why the dimension matters}\label{sec:planarenergy}
In the plane the energy of the smooth witnesses must grow. In fact for the meshes of Theorems~\ref{thm:main} and~\ref{thm:nested} in dimension two,
\begin{equation}\label{eq:energyplane}
 \|R_{h_J}u\|_\infty\le C\sqrt{L_{h_J}}\,\|\nabla u\|_2 .
\end{equation}
To prove this, let $v=R_{h_J}u$ and extend it by zero. On a cell $T$ where the essential supremum of $|v|$ equals the global one, polynomial norm equivalence on the reference simplex and the metric bounds give
$\|v\|_\infty\le C h_T^{-1}\|v\|_{L^2(T)}$.
Take a ball of radius $2h_T$ centered at a point of $T$, and $R>4\operatorname{diam}\Omega$ fixed. In polar coordinates about this center, integration from radius $r$ to $R$ gives
\[
 |v(r,\theta)|^2
 \le\log(R/r)\int_0^R|\partial_s v(s,\theta)|^2 s\,ds .
\]
Use smooth compactly supported approximations first. Integrating on the small ball and passing to the limit gives $\|v\|_{L^2(T)}^2\le C h_T^2(1+\log(R/h_T))\|\nabla v\|_2^2$. Since $h_T\ge h_{\min,J}$, we have $1+\log(R/h_T)\le (1+|\log R|)L_{h_J}$. The constant may depend on $\Omega,k$ and the uniform shape and map bounds. Energy contraction proves \eqref{eq:energyplane}. In particular no single $H_0^1$ input can supply the planar growth in \eqref{eq:signal} under \eqref{eq:grading}.

\subsection{A single continuous input in higher dimensions}
\begin{corollary}\label{cor:fixed}
Under the domain hypotheses of Theorem~\ref{thm:nested}, for $d\ge3$ there exists one nonnegative $U\in H^1_0(\Omega)\cap C_c(\Omega)$, $\|U\|_\infty=1$, smooth except possibly at one point, chosen before $k,\Lambda,\nu$. For every $k$ there are $c_k'>0,\gamma_k>1$ such that for each grading request a family as in Theorem~\ref{thm:nested} also satisfies
$\|R_{h_J}U\|_\infty\ge c_k'\gamma_k^J$.
\end{corollary}
\begin{proof}
We give the summation argument with an arbitrary energy tolerance
$\epsilon>0$ for use in Section~\ref{sec:polynomial}. Use the
degree-independent sites above. Give each pair of positive integers $(i,j)$ a distinct site $n_{i,j}=2^i(2j-1)$ and assign degree $k(i)=1+v_2(i)$ to row $i$, where $v_2$ is the exponent of two. Each degree occurs for arbitrarily large $i$. For each row construct its own nested family using $n_{i,j}$ and source generation $j$. Denote its sources by $w_{i,j}$. With $a_d=(d-2)/2$, retain rows satisfying
\[
 \max(1,C_{E,k})B_k\,2^{-a_d2^i}\le\min(1,\epsilon)2^{-i-1},\qquad k=k(i),
\]
where subscripts record the degree in \eqref{eq:placed}. Every degree still occurs for unbounded $i$. Since $n_{i,j}\ge 2^ij$, the bound in \eqref{eq:placed}
gives $\|\nabla w_{i,j}\|_2\le\min(1,\epsilon)2^{-i-j}$. Let $n_*$ be the smallest retained site index. Set
\[
 U=\sum_{i\ {\rm retained}}\sum_{j\ge1}\frac{n_*}{n_{i,j}}\, w_{i,j}.
\]
By disjointness the series converges in $H_0^1$ with
$\|\nabla U\|_2^2\le\epsilon^2\sum_{i,j\ge1}4^{-i-j}=\epsilon^2/9$.
Only finitely many indices have bounded $n_{i,j}$. Thus the
coefficients tend to zero outside finite sets, giving uniform
convergence and maximum one. The sum is locally finite off $p_*$.

Given $k,\Lambda,\nu$, take a retained row of degree $k$ so large
that $2^{(\nu-1)2^i}\rho_{0,k}>1$. By \eqref{eq:sizes} the grading
holds on a tail. At the current site all other terms pair to zero
with the supported lift, so \eqref{eq:local} gives
\[
 \|R_h U\|_\infty\ge c_k\gamma_k^j n_*/n_{i,j}.
\]
On this row $n_{i,j}$ grows linearly in $j$, so eventually
$n_*/n_{i,j}\ge\gamma_k^{-j/2}$. Taking $j=2J+N$ with $N$ large
proves the result. The indices still grow linearly, and the same
subsequence retains the smooth inputs and their estimates.
\end{proof}
\section{Exact meshes with curved boundary elements}\label{sec:exact}
Throughout Sections~\ref{sec:exact}--\ref{sec:inner}, strong
instability refers to \eqref{eq:mesh}--\eqref{eq:strong} and also
\eqref{eq:small} for $d\ge3$, with the quantifier order of
Theorem~\ref{thm:main}. The diameters are those of the final
physical cells. On varying domains the compact set $K$ lies
strictly inside every computational domain and the true domain.
We always evaluate the Ritz projection on the computational domain.

There are two ways to keep the computational domain equal to $\Omega$.
One can keep the element maps fixed under refinement. Then restrictions
of polynomials give inclusion of the physical spaces. Alternatively,
one can update the maps so that they are smooth up to the faces and
affine away from the boundary. In this case we specify the change of
coordinates under which the spaces are nested.

Here and below the maps from closed reference simplices are injective
and bi-Lipschitz. They agree on common faces under the affine
identifications of the reference mesh. The cells have disjoint
interiors and cover the closure, with the actual boundary represented
by a subcomplex. We always use the entire space described before
Theorem~\ref{thm:nested}. The diameter, inradius, gradient and
integral are physical. We call the metric bounds of
Theorem~\ref{thm:nested} uniform when one comparison constant works for
all elements and stages.

For a prescribed finite realization, even one with no affine open
subset, Corollary~\ref{cor:hostfixed} in Appendix~\ref{sec:host}
gives strong instability by restriction of the specified maps.
We begin with a different question. When free to choose the initial
maps, how closely can one confine all curved elements to the boundary?
\subsection{A fixed realization with affine elements away from the boundary}\label{sec:layer}

Even on a smooth domain the maps of Theorem~\ref{thm:nested} can remain nonlinear on a
whole open subset of the interior. A different choice of the initial
maps confines nonlinearity to elements with a boundary vertex. The
point is to arrange this at \emph{every} dyadic level without changing
the map between levels.

\begin{theorem}\label{thm:layer}
Let \(d\ge2\) and let \(\Omega\) be a bounded nonempty open set with
one-sided Lipschitz boundary. Before choosing \(k,\Lambda,\nu\) one can
fix a finite reference triangulation, a compatible realization \(G\)
onto \(\overline\Omega\) that is bi-Lipschitz on each closed reference
simplex, and an affine interior simplex for the insertions.
For every \(k\ge1\) the nested mapped version of
Theorem~\ref{thm:main} holds by conforming reference refinements of
this triangulation, with the normalized metric bounds of
Theorem~\ref{thm:nested}. In particular the same grading, growth and
convergence conclusions hold for the full physical Ritz projections.
The supports of the \(w_J\) are pairwise disjoint and accumulate at a
single interior point.

Let \(\mathcal C_J\) consist of the elements whose specified maps are
nonaffine. Each has a vertex on \(\partial\Omega\), and
\begin{align}
 \operatorname{dist}(x,\partial\Omega)&\le h_T
           &&(x\in T,\ T\in\mathcal C_J),\notag\\
 \#\mathcal C_J&\le C h_{\max,J}^{1-d},&
 \left|\bigcup_{T\in\mathcal C_J} T\right|&\le C h_{\max,J}.
 \label{eq:layercount}
\end{align}
Thus every compact subset of \(\Omega\) eventually meets only affine
elements. The constants in \eqref{eq:layercount} can be fixed before
grading. In dimensions \(d\ge3\) the common input of
Corollary~\ref{cor:fixed} can also be obtained with all these properties.
The boundary elements here may have internal jumps of the derivative
of their maps.
\end{theorem}

\begin{proof}
We construct the realization starting from a smooth inner surface.
Use the flow in the proof of Lemma~\ref{lem:charts} in
Appendix~\ref{sec:charts}. Write \(\Psi(y,t)\) for its coordinates,
where \(y\in\Sigma\), \(|t|<a\), and \(f(\Psi(y,t))=t\).
The domain is on the side \(t>b(y)\) of a Lipschitz graph.
Set \(R=a/2\) and take \(\|b\|_\infty<R/8\).
The closed core \(f\ge R\) admits a fixed finite smooth fitted
realization, equal to the identity in an interior ball. Indeed use
the grid interpolant \(p\) of \(f\) from that proof and cut the grid
at \(p=R\). In flow coordinates replace \(t\) by
\[
 t+\chi_R(t)\big(p(\Psi(y,t))-t\big)
\]
with a smooth cutoff supported in \((0,a)\) and equal to one near
\(R\). As before, for a sufficiently fine grid this is strictly
increasing with slope bounded below and maps \(p\ge R\) onto \(f\ge R\).
It is smooth through each closed cut simplex using the affine piece of
\(p\) there. The restrictions on the outer facets of the core have
the form \(\Psi(y(z),R)\), with \(z\) in a straight reference facet.
Projection by the inverse flow gives compatible smooth bi-Lipschitz
charts \(z\mapsto y(z)\) of \(\Sigma\). All bounds on these finitely
many pieces are now fixed.

\paragraph{The product grid.}
Over each reference facet adjoin a prism with coordinate \(0\le r\le R\),
attaching \(r=R\) to the core. The plane \(r=0\) will map to the true
boundary. Use the ordered subdivision of Section~\ref{sec:assembly}
on the core, with distinct vertex heights and affine height function
\(g\). Over a facet adjoin \(r/R\) to the \(d-1\) cumulative coordinates,
splitting the prism according to its position among them. On this
prism use the height \(g(z)+1-r/R\). It agrees with the core order at
the interface and decreases strictly along every increasing coordinate
chain. Thus successive ordered refinements give the dyadic product grid
split by ordering fractional parts, also on all shared faces.
In each horizontal grid band every full simplex has one vertical chain
edge and \(d-1\) horizontal chain edges. Its projection is one
tangential grid simplex.

Take a large integer \(m\) and put \(\delta_j=R2^{-m-j}\) for \(j\ge0\).
Use level \(m\) as the initial finite mesh. In the following estimates
the variables are the original \(z,r\), so level \(m+j\) has diameters
comparable to \(\delta_j\) and bounded shape with constants independent
of \(m,j\). Write \(I_j\) for tangential linear nodal interpolation at
that level and abbreviate \(b(y(z))\) by \(b\). Then
\[
 \|I_j b-b\|_\infty\le C_b\delta_j,\qquad
 \|D_z I_j b\|_\infty\le C_b
\]
by the Lipschitz bound and the shape of the simplices.
Choose \(A>3C_b+1\) and put \(b_j=I_j b+A\delta_j\).
For large \(m\) all \(b_j<R/2\), and
\[
 b_j>b,\qquad
 A-3C_b\le\frac{b_j-b_{j+1}}{\delta_j-\delta_{j+1}}\le A+3C_b .
\]

\paragraph{An exact preliminary map.}
On \(\delta_{j+1}\le r\le\delta_j\) define \(\beta\) by affine
interpolation on level \(m+j+1\), with traces \(b_{j+1},b_j\) on the
two planes. On \(\delta_0\le r\le R\) use level \(m\), interpolating
at the nodes the values
\[
 b_0(z)+\frac{r-\delta_0}{R-\delta_0}\big(R-b_0(z)\big).
\]
These prescriptions agree on shared faces because each coarser trace
restricts affinely to the finer tangential grid. Vertical chain edges
give \(0<c\le\partial_r\beta\le C\), and the horizontal chain edges
give \(|D_z\beta|\le C\). The extension \(\beta(z,0)=b(y(z))\) is
continuous by the interpolation bounds. These derivative estimates
give Lipschitz estimates on each whole prism by considering segments
first at positive \(r\), where only finitely many layers are met, then
passing to the boundary. In particular
\[
 c|r-r'|\le|\beta(z,r)-\beta(z',r')|+C|z-z'|.
\]
Consequently \(\overline G(z,r)=\Psi(y(z),\beta(z,r))\) is uniformly
bi-Lipschitz on each prism. It covers exactly the interval from the
boundary to the core on each flow line. Join it to the smooth core
realization, also denoted by \(\overline G\). On every simplex used
to define \(\beta\), the second derivatives of \(\overline G\) are
bounded independently of \(m,j\), since \(\beta\) is affine there
with bounded gradient. The same bound holds on the refined core.

\paragraph{One trace per interface.}
On the core and on \(r\ge\delta_0\) in the prisms take \(G\) to be
the level-\(m\) affine nodal interpolant of \(\overline G\).
At \(r=\delta_j\) prescribe the single trace
\[
 A_j=I_j\big(\Psi(y(\cdot),b_j(\cdot))\big).
\]
On the layer between \(\delta_{j+1}\) and \(\delta_j\) interpolate
\(A_{j+1},A_j\) at the vertices of its level-\((m+j+1)\) simplices.
The finer grid uses the values of the coarser interpolated trace,
even at newly created nodes. This ensures exact matching on both
sides of every interface, including \(r=\delta_0\).
Set \(G=\overline G\) at \(r=0\).

On each tangential cell at level \(m+j\) the function defining
\(A_j\) has bounded second derivatives. Thus the prescribed nodal
values in the layer differ from those of \(\overline G\) by at most
\(C\delta_j^2\). The interpolation error and the bound
\(C/\delta_{j+1}\) on the gradients of the barycentric coordinates give
\[
 \|G-\overline G\|_\infty\le C\delta_j^2,\qquad
 \|D(G-\overline G)\|_\infty\le C\delta_j
\]
on each simplex of this layer. On the rest of the mesh the same
estimates hold with \(\delta_0\). They prove continuity up to \(r=0\)
and, by the segment argument above, a Lipschitz bound \(C\delta_0\)
for the difference on each closed prism.

On the physical domain put \(e=G\circ\overline G^{-1}-\mathrm{id}\)
and extend by zero outside. On each of the finitely many closed
prism images, core cell images and the closed exterior its Lipschitz
constant is at most \(C\delta_0\). The same bound holds globally.
Indeed on a segment, from its current point go to the last point
of a covering piece containing that point, choosing the furthest
such endpoint. Unless already at the end, one piece containing the
current point reaches further by finiteness and closedness. A piece
used for a step cannot be used for a later positive step. Summing
the bounds proves the assertion. Choose \(m\) so \(C\delta_0<1/2\).
The map \(\mathrm{id}+e\) is bi-Lipschitz and onto by the contraction
equation \(x=y-e(x)\). It fixes \(\Omega^c\), so \(G\) is an exact
realization of the same domain. The infinitely many affine pieces
near \(r=0\) specify a single map on the finite initial mesh.

\paragraph{Refinement and insertion.}
At level \(m+n\) all cells in \(r\ge\delta_n\) refine cells on which
\(G\) is affine, since each layer there uses a grid of level at most
\(m+n\). The remaining cells lie in \(0\le r\le\delta_n\).
Each has a vertical edge with one endpoint at \(r=0\), hence an actual
boundary vertex. There are at most \(d\) such cells per tangential
simplex, giving \(O(\delta_n^{1-d})\) in total.

Choose \(K\) inside the affine part of the core, making a fixed
preliminary refinement if needed. Apply the construction of
Section~\ref{sec:nested} there. At cumulative level \(n=n_J\) after
the initial mesh, the prisms keep the direct grid and all insertion
cells and their descendants are affine. Every new reference simplex
lies in an old one with the same \(G\), so every old pullback polynomial
restricts to a polynomial of degree at most $k$ on each new cell.
This gives inclusion of the full spaces.
The size and placement estimates \eqref{eq:sizes}--\eqref{eq:placed}
hold unchanged up to structural constants. Thus the same linear
choice of \(n_J\) gives the bounds on \(h_{\min,J},h_{\max,J},L_{h_J}\)
and the sources, with disjoint sites shrinking to \(p_*\).
Since \(h_{\max,J}\le C\delta_{n_J}\), the count implies
\eqref{eq:layercount} by \(1-d<0\) and \(|T|\le C_d h_{\max,J}^d\).
The distance bound follows from the boundary vertex. Hence compactly
supported smooth inputs eventually interpolate entirely in affine
elements wherever they or their interpolants are nonzero, and the
density argument in Section~\ref{sec:assembly} gives convergence.

For \(d\ge3\) every integer level is available before choosing the
degree. The proof of Corollary~\ref{cor:fixed} therefore applies on this
same realization. On any one of the resulting families the two sums
\(\sum_J w_J\) and \(\sum_J w_J/J\) also belong to \(H_0^1(\Omega)\)
by \eqref{eq:small}. The first is bounded and the second is continuous
by disjointness and uniform convergence of the weighted sum. Only
the current term pairs with the supported lift on its own site,
so their projection norms are bounded below by \(c\gamma^J\) and
\(c\gamma^J/J\), respectively.
\end{proof}
\subsection{Smooth element maps and transported refinement}\label{sec:transport}
Let $d\ge2$. Suppose a finite reference complex is mapped homeomorphically by $F$
onto $\overline\Omega$, where $\Omega=\operatorname{int}\overline\Omega$
is bounded and nonempty. The boundary subcomplex maps onto the actual
boundary. Suppose the volume maps extend as regular $C^1$ maps through
each closed simplex. Require $C^m$ regularity through each closed boundary face, $1\le m\le\infty$. In particular a one-sided $C^m$ boundary
suffices by Lemma~\ref{lem:charts}. Let $\omega(t)$ be $t$ plus the
largest oscillation of $DF$ over pairs of points at distance at
most $t$ in the same original closed volume simplex, maximized
over all such simplices.

\begin{theorem}\label{thm:transport}
Under these assumptions one can choose exact mapped meshes with
the uniform metric bounds of Theorem~\ref{thm:nested},
\eqref{eq:mesh}--\eqref{eq:small} in the applicable dimensions,
and the energy convergence of Theorem~\ref{thm:main}.
Each nonaffine element has a boundary vertex and \eqref{eq:layercount}
holds. The maps are regular $C^m$ through closed cells, with
\begin{equation}\label{eq:derivatives}
 |\det DX_T|\asymp h_T^d,\quad
 \|D^r X_T\|_\infty\le C_r h_T^r,\quad
 \|D^r X_T^{-1}\|_\infty\le C_r h_T^{-1}
 \qquad(1\le r\le m).
\end{equation}
For $m=\infty$ one family works at every finite order.
For boundary face maps of class $C^{m,\alpha}$, $0<\alpha\le1$,
the top derivative seminorms are bounded by $C h_T^{m+\alpha}$
and $C h_T^{-1}$, respectively. For $C^{1,1}$ this includes
weak second derivatives.

There are ambient bi-Lipschitz maps $\Theta_J$ fixing $\Omega^c$.
Writing $\Theta_0=\mathrm{id}$, $V_0$ for the supplied full space
and $\Phi_{ij}=\Theta_j\Theta_i^{-1}$, we have for $0\le i<j$
\[
 \Phi_{j\ell}\Phi_{ij}=\Phi_{i\ell}\quad(j<\ell),\qquad
 \{v\circ\Phi_{ij}^{-1}:v\in V_i\}\subseteq V_j .
\]
The mesh at $j$ refines the transported mesh at $i$. For $t=h_{\max,J}$,
\begin{equation}\label{eq:motions}
 \|\Theta_J-\mathrm{id}\|_\infty\le Ct\omega(Ct),\qquad
 \operatorname{Lip}(\Theta_J-\mathrm{id})\le C\omega(Ct).
\end{equation}
The same estimates hold for inverses and, for $1\le i<j$, for
$\Phi_{ij}^{\pm1}$ with $t=h_{\max,i}$. Interstage maps are piecewise
$C^m$. The maps from the initial mesh need only be piecewise $C^1$.
\end{theorem}

\begin{proof}
We explain first how to fit the boundary without differentiating
the original volume maps more than once. For background on polynomial
extensions from a simplex boundary see \cite[Section~2.2]{FW}.
We give the regularity argument since derivatives at corners matter here.

\paragraph{Extending data from a face.}
For each positive-dimensional face $I$ choose a distinguished vertex
$i$ consistently. In any containing simplex use barycentric coordinates
$\lambda$, put $a=\lambda_i$, and move the mass of the vertices outside
$I$ to $i$. On $I$ the resulting coordinates are
$u=a+\sum_{v\notin I}\lambda_v$ at $i$, the unchanged coordinates
$y$ at all but one other vertex, and the remaining coordinate obtained
by subtraction. For $f$ on $I$ vanishing on its relative boundary set
\[
 E_I f=\frac{a}{u}f(u,y)\quad (u>0),\qquad E_I f=0\quad(u=0).
\]
This agrees with $f$ on $I$, vanishes on faces missing a vertex of $I$,
and restricts to the same formula on every containing face.
Polynomial degree is preserved as an upper bound by divisibility by $u$.

The operator is bounded in $C^m$ on unit simplices. To see the cancellation,
differentiate $r$ times in $a$, another $n-r$ times in the outside
coordinates and with multi-index $\beta$ in $y$. For $n>0$ write
$g=\partial_u^n\partial_y^\beta f$ and
$Q=\int_0^1 t^{n-1}g(tu,y)\,dt$. The derivative equals
\[
 \frac au\big(g(u,y)-nQ\big)+rQ .
\]
Indeed $\partial_u^{n-1}(\partial_y^\beta f/u)=Q$ by the fundamental
theorem of calculus, and differentiating $u(f/u)=f$ gives the formula.
The bracket tends uniformly to zero at $u=0$. For $n=0$ use the
zero trace of $\partial_y^\beta f$ there. For a top derivative of
Hölder exponent $\alpha$, the bracket is $O(u^\alpha)$ and has
bounded $\alpha$-seminorm. The change of $a/u$ between two points at
distance $\delta$ is bounded by $C\min(1,\delta/\max(u,u'))$
when the larger denominator is positive. Multiplication therefore
preserves the seminorm bound, also for $n=0$.

These closed-simplex derivatives give neighborhood extensions.
On patches with one barycentric coordinate bounded below, reflect
across the remaining coordinate planes one at a time, using
$\sum_{\ell=1}^{m+1}c_\ell v(-\ell x)$ for $x<0$, where
$\sum_\ell c_\ell(-\ell)^j=1$ for $0\le j\le m$.
The Vandermonde system is invertible. On sufficiently small patches
the positive slack accommodates the reflections. A smooth partition
of unity finishes the extension. For smooth data directly use
$f/u=\int_0^1\partial_u f(tu,y)\,dt$ with a smooth extension of $f$.

\paragraph{Reconstruction.}
On a reference subdivision $\mathcal S$ start with the affine vertex
interpolant $I_{\mathcal S}F$. In increasing dimension, for each actual
boundary face $I$ add $E_I$ of the discrepancy between $F$ and the
current trace on $I$, on all incident simplices. The discrepancy has
zero relative boundary values. The resulting map $\mathcal B_{\mathcal S}F$
is compatible and exact on the boundary. It is affine on every cell
having no positive-dimensional boundary face. On a unit reference
cell the operation is linear and bounded at each available order,
reproduces affine functions and maps polynomials of degree at most
$j$ to polynomials of degree at most $j$ for $j\ge1$. Only a bounded
number of faces enter a cell.

For the initial complex $\mathcal K$, put $g=\mathcal B_{\mathcal K}F$.
This piecewise $C^m$ comparison need not be injective. Since $g=F$
on the boundary,
\[
 \mathcal B_{\mathcal S}F
 = I_{\mathcal S}(F-g)+\mathcal B_{\mathcal S}g .
\]
On a reference cell of diameter $s$ and bounded shape, pull back
to the unit simplex. Subtracting a degree-$(r-1)$ Taylor polynomial
of $g$ leaves a $C^r$ norm at most $C_rs^r$. Its polynomial part
after reconstruction has zero derivative of order $r$. This proves
the forward bounds for $r\ge2$. Subtraction at degree $m$ proves
the Hölder bound, including $m=1$. For first derivatives use affine
subtraction directly on $F$. In unit coordinates the $C^1$ difference
between the reconstruction and $F$ is at most $Cs\omega(Cs)$.

\paragraph{Exactness and estimates.}
On the old physical cells define
$e=(\mathcal B_{\mathcal S}F-F)\circ F^{-1}$ and extend by zero outside.
The finitely many initial maps have whole-cell lower metric bounds
by compactness, injectivity and regularity. Hence for $t=\max s$
we have $\|e\|_\infty\le Ct\omega(Ct)$ and a Lipschitz bound
$C\omega(Ct)$ on each closed piece. The segment argument of
Section~\ref{sec:layer} gives the global bound. On a fine enough
mesh $\Theta=\mathrm{id}+e$ is an ambient homeomorphism by contraction
and fixes the complement. It maps $\Omega$ onto itself, and
$h_T\asymp s$. Full rank persists through the closed cells.
The inverse first derivative is $O(h_T^{-1})$. At order $r\ge2$,
differentiate $X_T\circ X_T^{-1}=\mathrm{id}$. Each term other
than the leading one is a forward derivative of order $j\ge2$
times $j$ lower inverse derivatives. Induction bounds this by
$C h_T^j h_T^{-j}$. Solving for the highest derivative gives
\eqref{eq:derivatives}. For the Hölder estimate, the normalized
factors $h_T^{-j}D^jX_T\circ X_T^{-1}$ are uniformly Lipschitz
for $j<m$ by the next derivative and the whole-cell inverse bound,
and uniformly $\alpha$-Hölder for $j=m$. The same induction using
products and inversion of the normalized first derivative gives
the asserted inverse seminorm.

\paragraph{Insertion after reconstruction.}
Use the ordered reference refinements of Section~\ref{sec:nested}.
Choose the sites in the interior of one macro simplex.
At stage $J$ refine the preceding final reference mesh to cumulative
level $n_J$, then reconstruct. The unused site $A_{n_J}$ has an
affine physical map. Its image has bounded shape and diameter
comparable to $2^{-n_J}$. Use the uniform affine construction in
the proof of Theorem~\ref{thm:bg} in that image and pull the
subdivision back by this affine map. Keep the map unchanged on all
the new children. Resampling $F$ there could destroy the current
construction. At the next stage the older insertions can safely be
reconstructed.

The new reference shapes are uniformly controlled by the affine
metric bounds on these untouched sites, independently of earlier
insertions. More explicitly, the bounds on $I_{A_n}F$ use only
the original $F$ and the fixed shape of $A_n$. Fix the resulting
shape bound on new cells and their ordered descendants before
choosing the initial level for the global reconstruction.
As in Section~\ref{sec:nested}, comparing each descendant with
its creation cell gives \eqref{eq:sizes}--\eqref{eq:placed} and
$h_{\max,J}\asymp 2^{-n_J}$. For the lower bound, a longest edge
of the new affine site belongs to a facet since $d\ge2$.
That facet remains whole, so one final simplex contains the edge.
The same linear choice of levels works.
Only the uniform boundary grid can have nonaffine cells.
Its boundary faces number $O(2^{(d-1)n_J})$, with bounded incidence by
the reference shape bound. This proves \eqref{eq:layercount}.
Interior approximation follows as in Section~\ref{sec:layer}.

Bi-Lipschitz composition preserves $H_0^1$ by boundedness in $H^1$,
density and interior mollification of compactly supported Lipschitz
functions. The final reference subdivisions are nested. Put $G_i=\Theta_i\circ F$
and $e_i=\Theta_i-\mathrm{id}$. Then
\[
 (v\circ\Phi_{ij}^{-1})\circ G_j=v\circ G_i,\qquad
 \Phi_{ij}-\mathrm{id}=(e_j-e_i)\circ\Theta_i^{-1}.
\]
The first identity reduces inclusion to restriction of polynomials.
It also explains why the subdivision refines the transported mesh.
The second gives \eqref{eq:motions} at the coarser scale for the
interstage maps and their inverses, since $h_{\max,j}\le C h_{\max,i}$
for $j>i\ge1$. On each fine cell $\Phi_{ij}=G_j\circ G_i^{-1}$
in the corresponding coordinates. This gives the claimed piecewise
regularity, and the cocycle follows by composition.
\end{proof}

\paragraph{Disjoint physical supports.}
One can keep the physical sites disjoint even though the maps vary.
On $A_n$ the barycentric coordinate of $v_*$ in the fixed reference
simplex ranges from $2^{-n}$ to $2^{1-n}$. Levels at least two apart
are separated by at least $c2^{-n}$ at the earlier level $n$.
The original macro map preserves this lower bound up to a constant,
and the affine interpolant moves its image by $o(2^{-n})$.
Starting sufficiently late therefore gives disjoint physical sites.
In $d\ge3$ the two fixed sums at the end of Section~\ref{sec:layer}
work on these meshes too. The pairing is taken in the actual
physical coordinates, regardless of whether the transports move
the supports.

\paragraph{Preparing the initial mesh once.}
Alternatively, freeze one sufficiently fine reconstruction with
transport $T_0$. It is as close to the identity in supremum and
displacement Lipschitz norm as desired. Apply the theorem to that
realization with sites in one of its affine interior cells.
The total maps from the supplied initial mesh are now
$\Theta_J T_0\to T_0$, with \eqref{eq:motions} relative to the
prepared mesh using its own derivative modulus. The initial space
is still included after transport. All later transports fix the chosen
affine region pointwise. Thus $C^{1,\alpha}$ prepared data give rates
$O(h_{\max}^{1+\alpha})$ and $O(h_{\max}^{\alpha})$, even for a
supplied volume mesh that was only $C^1$. The common input argument
of Corollary~\ref{cor:fixed} applies there.

\paragraph{A fixed Hölder continuous input on the same meshes.}
In $d\ge3$ the separated physical sites give more than continuity.
Fix one of the above sequences with $n_J=N+M_0J$, $M_0\ge2$,
starting late enough for the separation just proved. Put
$\tau=\min_i t_i$, $A=2^{M_0}/\tau$. Each source consists of
disjoint profiles of scale at least $c2^{-n_J}\tau^J$. Thus
$\|\nabla w_J\|_\infty\le C A^J$. By \eqref{eq:contract}
and \eqref{eq:seed},
\[
 \gamma^2\le\theta B^2\le
 \frac{\theta}{\tau}\sum_i r_i|\beta_i|t_i\le\frac{\theta}{\tau}.
\]
In particular $0<\log\gamma/\log A<1/2$. For any
$0<\alpha<\log\gamma/\log A$ take
\[
 a_J=A^{-\alpha(J-1)},\qquad U_\alpha=\sum_{J\ge1}a_Jw_J .
\]
Each summand has $\alpha$-Hölder seminorm at most
$a_J(CA^J)^\alpha=(CA)^\alpha$ by the value and gradient bounds.
Across different supports the difference is bounded by the larger
of the two nonnegative values, so the same estimate holds for the sum.
Disjointness and \eqref{eq:small} give
\[
 0\le U_\alpha\in H_0^1(\Omega)\cap C_c^{0,\alpha}(\Omega),\quad
 \|U_\alpha\|_\infty=1,\qquad
 \|\nabla U_\alpha\|_2\le C_E/\sqrt3 .
\]
The local test again gives $\|R_{h_J}U_\alpha\|_\infty\ge
c A^\alpha(\gamma A^{-\alpha})^J$.
In particular $\alpha=\log\gamma/(2\log A)$ gives
$c\gamma^{(J+1)/2}$ without passing to a subsequence.
Here the exponent and the input may depend on the grading.
Corollary~\ref{cor:fixed} chooses a continuous input before grading.
\section{Polynomial approximation of the boundary}\label{sec:polynomial}
We first treat smooth boundaries and prescribed polynomial meshes.
For straight meshes on general Lipschitz domains, or for domains
with corners and curved faces, see Section~\ref{sec:fitted}.
The integer degree $q\ge1$ of the geometry can be chosen independently of the
solution degree $k$. For $q=1$ we require straight elements whose
boundary vertices lie on the true boundary. For $q=k$ we obtain
isoparametric elements. For every $q$ the Ritz equation is solved
on the domain enclosed by the approximate boundary.

Let $d\ge2$ and let $\Omega$ be a bounded nonempty open set. On the computational
domain $\Omega_J$ use
\[
 \begin{aligned}
 V_J&=\{v\in H_0^1(\Omega_J):v\circ X_T\in\mathbb P_k
                   \text{ on every reference element}\},\\
 a_{\Omega_J}(R_Ju,v)&=a_{\Omega_J}(u,v)\qquad(v\in V_J),\quad R_Ju\in V_J .
 \end{aligned}
\]
The last equation makes sense for $u\in H^1(\Omega_J)$ even if its
trace is nonzero. For domains inside a fixed ball $B$, let $E_D$
denote zero extension from $H_0^1(D)$ to $H_0^1(B)$.

\begin{theorem}[Boundary interpolation]\label{thm:poly}
Let $q\ge1$ be an integer. Assume one-sided boundary regularity
\[
 C^{q,1-}=\bigcap_{0<\alpha<1} C^{q,\alpha},
\]
where the Hölder constants may depend on $\alpha$. Before $k,\Lambda,\nu$
one can choose background meshes and a compact set $K\Subset\Omega$.
For every $k\ge1$ and every $\Lambda>0,\nu>1$ there are refinements of
selected backgrounds with \eqref{eq:mesh}--\eqref{eq:strong} and,
for $d\ge3$, \eqref{eq:small}, using the actual domains $\Omega_J$
and $K\Subset\Omega_J$ throughout. We view $w_J$ as a smooth
function on $\mathbb R^d$ by zero extension. The closed background
elements selected for insertion are pairwise disjoint and accumulate
at one point. For each $k$ the growth, energy, shape and geometry
constants are fixed before $\Lambda,\nu$. The selected levels and
the constant in the bound for $L_{h_J}$ may depend on both.

The compatible maps are polynomials of degree at most $q$. Every
boundary Lagrange node of degree $q$ lies on $\partial\Omega$.
The metric bounds are uniform, $\rho_T\asymp h_T$,
$|\det DX_T|\asymp h_T^d$, and
\begin{equation}\label{eq:polymap}
 \begin{aligned}
 \|D^rX_T\|_\infty&\le C_rh_T^r\quad(1\le r\le q),
 & D^{q+1}X_T&=0,\\
 \|D^rX_T^{-1}\|_\infty&\le C_rh_T^{-r}\quad(1\le r\le q+1).
 \end{aligned}
\end{equation}
There are uniformly bi-Lipschitz ambient homeomorphisms $\Theta_J$
taking $\Omega$ to $\Omega_J$. For $t=h_{\max,J}$,
\begin{align}
 \|\Theta_J-\mathrm{id}\|_\infty &\le Ct^{q+1},&
 \operatorname{Lip}(\Theta_J-\mathrm{id})&\le Ct^q,\label{eq:polymotion}\\
 d_H(\overline{\Omega_J},\overline\Omega)
 +d_H(\partial\Omega_J,\partial\Omega)&\le Ct^{q+1}.\notag
\end{align}
Here $d_H$ denotes Hausdorff distance. The domains have uniform
one-sided Lipschitz charts with a common radius and slope bound. At almost every $y=\Theta_J(x)$ on
$\partial\Omega_J$, for \emph{every} nearest $p\in\partial\Omega$,
the outward unit normals satisfy
\begin{equation}\label{eq:polynormal}
 |n_J(y)-n(x)|+|n_J(y)-n(p)|\le Ct^q .
\end{equation}
No containment direction or uniqueness of nearest points is required.

For each $u\in H_0^1(\Omega)$, both
\begin{equation}\label{eq:polyenergy}
 E_{\Omega_J}R_J((E_\Omega u)|_{\Omega_J}),
 \qquad E_{\Omega_J}R_J(u\circ\Theta_J^{-1})
 \longrightarrow E_\Omega u\quad\text{in }H_0^1(B).
\end{equation}
The transported projection pulled back by $\Theta_J$ converges to
$u$ in $H^1(\Omega)$. On a smooth domain one initial smooth realization
works for every $q$. This construction requires no nesting between stages.
Section~\ref{sec:fitted} provides a separate construction with
nested spaces after pullback.
\end{theorem}

\paragraph{One projection estimate for both inputs.}
Write $P_J$ for the orthogonal projection in the Dirichlet
inner product of $H_0^1(B)$ onto $E_{\Omega_J}V_J$. Given
$u\in H_0^1(\Omega)$, put $f=E_\Omega u$ and
$f_J=E_{\Omega_J}(u\circ\Theta_J^{-1})$.
The two terms on the left of \eqref{eq:polyenergy} are $P_J f$
and $P_J f_J$. Indeed the zero-extended tests have zero gradient
almost everywhere outside $\Omega_J$. This identification also
explains why the restriction of $f$ needs no boundary condition.
Writing $\|v\|_a=\|\nabla v\|_{L^2(B)}$, we have
\begin{equation}\label{eq:ambient}
 \|P_J f_J-f\|_a\le \|f_J-f\|_a+
 \underbrace{\inf_{v\in V_J}\|E_{\Omega_J}v-f\|_a}_{\|P_J f-f\|_a}.
\end{equation}
Thus we need approximation of the fixed datum and convergence of
the transported data. Poincaré's inequality gives the full norm.
Uniform bi-Lipschitz bounds then give pullback convergence by
composing $R_J(u\circ\Theta_J^{-1})-u\circ\Theta_J^{-1}$ with $\Theta_J$.

\subsection{A criterion for given polynomial meshes}
\begin{theorem}\label{thm:polybg}
Suppose that before choosing $k,\Lambda,\nu$ we are given,
for all sufficiently large integers $m$,
compatible fitted polynomial meshes of degree at most $q$ on
$D_m\subset B$, with every compact subset of $\Omega$ eventually
contained in $D_m$. Assume uniform physical shape regularity, the
forward bounds in \eqref{eq:polymap} for $2\le r\le q$, and the
following bounds on the \emph{background} diameters
\begin{equation}\label{eq:polybg}
 h_{\max,m}\asymp 2^{-m},\qquad
 \log_2(1/h_{\min,m})=m+o(m).
\end{equation}
Then changing just one interior element on each chosen level gives
the instability and support conclusions of Theorem~\ref{thm:poly},
uniform metric, inradius and Jacobian bounds, and \eqref{eq:polymap}.
The domains, boundary elements and any given boundary estimates as
in that theorem are preserved up to structural constants. The first
convergence in \eqref{eq:polyenergy} holds. The second holds whenever
the transported inputs themselves converge strongly after extension.
\end{theorem}

\begin{proof}
We first recover the metric assumption needed for local refinement.
\paragraph{Metric control from physical shape.}
In fact for $C^2$ maps it suffices for the metric assertion that
$\eta_m=\max_T h_T^{-1}\|D^2X_T\|_\infty\to0$.
Translate and divide by $h_T$. On the unit simplex the resulting
map is within $C\eta_m$ in value and derivative of its affine tangent
at the barycentre. The linear part is bounded since the image has
diameter one. Its smallest singular value is bounded below, since
otherwise the image would be contained in a slab of width at most
$C(\sigma_{\min}+\eta_m)$, contradicting the inball.
Subtract the tangent and integrate on segments to get both metric
bounds. This gives the determinant estimate. For polynomial maps
the forward assumptions give $\eta_m\le C h_{\max,m}$.
On the normalized image differentiate the inverse identity successively.
The normalized derivatives and the inverse first derivative are bounded,
giving the inverse bound $C_r h_T^{-r}$ at every fixed order after
scaling back. Higher forward powers are separate hypotheses. For
instance $X(\xi)=s\xi+s^2\xi_1^3e_1$ on the unit simplex has bounded
shape, diameter comparable to $s$ and second derivative $O(s^2)$,
but third derivative of size $6s^2$.

\paragraph{Choosing elements.}
Inside a fixed compact ball in $\Omega$ choose $x_*$ and place the
centres $x_m=x_*+4b2^{-m}e_1$ where $h_{\max,m}\le b2^{-m}$.
The closed balls about $x_m$ of radius $b2^{-m}$ are disjoint.
A cell containing $x_m$ lies in this ball, and its diameter $s_m$
is at least $h_{\min,m}$. For any $1<p<\nu$, \eqref{eq:polybg} gives
\[
 s_m\ge h_{\min,m}\ge a_p h_{\max,m}^p
                  \ge\Lambda h_{\max,m}^\nu
\]
for all sufficiently large $m$, with $a_p>0$. Thus we may use
Corollary~\ref{cor:hostwindow} with $r=p$ and the levels
$m=m_0+MJ$ specified just after its proof. This gives the grading,
growth and energy bounds. By Theorem~\ref{thm:host} the maximum
diameter changes by at most a factor of two, and the derivative
estimates \eqref{eq:polymap} persist under affine restriction.
In particular the new nodes must be evaluated using the original
polynomial map. The chosen cells are disjoint and converge to $x_*$.

\paragraph{Approximation on varying domains.}
If the reference subcell has diameter $\sigma$, affine restriction
multiplies the second derivative bound by at most $C\sigma^2$
and the physical diameter by a factor comparable to $\sigma$.
Thus the normalized second derivative on every child is at most
$C\sigma\eta_m$, even under the weaker condition $\eta_m\to0$. For $w\in C_c^\infty(\Omega)$
extended by zero, the reference-linear nodal interpolant belongs
to the full space eventually. Indeed the support has a fixed interior
buffer and all reference faces match. The second derivative of
$w\circ X_T$ is bounded by $C_w(h_T^2+\eta_m h_T)$, so the physical
gradient error is bounded by $C_w(h_T+\eta_m)$, enlarging the constant
after refinement. Integration on $B$ and density prove approximation
of $E_\Omega u$ by $E_{D_m}V_m$ in $H_0^1(B)$. Now apply \eqref{eq:ambient}.
\end{proof}

\subsection{Construction of the fitted backgrounds}
\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Use the map $G$ of Appendix~\ref{sec:charts} on both sides of the
polyhedral boundary in a sufficiently large box. The same flow height
belongs to every $C^{q,\alpha}$, $\alpha<1$, by transversality and
the implicit function theorem in finitely many charts. The map is
fixed, piecewise regular on the finite initial triangulation and
identical near the box boundary and on an interior ball.
Let $\omega_q(t)$ be $t$ plus the maximum oscillation of $D^qG$
over pairs of distance at most $t$ in any single closed macro simplex.
On a uniform level of size $\delta$ take the degree-$q$ nodal
interpolant $G_\delta$ and extend it by the identity outside the box.
Taylor subtraction on reference simplices and boundedness of
the fixed nodal basis give
\begin{equation}\label{eq:budget}
 \|G_\delta-G\|_\infty\le C\delta b(\delta),\qquad
 \operatorname{Lip}(G_\delta-G)\le C b(\delta),\qquad
 b(\delta)=\delta^{q-1}\omega_q(C_0\delta).
\end{equation}
For the derivative bound one first works on each cell and then
splits straight segments. Subtracting polynomials of degree $r-1$
also gives the forward bounds in \eqref{eq:polymap}.
The common nodes on faces give compatibility, and interpolation
on the boundary gives the required exact node values.

\paragraph{Choosing the boundary level.}
For each $m\ge1$ let $\ell(m)$ be the first integer $\ell\ge m$
such that $b(2^{-\ell})\le 2^{-qm}$. Given $s>1$, choose $\alpha<1$
with $s(q-1+\alpha)>q$. Since $b(\delta)\lesssim_\alpha
\delta^{q-1+\alpha}$, eventually $\ell(m)\le\lceil sm\rceil$.
Thus $\ell(m)=m+o(m)$. We use
\begin{equation}\label{eq:budgetlevels}
 r(0)=0,\qquad r(m)=m+\max_{1\le j\le m}\{\ell(j)-j\}
             \quad(m\ge1).
\end{equation}
The maximum is $o(m)$ by splitting off any fixed initial segment.
Since $b$ is nondecreasing, $\delta=2^{-r(m)}$ still gives
$b(\delta)\le t_m^q$ for $t_m=2^{-m}$. This choice precedes grading.
Making $r(m)-m$ nondecreasing will let us retain earlier refinements
in Section~\ref{sec:fitproof}.

\paragraph{Keeping a coarse interior simplex.}
Choose a fixed initial simplex strictly inside the ball where $G$
is the identity. Subdivide it by Lemma~\ref{lem:step} of
Appendix~\ref{sec:fitrefine} with $a=m$, $b=r(m)$ for large $m$.
Its boundary matches the uniform level-$r(m)$ grid outside.
Inside, one whole simplex of size comparable to $t_m$ remains,
and all diameters lie between $c\delta$ and $Ct_m$. The change
leaves $G_\delta$ untouched because it is the identity there.
The uniform metric bounds proved below therefore give
$h_{\max,m}\asymp t_m$ and $h_{\min,m}\gtrsim\delta$.
Together with $r(m)=m+o(m)$ this is \eqref{eq:polybg}.

\paragraph{Geometry and convergence.}
The map $\Theta=G_\delta G^{-1}$ satisfies \eqref{eq:polymotion}
by \eqref{eq:budget}, since $\delta\le t_m$ and $b(\delta)\le t_m^q$.
Indeed $\Theta-\mathrm{id}=(G_\delta-G)\circ G^{-1}$.
For large $m$ this displacement has Lipschitz constant below $1/2$,
so $\Theta$ is a homeomorphism by contraction. The displacement of the
inverse has the same supremum, so every interior compact set is
eventually contained in the image domain. In a
fixed graph chart the horizontal coordinates of its image are the
identity plus a perturbation of Lipschitz constant $O(t_m^q)$
in the graph variables. Inverting by contraction over a smaller
disk gives uniform graph bounds. Uniform displacement excludes other
sheets there and preserves the interior side.
Differentiating the displacement along the graph changes its tangent basis by
$O(t_m^q)$ almost everywhere. Uniform rank and preservation of the
interior side give the matched outward normal estimate.
For any nearest point $p$, $|x-p|\le2|\Theta(x)-x|$.
The normal is $1/2$-Hölder for $q=1$ and Lipschitz for $q\ge2$.
In either case its variation over $O(t_m^{q+1})$ is $O(t_m^q)$.
This proves \eqref{eq:polynormal} simultaneously for all nearest points.

Apply Theorem~\ref{thm:polybg}. For smooth compactly supported data,
the chain rule and \eqref{eq:polymotion} imply strong convergence
of the transported zero extensions. Uniform composition bounds and
density give it for all $u$, as required in \eqref{eq:ambient}.
\end{proof}

\subsection{A common input for a countable collection}
In $d\ge3$ the disjoint elements of Theorem~\ref{thm:polybg} already
give two fixed inputs on each family. For bounded real coefficients
$a_J$, the sum $\sum_J a_Jw_J$ belongs to $H_0^1(\Omega)\cap
L^\infty(\Omega)$ by \eqref{eq:small} and disjointness. It is continuous
if $a_J\to0$. The local test in \eqref{eq:hostdual} pairs only with
its own source, so the projection has maximum norm at least
$c|a_J|\gamma^J$. Here the compact ball used to choose all the
elements is inside every selected domain. Taking $a_J=1$ or
$a_J=1/J$ gives the two assertions. The next result chooses a
single continuous input before selecting the family.

\begin{corollary}\label{cor:countable}
Suppose $d\ge3$. Fix a nonempty countable collection of background families
as in Theorem~\ref{thm:polybg} for the same $\Omega$, possibly with
different geometry degrees. For each $\epsilon>0$ there exists
$0\le U\in C_c(\Omega)\cap H_0^1(\Omega)$, smooth off one point,
with $\|U\|_\infty=1$ and $\|\nabla U\|_2<\epsilon$, chosen before
$k$, the member of the collection and the grading parameters.
For each such choice, refinements satisfying Theorem~\ref{thm:polybg}
can also meet $\|R_JU\|_\infty\ge c\gamma^J$ with $c>0,\gamma>1$ depending on the chosen degree and family but independent of grading. Their zero-extended projections of $U$ converge in
energy to $U$. In particular on smooth domains $U$ may precede both
$k$ and $q$.
\end{corollary}
\begin{proof}
Shift the levels of each family separately so that a single compact
ball is available and $h_{\max,m}\le b2^{-m}$ for one common $b$.
Use the disjoint balls of the preceding construction, taking $b$
small by further shifts. Assign the pairs (degree, family) to rows
as in Corollary~\ref{cor:fixed}, each pair occurring for arbitrarily
large row indices $i\ge1$. For generation $n\ge1$ use $m_{i,n}=2^i(2n-1)$.
These levels are distinct, so their physical sites are disjoint
even across families. By \eqref{eq:hostsignal} the gradient norm
is at most $C2^{-(d-2)m_{i,n}/2}B_*^n$ with constants for that pair.
Apply the row selection and summation of Corollary~\ref{cor:fixed}
with these constants and tolerance $\epsilon$. It gives the required
$U$ with weight $m_*/m_{i,n}$ at each retained site, where $m_*$
is the smallest retained level.

For the requested pair take $1<p<\nu$ and a retained row with
$2^{(\nu-p)2^i}\rho>1$. For the completed meshes on this row,
\[
 \frac{h_{\min}}{h_{\max}^\nu}
 \ge c_{p,\nu}2^{(\nu-p)m_{i,n}}\rho^n
 \ge c_{p,\nu}\big(2^{(\nu-p)2^i}\rho\big)^n,\qquad
 L_h=O_i(1+n).
\]
Thus the grading holds on a tail. By \eqref{eq:hostdual} the
active test sees only its own term, giving the lower bound
$c_*\gamma^n m_*/m_{i,n}$. Take $n=2J+N$ as in Corollary~\ref{cor:fixed}.
Energy convergence is the first assertion of \eqref{eq:polyenergy}.
This argument concerns the same physical function on all selected
domains. Transporting a function which the maps move would require
a separate pairing argument.
\end{proof}
\subsection{Boundary nodes and nested spaces on varying domains}\label{sec:fitted}

A Lipschitz graph suffices to place every boundary vertex on the
true boundary with first-order accuracy in position. Higher accuracy
depends on how the mesh treats the joins between smooth pieces.
In both cases we can preserve the full finite element spaces under
refinement by identifying all domains with $\Omega$.

Write $\Gamma=\partial\Omega$. For an ambient bi-Lipschitz
homeomorphism $\Theta_J$ taking $\Omega$ to $\Omega_J$, put
\[
 V_J^\ell=\{v\circ\Theta_J:v\in V_J\}\subset H_0^1(\Omega).
\]
Composition preserves the zero boundary condition as in
Section~\ref{sec:transport}. Inclusion $V_J^\ell\subseteq V_{J+1}^\ell$
transports $v\in V_J$ to $v\circ\Theta_J\circ\Theta_{J+1}^{-1}\in
V_{J+1}$. We still integrate on $\Omega_J$ in the Ritz equation.
We require neither containment of the domains nor inclusion of
the zero-extended spaces.

\begin{theorem}[Boundary nodes on a Lipschitz domain]\label{thm:straight}
Let $\Omega$ be bounded and nonempty with one-sided Lipschitz
boundary, $d\ge2$. Fix any geometry degree $q\ge1$. For every
$k\ge1$ and every $\Lambda>0$, $\nu>1$, there are polynomial meshes
of degree at most $q$ with strong instability in the sense of
Section~\ref{sec:exact} and all the following properties.

\emph{Boundary fit.} Every boundary Lagrange node of degree $q$
lies on $\Gamma$. In particular $q=1$ gives straight simplices
with every boundary vertex on $\Gamma$. The domains have uniform
one-sided Lipschitz charts. Uniformly bi-Lipschitz ambient maps
$\Theta_J$ take $\Omega$ onto $\Omega_J$, preserve the topology
of the domain and its complement, and equal the identity near
the common compact support region $K$ and outside a fixed ball.
The inputs $w_J$ have pairwise disjoint supports accumulating at
one point of $K$. We have
\begin{equation}\label{eq:linearfit}
 \|\Theta_J-\mathrm{id}\|_\infty+
 d_H(\overline{\Omega_J},\overline\Omega)+
 d_H(\partial\Omega_J,\Gamma)\le C h_{\max,J}.
\end{equation}
The metric, inradius and Jacobian bounds of Theorem~\ref{thm:poly}
hold, with derivative estimates
\[
 \|D^j X_T\|_\infty\le C_j h_T\quad(1\le j\le q),\qquad
 \|D^j X_T^{-1}\|_\infty\le C_j h_T^{-j}\quad(1\le j\le q+1).
\]

\emph{Nested approximation.} On these same meshes,
\begin{equation}\label{eq:liftfit}
 V_J^\ell\subseteq V_{J+1}^\ell,\qquad
 \overline{\bigcup_J V_J^\ell}^{\,H^1(\Omega)}=H_0^1(\Omega).
\end{equation}
Both convergences in \eqref{eq:polyenergy} hold, and
$(R_J(u\circ\Theta_J^{-1}))\circ\Theta_J\to u$ in $H^1(\Omega)$
for every $u\in H_0^1(\Omega)$.
\end{theorem}

At Lipschitz regularity we make no uniform normal estimate.
For a $C^1$ boundary the position error in \eqref{eq:linearfit}
is $o(h_{\max,J})$ and the normal errors in \eqref{eq:polynormal}
are $o(1)$, as shown in Appendix~\ref{sec:fitnormals}.

For higher accuracy suppose that a finite simplicial complex
$\mathcal L$ of dimension $d-1$ parametrizes $\Gamma$ by a
homeomorphism $\beta:|\mathcal L|\to\Gamma$. Each maximal
simplex map is regular and bi-Lipschitz on its closed simplex,
with the stated differentiability up to its faces. This means that
the derivatives in affine coordinates on the relative interior extend
continuously to the closed simplex. Any Hölder bounds are imposed
there, separately on each piece. Shared faces use affine parameter
identifications. Call the images of the
proper faces of the original maximal simplices \emph{seams}.
The distinction between original faces and faces introduced by
refinement matters in the next theorem.

\begin{theorem}[Piecewise smooth boundaries and mixed seams]\label{thm:mixed}
Let $\Omega$ be as in Theorem~\ref{thm:straight}. Fix $q\ge1$
and a presentation as above of class $C^{q,1-}$ on each piece.
Let $S$ be the image of a closed subcomplex of the original
proper faces. Assume that
\begin{enumerate}[label=(\roman*),nosep]
\item on each selected face the trace of $\beta$ in its affine
parameters is a polynomial of degree at most $q$,
\item at every point of $\Gamma\setminus S$ the outward normals
extended from all incident pieces agree.
\end{enumerate}
Then all conclusions of Theorem~\ref{thm:straight} hold,
including \eqref{eq:liftfit} and both energy limits
\eqref{eq:polyenergy}. The same meshes satisfy the stronger
element bounds \eqref{eq:polymap} and the estimates
\begin{equation}\label{eq:mixedrates}
 \begin{aligned}
 \|\Theta_J-\mathrm{id}\|_\infty+
 d_H(\overline{\Omega_J},\overline\Omega)+
 d_H(\partial\Omega_J,\Gamma)&\le C h_{\max,J}^{q+1},\\
 \operatorname{Lip}(\Theta_J-\mathrm{id})&\le C h_{\max,J}^q .
 \end{aligned}
\end{equation}
The boundary subdivision respects the original pieces and
$\Theta_J$ fixes $S$ pointwise. For almost every
$y=\Theta_J(x)\in\partial\Omega_J$ and \emph{every} nearest
$p\in\Gamma$ to $y$, the points $p,x$ belong to the same connected
component of $\Gamma\setminus S$ and
\[
 |n_J(y)-n(x)|+|n_J(y)-n(p)|\le C h_{\max,J}^q .
\]
\end{theorem}

In both theorems the geometry constants precede grading. All
rates use the actual maximum diameter. We can specify the boundary
mesh at each coarse level before the solution degree and grading.

If $S=\varnothing$, the normal is continuous across all seams,
even if higher derivatives jump. If $S$ contains the entire
original skeleton of proper faces, $p$ stays in the same original
piece interior as $x$. This includes planar piecewise regular arcs
meeting at corners, since their endpoints are interpolated exactly.

The mixed case is genuinely broader in $d\ge3$. Remove a closed
cube strictly inside a ball. Use affine simplices on the inner
boundary and radial projections of triangulated cube faces on
the sphere. Select just the inner seams. The inner normal jumps,
while no nonconstant polynomial edge can lie on a sphere, as the
leading term in a sum of squares shows. Thus neither extreme choice
of $S$ suffices for this domain. Appendix~\ref{sec:fitnormals}
illustrates what can go wrong if a sharp edge moves.
For weaker piecewise regularity
and the corresponding grading ranges see Appendix~\ref{sec:weakerfit}.

\subsection{Proof of the two boundary fitting theorems}\label{sec:fitproof}

Two geometric facts separate the boundary approximation from the
interior instability. We give their constructions in
Appendices~\ref{sec:fitgeometry} and~\ref{sec:fitrefine}.

\begin{enumerate}[label=(\roman*)]
\item Fix an exact realization $F$ of a finite reference mesh
before choosing $k$ or grading. The map is bi-Lipschitz on each
closed cell and is the identity on an interior polyhedral region.
At uniform level $r$, put $\delta=2^{-r}$ and interpolate $F$
at the degree-$q$ geometry nodes to obtain $F_r$. Then
$\Theta=F_r\circ F^{-1}$ on $\overline\Omega$ extends to an
ambient homeomorphism with the stated uniform bounds and charts.
These statements apply for sufficiently large $r$.
The position error is $O(\delta)$ for Lipschitz data.
In the mixed case the displacement is $O(\delta b(\delta))$
and both its Lipschitz constant and the normal errors are
$O(b(\delta))$, with $b$ as in \eqref{eq:budget} for $F$.
Changing the subdivision inside the identity region leaves this
interpolation unchanged.
\item Start at $m_0=r_0=0$. For integer levels with
$r_J-r_{J-1}\ge m_J-m_{J-1}\ge a_0$ for a fixed $a_0$,
one can refine the preceding reference mesh, keeping the uniform
level $r_J$ outside that region and making a fresh insertion
at scale $t_J=2^{-m_J}$ inside it. With $\delta_J=2^{-r_J}$,
the diameters and inputs satisfy
\begin{align}
 h_{\max,J}&\asymp t_J,\qquad h_{\min,J}\ge c\delta_J\rho_0^J,
 \label{eq:fitmesh}\\
 \|R_Jw_J\|_\infty&\ge c\gamma^J,\qquad
 \|\nabla w_J\|_2\le C t_J^{(d-2)/2}B_k^J .\label{eq:fitinput}
\end{align}
Here $\rho_0,B_k$ are as in \eqref{eq:sizes}--\eqref{eq:placed}, writing $B_k$ for the growth factor there to distinguish it from the ambient ball $B$.
The nonnegative unit smooth inputs have disjoint sites in a fixed
$K\Subset\Omega$, accumulating at one point.
\end{enumerate}

\paragraph{Selecting the levels.}
We first prescribe the boundary level $r(m)$ for each coarse
level $m$. For Theorem~\ref{thm:straight} use $r(m)=m$.
For Theorem~\ref{thm:mixed} use \eqref{eq:budgetlevels} with
the modulus of $F$. In both cases $r(m)-m$ is nondecreasing
and $o(m)$. In the mixed case $b(2^{-r(m)})\le 2^{-qm}$, giving
the required geometry estimates by \eqref{eq:fitmesh}.

Now fix $1<s<\nu$. For $J\ge1$ set $m_J=N+MJ$ and
$r_J=r(m_J)$. On a sufficiently late tail $r_J\le sm_J$.
In both cases choose $M\ge a_0$ so that
\[
 2^{(\nu-s)M}\rho_0>1,\qquad
 2^{-M(d-2)/2}B_k\le1/2\quad(d\ge3).
\]
Indeed $h_{\min,J}/h_{\max,J}^{\nu}\ge
c_\nu 2^{(\nu-s)m_J}\rho_0^J$. Increasing $N$ enforces $\Lambda$
and all geometric smallness requirements, and $r_J=O(1+J)$
gives the logarithmic bound. This proves the quantitative
instability, including \eqref{eq:small}.

\paragraph{Lifting and energy convergence.}
Let $\mathcal S_J$ be the final reference subdivision.
The identity $F_{r_J}=\Theta_J\circ F$ holds on every cell,
including those of earlier insertions. Consequently
\begin{equation}\label{eq:fullpullback}
 V_J^\ell=\{v\in H_0^1(\Omega):
       (v\circ F)|_S\in\mathbb P_k(S)\ \text{for all }S\in\mathcal S_J\}.
\end{equation}
Indeed $(v\circ\Theta_J^{-1})\circ F_{r_J}=v\circ F$.
Restriction to children gives inclusion. The fixed-coordinate
interpolation argument of Theorem~\ref{thm:nested} gives density
because $\mathcal S_J$ is uniformly shape regular with vanishing
maximum diameter. This proves \eqref{eq:liftfit} even for $q>k$.

Set $T_Ju=E_{\Omega_J}(u\circ\Theta_J^{-1})$. We claim that
$T_Ju\to E_\Omega u$ in $H_0^1(B)$. In the Lipschitz case
\eqref{eq:tangent} applied to $F$ gives $DF_{r_J}\to DF$
almost everywhere. Thus at almost every reference point $\xi$,
\[
 D\Theta_J(F(\xi))=DF_{r_J}(\xi)\,DF(\xi)^{-1}\longrightarrow I .
\]
Bi-Lipschitz maps preserve null sets. The derivatives are uniformly
bounded, so convergence also holds in every finite $L^p(\Omega)$.
In the mixed case \eqref{eq:mixedrates} gives this directly.

For $w\in C_c^\infty(\Omega)$ extended by zero, its support lies
inside $\Omega_J$ eventually by uniform inverse displacement.
With $y=\Theta_J(x)$ the gradient difference at $y$ is
\[
 D\Theta_J(x)^{-T}\nabla w(x)-\nabla w(\Theta_J(x)).
\]
Uniform metric bounds and dominated convergence prove the claim
for $w$, then density and uniform boundedness of $T_J$ prove it
for $u$. Finally $T_J V_J^\ell=E_{\Omega_J}V_J$. By
\eqref{eq:liftfit} choose $v_J\in V_J^\ell$ tending to $u$ in
$H^1(\Omega)$. Then $T_Jv_J\to E_\Omega u$, so both terms on
the right of \eqref{eq:ambient} tend to zero. This completes both proofs.

\paragraph{Fixed physical inputs for $d\ge3$.}
The argument preceding Corollary~\ref{cor:countable} uses only
disjoint sites, a supported test and \eqref{eq:small}. Thus
$\sum a_J w_J$ gives the lower bound $c|a_J|\gamma^J$ for every
bounded sequence, with continuity if $a_J\to0$. In particular
$a_J=1/J$ works at every stage. These inputs also equal their
transports since $\Theta_J$ fixes a neighborhood of $K$.

\begin{corollary}\label{cor:fitcommon}
Let $d\ge3$. Fix the geometry degree and presentation in either
theorem. For every $\epsilon>0$ one can choose one nonnegative
$U\in H_0^1(\Omega)\cap C_c(\Omega)$ of maximum one, smooth off
one point, with $\|\nabla U\|_2<\epsilon$, before $k,\Lambda,\nu$.
Each subsequent choice admits meshes as in the theorem with
$\|R_JU\|_\infty\ge c_k\gamma_k^J$, $\gamma_k>1$. On smooth
domains, or polyhedral Lipschitz domains with a fixed affine
triangulation, $U,c_k,\gamma_k$ may also precede the choice of $q$.
\end{corollary}
\begin{proof}
At each site $Q_m$ of Appendix~\ref{sec:fitrefine} the physical
source depends only on $m$, the degree and the insertion depth.
Use the rows of Corollary~\ref{cor:fixed} with tolerance $\epsilon$,
$m_{i,n}=2^i(2n-1)$ and depth $D_n$. Discard also rows with
$2^i<a_0$. The gradient bound in \eqref{eq:fitinput} is the same
as in \eqref{eq:placed}, so the weighted sum with coefficients
$m_*/m_{i,n}$ has the stated properties. Here $m_*$ is the least
retained level.

Choose $s$ as above and a sufficiently large retained row of degree
$k$ with $2^{(\nu-s)2^i}\rho_{0,k}>1$. Use $n_J=2J+N$,
$m_J=m_{i,n_J}$ and $r_J=r(m_J)$, starting directly from
$m_0=r_0=0$. Insert at depth $D_{n_J}$. In the diameter estimate
\eqref{eq:fitpast} the factor for an insertion at step
$j$ is now $\rho_{0,k}^{n_j}$. Since $m_J\ge2^i n_J$ and $n_j\le n_J$ for $j\le J$, we get
\[
 h_{\min,J}\ge c2^{-r_J}\rho_{0,k}^{n_J},\qquad
 \frac{h_{\min,J}}{h_{\max,J}^\nu}\ge
 c_\nu\big(2^{(\nu-s)2^i}\rho_{0,k}\big)^{n_J},\qquad
 L_{h_J}=O_i(1+n_J)
\]
for $N$ large enough. The local test gives the lower bound
$c_k\gamma_k^{n_J}m_*/m_J$. Increasing $N$ enforces the grading
and makes $m_*/m_J\ge\gamma_k^{-n_J/2}$ throughout. The moving
inputs retain the required energy bound since $n_J\ge J$.

For a smooth domain use one smooth boundary presentation from
the flow coordinates. For a triangulated polyhedral domain use
the same affine faces for all $q$. The construction in
Appendix~\ref{sec:fitgeometry} then gives one fixed affine core.
The sites, physical sources and local reaction constants there are
independent of $q$. Only the boundary interpolation and the choice
of levels need depend on $q$.
\end{proof}
\section{Affine meshes strictly inside the domain}\label{sec:inner}
Fix $d\ge2$ and $k\ge1$. For any $\Lambda>0$ and $\nu>1$ we now require $\overline{D_J}\subset\Omega$. Boundary vertices
will therefore lie strictly inside $\Omega$. Zero extension embeds
the entire finite element space in $H_0^1(\Omega)$, and the
ambient energy projection is meaningful for every $u\in H_0^1(\Omega)$.
We do not prescribe zero trace for $u|_{D_J}$.
Write $\Omega_{-s}=\{x\in\Omega:\operatorname{dist}(x,\Omega^c)>s\}$.

\subsection{Exhaustion without boundary regularity}
\begin{theorem}\label{thm:exhaust}
With the same order of constants and grading parameters as in Theorem~\ref{thm:main}, for every bounded nonempty open set $\Omega$ there are fitted affine
meshes on $D_J$ with $\overline{D_J}\subset D_{J+1}\Subset\Omega$,
exhausting $\Omega$. They satisfy \eqref{eq:mesh}--\eqref{eq:strong}
and, for $d\ge3$, \eqref{eq:small}, on the actual $D_J$, with one
common compact support region. Their zero-extended spaces approximate
$H_0^1(\Omega)$ and the ambient Ritz projections converge strongly in
$H_0^1(\Omega)$. The boundaries converge in Hausdorff distance.
If $\Omega$ is connected, $D_J$ may be chosen connected. For finitely
many components their number can be preserved.
\end{theorem}

\begin{proof}
At scale $t=2^{-m}$ take the interior $D(t)$ of the union of all
closed dyadic cubes $Q$ of side $t$ with
$\operatorname{dist}(Q,\Omega^c)>t$. With $b=1+\sqrt d$,
\[
 \Omega_{-bt}\subset D(t),\qquad
 \overline{D(t)}\subset\Omega_{-t},\qquad D(t)\subset D(t/2).
\]
The first inclusion uses all cubes incident to a point, the last all
children of a retained cube. Thus a fixed level increment with
$2^{\Delta m}>b$ gives strict closure inclusion. Split the cubes
by a common ordering of local coordinates. They form a fitted
simplicial complex, including at contacts of lower dimension. Here we use the full
$H_0^1$ intersection with the broken polynomial space. We impose no
additional identification of nodal values across isolated contacts.

In a connected open set select just the component containing a fixed
interior point. Every compact subset is eventually covered by this
component. Indeed a finite collection of interior balls covering the
compact set can be joined to the point by polygonal paths, and this
finite construction has positive clearance. The closure of a selected
component is connected and lies in the next finer open set after the
same level increment, so strict inclusion persists. One can carry
this out separately on finitely many components. To see that the
selected pieces are meshed, note that each open cube interior belongs
to one component. A point of the open union has a neighborhood in
the same component and all incident cubes belong to it.

Every boundary point of any selected component lies within $bt$ of
$\partial\Omega$, since it is a boundary point of the open union.
Conversely, each point of $\partial\Omega$ can be approximated by an
interior point eventually retained. Its distance to the selected
boundary is then no greater than its distance to that interior point.
Compactness makes this convergence uniform.

Choose a fixed interior ball and on each late level change one simplex
there by the affine construction of Appendix~\ref{sec:background}.
Only its shape and size enter that construction. Here the original
diameters equal $\sqrt d\,t$, so the argument of Section~\ref{sec:assembly}
applies with an arbitrarily large fixed level increment. Interpolating
compactly supported smooth functions and then using density proves
both convergence statements. Only the domains have been required
to be nested.
\end{proof}

\paragraph{Quantitative boundary control.}
For the construction using all cubes and $t$ small enough that both inner cores are nonempty, put
\[
 \psi(t)=\sup_{z\in\partial\Omega}
                   \operatorname{dist}(z,\Omega_{-t}).
\]
Then $t\le\psi(t)\to0$ and
\[
 \psi(t)\le d_H(\partial D(t),\partial\Omega)\le\psi(bt).
\]
Indeed each exterior point of the inner set has the same distance
to its closure and its boundary, and the other directed distance
is bounded by $bt$. Thus if every ball $B(z,r)$ about the boundary,
for small $r$, contains a ball of radius $cr^p$ in $\Omega$,
$p\ge1$, the error is $O(t^{1/p})$.
The order is attained at the tip of
$\{(x,y):0<x<1,\ |y|<x^p\}$ in the plane for $p>1$.
There clearance exceeds $t$ only for $x>t^{1/p}$, and shifting a
distance comparable to $r$ along the axis near the tip, or moving
inward from a side away from the tip, supplies the stated balls.

For $p=1$ this interior ball condition is equivalent to
$\psi(t)=O(t)$. For the reverse implication, choose $t$ a small
fixed multiple of $r$. A point of $\Omega_{-t}$ within
$\psi(t)+t$ of $z$ is the centre of a ball of radius $t$ inside
$B(z,r)\cap\Omega$.

The same interior ball condition is necessary for the
existence of affine inner approximations with two-sided linear
boundary error, decreasing maximum diameters tending to zero with
bounded ratios of successive terms, and $h_T\gtrsim h_{\max}$ on all boundary-contacting
cells of uniformly bounded shape. Indeed choose the first scale
below $r/(2+C)$, with $C$ the boundary error constant. It is comparable
to $r$. An element at distance at most $C h_{\max}$ from $z$
contains a ball of comparable radius inside $B(z,r)\cap\Omega$.
Conversely the all-cube construction has these properties since
the interior replacement leaves the boundary cells unchanged.

For the connected choice the linear estimate follows, for example,
on a John domain. Suppose every $x$ has an arclength path to a fixed
centre with clearance at least $cs$ at arclength $s$ from $x$.
Take this centre as the seed. Writing $d_\Omega(x)=\operatorname{dist}(x,\Omega^c)$,
we have along the entire path
\[
 d_\Omega(\gamma(s))\ge\max\{d_\Omega(x)-s,cs\}
                 \ge \frac{c}{1+c}d_\Omega(x).
\]
Hence if $d_\Omega(x)>(1+c)bt/c$ the path lies in $D(t)$.
From points arbitrarily close to the boundary, follow the path
for length $2bt/c$ or to its end if shorter. The rest of the path
lies in the selected component. This gives the reverse boundary
distance bound $O(t)$.

Connectedness alone gives no such rate for this selection rule.
In the plane start with $(0,1)\times(-1,0)$. At $x_n=2^{-n}$,
$n\ge2$, attach an open square of half-side $r_n=2^{-3n}$
centred at $(x_n,3r_n)$ by the open passage
\[
 |x-x_n|<r_n^2,\qquad -r_n^2<y<3r_n .
\]
These attachments have disjoint horizontal projections. For
$2r_n^2\le t\le C r_n^2$ the seeded component cannot reach the
square through the passage, since the clearance at height $r_n$
there is at most $r_n^2$. The centre of the square has clearance
$r_n$, and the midpoint of its top side is at least $r_n$ from the
selected component. Every arithmetic sequence of dyadic levels
meets these intervals for a suitable fixed $C$. Taking products
with $(0,1)^{d-2}$ gives the same obstruction in higher dimensions.

\paragraph{Unbounded ambient sets.}
For any nonempty unbounded open set, use the same cubes inside
$[-2^m,2^m]^d$, taking all cubes for $\Omega=\mathbb R^d$.
The expanding box leaves room for all finer incident cubes after
the fixed increment. The finite inner domains still exhaust every
compact subset, and the same fixed interior construction works.
With fixed length units the mesh, grading, logarithm, signal and
small-energy bounds are unchanged. Compactly supported interpolation
uses only the volume of a fixed unit neighborhood of the support.
It gives $H^1$ best approximation, and energy orthogonality gives
gradient convergence of the projections. There is no common ambient
Poincaré constant in this argument.

\subsection{Inner approximation preserving the topology}
\begin{theorem}\label{thm:inner}
For bounded one-sided Lipschitz domains one can retain the conclusions
of Theorem~\ref{thm:exhaust} with $D_J$ ambiently bi-Lipschitz
equivalent to $\Omega$, uniform one-sided graph charts and all
boundary-contacting cells of size comparable to $t=h_{\max,J}$.
The ambient maps and their inverses have displacement at most
$C e(t)$ and uniformly bounded Lipschitz constants. Moreover
\[
 \Omega_{-Ce(t)}\subset D_J,\qquad
 d_H(\partial D_J,\partial\Omega)\le C e(t).
\]
One can take $e(t)=t$ for Lipschitz boundaries, $t\omega(Ct)=o(t)$
for $C^1$ boundaries, and $t^{1+\alpha}$ for $C^{1,\alpha}$,
$0<\alpha\le1$. Here $\omega$ is a common modulus of the first
derivatives of the graph functions augmented by the identity.
Before insertion, quasi-uniform affine backgrounds with these
geometry estimates are available at every sufficiently fine dyadic
scale, independently of $k,\Lambda,\nu$.
\end{theorem}

\begin{proof}
Use the core, prisms, coordinates and level-$j$ interpolation of
Theorem~\ref{thm:layer}, but construct a new inner boundary at
each level of size $\delta=\delta_j$. The true flow height $b$
has tangential interpolation error at most $C e(\delta)$.
For $C^1$ data this follows by differentiating the implicit graph
equation for the flow height. Its denominator is bounded away
from zero and the smooth chart factors add at most $C\delta$ to
the derivative modulus. Use
\[
 b_\delta=I_j b+A e(\delta)
\]
with a fixed large $A$. On the entire prism interpolate the values
$b_\delta(z)+(r/R)(R-b_\delta(z))$ at the product grid vertices
by affine functions. As in Section~\ref{sec:layer}, the vertical
slopes are bounded above and below by positive constants and the
horizontal slopes are bounded. Composition with $\Psi$ gives an
intermediate domain with boundary $t_{\rm flow}=b_\delta$.
It has uniform graph charts. Indeed a bounded-slope graph in the
flow coordinates remains a graph over the image tangent coordinate
plane in a fixed oblique direction on a sufficiently small patch.
In detail, freeze the derivative of the smooth coordinate map and
use the image of the vertical direction as graph direction.
After orthogonal projection onto its perpendicular plane, the
horizontal linear part is invertible. The remaining Lipschitz
perturbation is as small as desired on a small patch, uniformly
by the slope bound. Contraction gives a common smaller disk.
Here $b_\delta$ is read in smooth coordinates on $\Sigma$,
using the uniformly Lipschitz inverse facet charts and pasting on
the finitely many closed pieces. The flow coordinates exclude other
sheets. A smooth cutoff in the flow variable times $b_\delta-b$
gives a vertical displacement equal to this difference near the
graphs and zero near the ends. Its vertical derivative is $O(e(\delta))$,
so this is an ambient uniformly bi-Lipschitz change of size $O(e(\delta))$.

Interpolate the physical positions affinely on the same grid,
including the core. The intermediate map has uniformly bounded
second derivatives on each simplex because the height there is
affine. Thus the physical correction is $O(\delta^2)$ in value and
$O(\delta)$ in Lipschitz seminorm. To justify the global latter
bound, first paste on each reference prism and core simplex and
compose with the intermediate inverse. Uniform graph charts give
paths of length at most $C|x-y|$ for nearby points of the closure
(in a graph chart go vertically above both points, across and back).
Paste on these paths using the finite closed cover. For distant
points use the value bound. Extend each scalar component to all
space by the infimum of its values plus the Lipschitz constant
times distance, clipping to its original range. Contraction gives
an ambient homeomorphism. The same graph argument preserves the
uniform charts under this small Lipschitz perturbation.

The whole closed intermediate domain has clearance at least
$c(A-C)e(\delta)$, by the flow metric and graph slope, with a fixed
positive clearance away from the collar. The correction constants
are independent of $A$ once $A e(\delta)$ is sufficiently small.
Since $e(\delta)\ge\delta^2$ for small scales, choose $A$ so that
the final clearance is at least $c'e(\delta)$. The displacement
bound for the inverse gives the inner-core inclusion. The boundary
estimate follows from the forward displacement. The resulting
affine meshes have sizes comparable to $\delta$. Because
$e(2^{-l}\delta)\le2^{-l}e(\delta)$, a fixed sufficiently large
level increment puts the previous closure inside the next domain.
Perform the single interior replacement of Theorem~\ref{thm:exhaust}.
It preserves all the boundary cells and domain properties.
In particular the position estimate on $T\cap\partial D_J$ can
also be expressed with $h_T$ in place of $t$, allowing a fixed
factor in the modulus argument. Indeed $\delta\le C_0 h_T$ gives
$\delta\omega(C\delta)\le C_0h_T\omega(CC_0h_T)$ without a doubling
assumption.
\end{proof}

Conversely, if inner domains exhaust every compact subset and have
common graph radii and slope bounds, the limit has one-sided Lipschitz
boundary. For each true boundary point choose converging inner
boundary points as in Theorem~\ref{thm:exhaust}. Pass to convergent
rotations and uniformly converging graph functions on a smaller
closed disk. Points strictly above the limiting graph eventually
belong to the inner domains. Points strictly below are eventually
outside and therefore cannot belong to $\Omega$. Openness excludes
the graph itself. Thus the two-sided chart description survives
on a fixed smaller cylinder.
\section{Conclusion}\label{sec:conclusion}

For every $d\ge2$ and $k\ge1$, the full conforming Ritz projection can
amplify smooth nonnegative inputs of unit maximum norm by more than
any fixed power of $L_h$. On every domain in Theorem~\ref{thm:main},
this occurs on uniformly shape-regular meshes with $h_{\max}\to0$
and any prescribed grading bound $h_{\min}\ge\Lambda h_{\max}^\nu$
with $\Lambda>0$ and $\nu>1$. The spaces can be nested
(Theorem~\ref{thm:nested}). For $d\ge3$ the input energies can
simultaneously tend to zero.

The mathematics in this work is done by AI (GPT-6 Astra) and human together. However, the current draft is primarily written by AI (mostly GPT-6.3 Astra). The complete lean formalization of the results in this manuscript is available at
\begin{center}
 \leanrepo,
\end{center}
\noindent which is entirely done by AI (mostly GPT-6.2 Sol).

We are also investigating which additional mesh conditions ensure
maximum-norm stability of the Ritz projection on shape-regular meshes
up to a polylogarithmic factor. These results will be available online
very soon.
\clearpage
\appendix
\section{Dimension and second-order maximum-norm error}\label{sec:smooth}
For piecewise affine elements the smooth-solution estimate has a different answer in the plane and in higher dimensions. On an interval $R_h$ is nodal interpolation, since the derivative of a test function is constant on each subinterval. The error is bounded by $h_{\max}^2\|u''\|_\infty/8$. We next prove the planar estimate and then construct a counterexample on every higher-dimensional cube.

\subsection{Convex polygons}
We give a direct proof of the planar shape-regular case of the error estimate discussed by Rannacher \cite[p.~290, (5) and Definition 2]{Rannacher}. The argument keeps the maximum and minimum diameters separate. In this subsection the elements are affine triangles, the degree is one and the boundary condition is homogeneous Dirichlet.

\begin{theorem}\label{thm:smooth}
Let $\Omega$ be a bounded convex polygon in $\mathbb R^2$, $D=\operatorname{diam}\Omega$ and $\mathcal T_h$ a fitted shape-regular triangulation. For all $u\in H_0^1(\Omega)\cap W^{2,\infty}(\Omega)$,
\begin{equation}\label{eq:logmu}
 \|u-R_hu\|_\infty
 \le C h_{\max}^2L_h\,\|D^2u\|_\infty .
\end{equation}
The constant depends only on the polygon and the shape bound. Under \eqref{eq:area} one may replace $L_h$ by $1+|\log h_{\max}|$, allowing dependence also on the constants in \eqref{eq:area} in the chosen length units.
\end{theorem}

\begin{proof}
Let $I_h$ denote nodal linear interpolation. We use two standard estimates. The zero Dirichlet solution of $-\Delta v=g$ on a convex polygon satisfies $\|v\|_{H^2}\le C_\Omega\|g\|_2$ for $g\in L^2(\Omega)$. On each triangle $T$, for $p=2,\infty$,
\begin{equation}\label{eq:interp}
 \|v-I_hv\|_{L^p(T)}+h_T\|\nabla(v-I_hv)\|_{L^p(T)}
 \le C h_T^2\|D^2v\|_{L^p(T)} .
\end{equation}
See \cite[Theorems 2.10 and 5.8, pp.~23 and 44]{Clason}. The nodal values are well defined by the planar Sobolev embedding. We abbreviate the local $L^2(T)$ norm by $\|\cdot\|_{2,T}$.

\paragraph{Representing a point value.}
Fix $z\in\Omega$ and a closed triangle $K$ containing $z$. Let $\delta$ be supported on $K$ and affine there, with
\[
 \int_K \delta\,p=p(z)\qquad(p\in\mathbb P_1(K)).
\]
The $L^2(K)$ Riesz representative exists and satisfies $\|\delta\|_2\le C h_K^{-1}$, $\|\delta\|_1\le C$ by affine scaling from the reference triangle. Define $G\in H_0^1(\Omega)$ by $-\Delta G=\delta$ and put $e=G-R_hG$. For $v\in H_0^1(\Omega)$ the radial integration argument of Section~\ref{sec:planarenergy}, applied to the zero extension on $B_{2h_K}(z)$ with outer radius $5D$, and the inequality $1+\log(5D/h_K)\le C_\Omega L_h$ give
\[
 \|v\|_{2,K}\le C h_K\sqrt{L_h}\,\|\nabla v\|_2.
\]
Testing with $G$ and using orthogonality yields $\|\nabla e\|_2\le\|\nabla G\|_2\le C\sqrt{L_h}$. Solve $-\Delta v=e$ with zero boundary data. Test with $e$ and use $a_\Omega(e,I_hv)=0$ to obtain
\begin{equation}\label{eq:l2green}
 \|e\|_2^2=a_\Omega(e,v-I_hv)\le C h_{\max}\|\nabla e\|_2\|e\|_2,
 \qquad \|e\|_2\le C h_{\max}\sqrt{L_h}.
\end{equation}

\paragraph{A weighted gradient estimate.}
Set $r(x)=|x-z|$. For $i=1,2$, the function $(x_i-z_i)G$ has zero boundary data and
\[
 -\Delta((x_i-z_i)G)=(x_i-z_i)\delta-2\partial_iG .
\]
Since $\|r\delta\|_2\le h_K\|\delta\|_2\le C$, convex regularity and the product rule give
\begin{equation}\label{eq:weightedG}
 \|rD^2G\|_2\le C\big(1+\|\nabla G\|_2\big)\le C\sqrt{L_h}.
\end{equation}
Let $X=\|r\nabla e\|_2$. The function $r^2e$ is continuous, piecewise $H^2$ and zero on the boundary. Using $I_h(r^2e)$ as a discrete test and integrating the mixed term by parts gives
\[
 X^2=2\|e\|_2^2+a_\Omega(e,r^2e-I_h(r^2e)).
\]
Indeed $\int_\Omega (x-z)\cdot\nabla(e^2)=-2\int_\Omega e^2$ since $e^2\in W^{1,1}_0(\Omega)$.

On each open triangle $D^2e=D^2G$ because $R_hG$ is affine there. Applying \eqref{eq:interp} elementwise, we find
\[
 \|\nabla(r^2e-I_h(r^2e))\|_{2,T}
 \le C h_T\big(\|r^2D^2G\|_{2,T}+\|r\nabla e\|_{2,T}+\|e\|_{2,T}\big).
\]
One factor of $r$ in the first term must be transferred to $\nabla e$. With $r_T^*=\max_{x\in T}r(x)$, we have $r_T^*\le r(x)+h_T$ throughout $T$. Hence
\begin{align*}
 \sum_T\|\nabla e\|_{2,T}\|r^2D^2G\|_{2,T}
 &\le \sum_T r_T^*\|\nabla e\|_{2,T}\|rD^2G\|_{2,T}\\
 &\le (X+h_{\max}\|\nabla e\|_2)\|rD^2G\|_2 .
\end{align*}
For the other two terms ordinary Cauchy--Schwarz suffices. Equations \eqref{eq:l2green} and \eqref{eq:weightedG} now imply
\[
 X^2\le C h_{\max}^2L_h+C h_{\max}\sqrt{L_h}\,X,\qquad
 X\le C h_{\max}\sqrt{L_h}.
\]
Inside $B_{h_{\max}}(z)$ use the unweighted gradient bound. Outside use the weighted bound and integrate $r^{-2}$ over the annulus. Together they give
\begin{equation}\label{eq:greenLone}
 \|\nabla e\|_1
 \le C h_{\max}\|\nabla e\|_2+\sqrt{2\pi\log(D/h_{\max})}\,X
 \le C h_{\max}L_h .
\end{equation}

\paragraph{Recovering the error.}
The difference $I_hu-R_hu$ is affine on $K$, so the defining identity for $\delta$ and both Ritz orthogonalities yield
\begin{align*}
 (I_hu-R_hu)(z)
 &=\int_K\delta(I_hu-u)+a_\Omega(G,u-R_hu)\\
 &=\int_K\delta(I_hu-u)+a_\Omega(e,u-I_hu).
\end{align*}
The first term is bounded by $C h_{\max}^2\|D^2u\|_\infty$. By \eqref{eq:greenLone} and \eqref{eq:interp} the second is bounded by $C h_{\max}^2L_h\|D^2u\|_\infty$. The bounds are uniform in $z$. Adding the interpolation error proves \eqref{eq:logmu}. Finally, $|T|\le C h_T^2$ and \eqref{eq:area} imply $h_{\min}\ge c' h_{\max}^{\alpha/2}$, whence $L_h\le C (1+|\log h_{\max}|)$.
\end{proof}

\paragraph{The size of the counterexample inputs.}
For the planar affine construction in Theorem~\ref{thm:main} with $k=1$, the two coefficients are both one. Thus in Proposition~\ref{prop:criterion} the positive input consists of all $2^J$ disjoint copies of $\psi$. Let $s_J=s_*2^{-n_J}$ be the placement scale from Section~\ref{sec:assembly} and let $\tau=\min(t_0,t_1)<1/2$. The whole outer facets and \eqref{eq:sizes} give $h_{\max,J}\asymp s_J$. Repeating the smaller child $J$ times gives one copy at scale $s_J\tau^J$. Its Hessian has nonzero maximum norm since $\psi$ is a nonzero compactly supported smooth function. Hence
\[
 h_{\max,J}^2\|D^2w_J\|_\infty\gtrsim\tau^{-2J},
 \qquad \|\nabla w_J\|_2=2^{J/2}\|\nabla\psi\|_2 .
\]
Applying \eqref{eq:energyplane} and \eqref{eq:grading} on this family yields
\[
 \frac{\|w_J-R_{h_J}w_J\|_\infty}
 {h_{\max,J}^2\|D^2w_J\|_\infty}
 \le C\big(1+\sqrt{1+J}\,2^{J/2}\big)\tau^{2J}\longrightarrow0 .
\]
Here the constant may also depend on the fixed construction and grading parameters. Thus the same errors that diverge relative to best approximation are small even on the scale $h_{\max,J}^2\|D^2w_J\|_\infty$.
\subsection{Failure on cubes in dimensions at least three}\label{sec:corner}
Keep $k=1$ and use the entire zero-trace space on a conforming affine triangulation of $\Omega=(0,1)^d$. We now ask whether any fixed power of $L_h$ can rescue the estimate of Theorem~\ref{thm:smooth}. The following example uses a large but fixed shape bound. It concerns smooth inputs approaching the boundary, unlike the common interior support in Theorem~\ref{thm:main}.

\begin{theorem}\label{corner:main}
For each $d\ge3$, $\nu>1$ and $\Lambda>0$ there are meshes
$\mathcal T_{h_N}$, $N\ge1$, and nonnegative $u_N\in C_c^\infty(\Omega)$
such that
\[
 h_{\max,N}\to0,\qquad h_{\min,N}\ge\Lambda h_{\max,N}^{\nu},
 \qquad L_{h_N}=O(1+N),\qquad \|D^2u_N\|_\infty=1 ,
\]
and for a constant $c>0$ independent of $N$,
\begin{equation}\label{corner:lower}
 \|u_N-R_{h_N}u_N\|_\infty\ge c\,h_{\max,N}^2(3/2)^N .
\end{equation}
The ratios of diameter to inradius are bounded by a constant depending
only on $d$. The full $W^{2,\infty}$ norms of the inputs are uniformly
bounded. In particular no fixed real $p$ gives a uniform estimate by
$C h_{\max}^2 L_h^p\|u\|_{W^{2,\infty}}$ on this family.
\end{theorem}

The inputs in the theorem approach a corner. We will also obtain a
single nonnegative $C^2$ input in Corollary~\ref{corner:fixed}. The assertion
concerns the rate of approximation. The lower bound need not diverge
in absolute size.

The construction leaves just one interior vertex on each successive
cross-section of the corner. Between two sections a flat simplex
penalizes the square of $2x+y$, where $x$ and $y$ are the two nodal
values. The choice $y=-2x$ thus costs bounded energy. If the linear
scale decreases by a factor $r$, the remaining cost for this choice is
multiplied by $4r^{d-2}$. We choose this factor strictly below one.
This is where the dimension enters.

\subsubsection{A conforming shell with two free vertices}
Put $t(X)=\sum_{i=1}^d X_i$, let $e_i$ be the coordinate vectors, and set
\[
 r=1/16,\quad b=(2+r)/3,\quad
 \mathcal S=\{X_i\ge0,\ r\le t(X)\le1\}.
\]
The side walls $X_i=0$ are on the Dirichlet boundary.
Let $G=(e_1+e_2)/2$, $S=\operatorname{conv}(G,e_3,\ldots,e_d)$, $A$ the barycentre
of $S$, and $B=rA$. Write $V_1=G,V_2=e_3,\ldots,V_{d-1}=e_d$ and
$P_i=bV_i$. Set $n=e_1-e_2$.

\begin{lemma}\label{corner:geometry}
For all sufficiently small $\varepsilon>0$ the shell admits a
triangulation with the following properties.
\begin{enumerate}
\item Its end triangulations are homothetic with ratio $r$.
The only vertices off the side walls are $A$ and $B$.
\item One simplex is
$K_\varepsilon=\operatorname{conv}(A,B,P_1+\varepsilon n,P_2,\ldots,P_{d-1})$.
All other simplices have nondegenerate limits as $\varepsilon\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The plane $X_1=X_2$ cuts $\mathcal S$ in
$F=\operatorname{conv}(S,rS)$. We first triangulate the two halves separately.
They will have different triangulations of a small part of $F$.

Split $F$ at $bS$. Cone the upper frustum from $A$ to $bS$ and
to its lateral facets. Cone the lower one from $B$ in the same way.
For clarity, coning from a point in the relative interior of a facet
means coning over the other facets. The induced triangulation of the
omitted facet is its star from that point. Triangulate the lateral
frusta compatibly without extra vertices. For two corresponding lists
of vertices $v_1,\ldots,v_m$ and $w_1,\ldots,w_m$ in the same order,
take the simplices
$\operatorname{conv}(v_1,\ldots,v_i,w_i,\ldots,w_m)$, $1\le i\le m$.
This is the usual ordered prism subdivision, valid for homothetic
bases by central projection in homogeneous coordinates, or by coning
from $v_1$ and inducting on the opposite lateral face.
On both ends of $F$ the induced stars are homothetic.

The central bipyramid $P=\operatorname{conv}(A,B,bS)$ is now split into two simplices
with common base $bS$. Use this split on the $X_1\ge X_2$ side.
On the other side replace only the interior triangulation of $P$
by the simplices
\[
 \operatorname{conv}\big(\{A,B\}\cup\{P_j:j\ne i\}\big),\qquad 1\le i\le d-1.
\]
Indeed the segment $AB$ meets the relative interior of $bS$ at
$bA=(2A+B)/3$. Joining $AB$ to the facets of $bS$ gives the stated
partition with the same boundary. Figure~\ref{corner:fig} shows the two
choices in dimension three.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93,font=\small]
\foreach \offset/\labeltext in {0/{Split along the base},6/{Split along the axis}}{
 \begin{scope}[xshift=\offset cm]
 \coordinate (A) at (0,1.25); \coordinate (B) at (0,-1.6);
 \coordinate (P) at (-2,.30); \coordinate (Q) at (2,.30);
 \fill[teal!9] (A)--(P)--(B)--(Q)--cycle;
 \draw[thick] (A)--(P)--(B)--(Q)--cycle;
 \ifnum\offset=0 \draw[very thick,teal] (P)--(Q);
 \else \draw[very thick,teal] (A)--(B);\fi
 \foreach \v/\pos/\t in {A/above/A,B/below/B,P/left/P_1,Q/right/P_2}
 {\fill (\v) circle(1.6pt) node[\pos] {$\t$};}
 \node at (0,-2.5) {\labeltext};
 \end{scope}}
\end{tikzpicture}
\caption{The same planar bipyramid viewed from opposite halves of the
three-dimensional shell before moving $P_1$. The heights after the
move are the two piecewise affine interpolants of the same vertex data.}
\label{corner:fig}
\end{figure}

Complete the positive half by coning from $e_1$ over the triangulated
$F$ and the inner end $\operatorname{conv}(re_1,rS)$, the only facets not containing
$e_1$. Use the cone from $re_1$ over the star of $rS$ on this inner
end. Do the same with $e_2$ on the negative half. The two descriptions
of each end agree and the outer and inner ends correspond by scaling.
All vertices other than $A,B$ lie on side walls, including $P_1$ on
the face $X_3=\cdots=X_d=0$.

Now move $P_1$ to $P_1+\varepsilon n$ in both halves. On each original
half the map is $X\mapsto X+\varepsilon\lambda(X)n$, where $\lambda$
is the piecewise affine nodal hat of $P_1$ for that half. For small
$\varepsilon$ the map is strictly increasing along each line parallel
to $n$, since the two original hats have finite Lipschitz constants.
The endpoints at $X_1=0$ or $X_2=0$ stay fixed. Each maximal chord of the shell parallel to $n$ meets $F$ at its midpoint. Outside $P$ the two displaced
midpoints agree.

For $X\in P$ write $X$ as a convex combination of $A,B,P_1,\ldots,P_{d-1}$.
The only affine dependence, up to multiples, is
\[
 \frac{2A+B}{3}=\frac{1}{d-1}\sum_{i=1}^{d-1}P_i .
\]
The coefficient of $P_1$ is maximal when the coefficient of $A$ or $B$
vanishes, and minimal when some $P_i$ has coefficient zero.
These two extremes are exactly the values of the base and axis hats,
respectively. They coincide precisely on $\partial P$. Indeed each
interior point admits a representation with all coefficients positive,
whereas at a boundary point a supporting hyperplane forces at least
one coefficient to vanish in every representation. The dependence
above has no zero coefficient. Thus the upper and lower ends of the gap on this line
are the corresponding endpoints of $K_\varepsilon$ on it.
Each of the two boundary triangulations consists of whole facets of
$K_\varepsilon$ after displacement. The halves meet on the unchanged
common part up to its shared displacement. Consequently inserting
$K_\varepsilon$ fills precisely the gap, without overlaps or hanging
faces. Its volume is a positive constant times $\varepsilon$ by the
affine dependence. All other simplices stay nondegenerate by continuity.
\end{proof}

\subsubsection{The energy recursion}

With zero wall values write $Q_\varepsilon(x,y)$ for the Dirichlet
energy on the shell with nodal values $x$ at $A$ and $y$ at $B$.
There exist $c_0,C_0>0$ independent of small $\varepsilon$ such that
\begin{equation}\label{corner:penalty}
 Q_\varepsilon(x,y)\ge c_0\varepsilon^{-1}(2x+y)^2,
 \qquad Q_\varepsilon(1,-2)\le C_0 .
\end{equation}
In fact, on $K_\varepsilon$ the affine field takes the value
$(2x+y)/3$ at $bA$ and zero at $bA+\varepsilon n/(d-1)$,
the average of the displaced base vertices. Use the distance of these
points and the volume in Lemma~\ref{corner:geometry} for the lower bound.
For $(x,y)=(1,-2)$ the affine field on this simplex is precisely
$(t-b)/(1-b)$. Its gradient is bounded. The other simplices are
uniformly nondegenerate before scaling, proving the upper bound.

Use $N$ copies of the shell at scales $1,r,\ldots,r^{N-1}$, then
close the remaining corner by coning the final end to the origin.
Write $Z_j x^2$ for the minimum energy with $j$ shells remaining and
outer value $x$, in coordinates scaled to outer size one. The number
$Z_0$ is the energy of the unit cap for value one and is independent
of $\varepsilon$. With $\lambda=r^{d-2}$, scaling and minimization give
\[
 Z_j=\min_y\{Q_\varepsilon(1,y)+\lambda Z_{j-1}y^2\}.
\]
Since $4\lambda<1$, testing with $y=-2$ gives
\[
 0\le Z_j\le M:=\max\{Z_0,C_0/(1-4\lambda)\}.
\]
By \eqref{corner:penalty}, the actual minimizer $y_j$ satisfies
$|2+y_j|\le\sqrt{M\varepsilon/c_0}$. Fix one positive $\varepsilon$
for which this is at most $1/2$ and Lemma~\ref{corner:geometry} applies.
For any outer value $x$ the minimizing next value is $y_j x$.
Consequently each unforced shell amplifies the absolute value by
at least $3/2$, uniformly in the number of remaining shells.
All shape bounds henceforth refer to this single fixed choice.

\subsubsection{A smooth input and a global mesh}
\begin{proof}[Proof of Theorem~\ref{corner:main}]
Let $\varphi_A,\varphi_B$ be the two nodal hats on the unit shell.
We first choose a fixed nonnegative $\psi\in C_c^\infty(\operatorname{int}\mathcal S)$
such that
\begin{equation}\label{corner:load}
 \int_{\mathcal S}\nabla\psi\cdot\nabla\varphi_A=\alpha\ne0,\qquad
 \int_{\mathcal S}\nabla\psi\cdot\nabla\varphi_B=0,\qquad
 \|D^2\psi\|_\infty=1 .
\end{equation}
Consider the portion of the positive half obtained by coning from $e_1$
over the upper frustum between $bS$ and $S$, after displacement.
Its interior is connected. On it $\varphi_B$ vanishes, whereas
$\varphi_A$ is not affine. Indeed its trace on $S$ vanishes at all
vertices of $S$ and is one at their average. The test argument in
Proposition~\ref{prop:criterion} with $k=1$ therefore gives a
nonnegative smooth test supported compactly in this portion
with nonzero first pairing. Normalizing its Hessian gives \eqref{corner:load}.

Partition the cube into cubes of side $s=2^{-m}$, $m\ge1$.
In the corner cube $[0,s]^d$ cut out the simplex $t\le s$ and
insert the $N$ shells with their cap at scale $s$. The rest of the
mesh may be chosen from a fixed finite list up to similarity.
Indeed give every other cube the same Kuhn triangulation by ordering its local coordinates.
In the remaining polytope of the corner cube prescribe the outer
triangulation of the shells at $t=s$ and the adjacent cube
triangulations on $X_i=s$. These prescriptions are compatible since
$t=s$ meets $X_i=s$ only at $se_i$. Triangulate all remaining faces
by coning in increasing dimension, then cone the boundary to an
interior point. This introduces no extra vertices on a shell. Its side walls lie
on the boundary of the cube and need no exterior matching.
Thus
\begin{equation}\label{corner:sizes}
 h_{\max}\asymp s,\qquad h_{\min}\asymp sr^N .
\end{equation}
The shape bound is independent of $m,N$.

Set $u_N(X)=s^2\psi(X/s)$, extended by zero. For every $v_h\in V_h$,
the only nonzero load is at $sA$, since all other vertices of the
first shell except $sB$ lie on the Dirichlet boundary. Hence
\[
 a_\Omega(u_N,v_h)=\alpha s^d v_h(sA).
\]
Let $\phi$ be the global nodal hat at $sA$. Its energy is at most
$C s^{d-2}$, since its support only meets the first shell and the
fixed exterior triangulation in positive volume. For $v=R_hu_N$,
\[
 |\alpha|^2s^{2d}=|a_\Omega(v,\phi)|^2
 \le C s^{d-2} a_\Omega(v,v)
 = C s^{d-2}\alpha s^d v(sA).
\]
In particular $|v(sA)|\ge c s^2$. Once its outer trace is fixed,
the restriction of $v$ minimizes the energy of the entire corner
construction, since all variations vanishing at $sA$ have zero load.
The recursion gives
\[
 |v(sr^N A)|\ge c s^2(3/2)^N .
\]
The exact input vanishes at this interior point. By continuity the
same lower bound holds for the essential supremum of the error.

Finally take $m=m_0+M_0N$ with integer slope $M_0$ large enough that
$2^{M_0(\nu-1)}r>1$.
By \eqref{corner:sizes}, $h_{\min}/h_{\max}^\nu\ge
c\,2^{m_0(\nu-1)}(2^{M_0(\nu-1)}r)^N$.
Increasing $m_0$ enforces the given $\Lambda$, and
$L_{h_N}\le C(1+N)$. This proves \eqref{corner:lower}.
\end{proof}

\begin{corollary}\label{corner:fixed}
On a subsequence of these meshes there is a single nonnegative
$u\in C^2(\mathbb R^d)$ with $u|_\Omega\in H_0^1(\Omega)$ for which
\[
 \frac{\|u-R_hu\|_\infty}{h_{\max}^2L_h^p}\longrightarrow\infty
 \qquad\text{for every fixed }p\in\mathbb R.
\]
The function is smooth away from the origin, and its support meets $\partial\Omega$ only at the origin.
\end{corollary}
\begin{proof}
Write $E_N=I-R_{h_N}$. Inductively choose strictly increasing $N_j$
and coefficients $a_j\in\{2^{-j},2^{1-j}\}$. At step $j$ choose
$N_j$ so large that
\[
 2^{-j-1}\|E_{N_j}u_{N_j}\|_\infty
 \ge B_j:=2j h_{\max,N_j}^2 L_{h_{N_j}}^j .
\]
This is possible by Theorem~\ref{corner:main}. Also require
$2^{1-j}\|E_{N_i}u_{N_j}\|_\infty\le2^{-j}B_i$ for all $i<j$.
Indeed
\[
 \|u_N\|_{C^2(\mathbb R^d)}\le C,\qquad
 \|u_N\|_\infty=s^2\|\psi\|_\infty,\qquad
 \|\nabla u_N\|_2=s^{1+d/2}\|\nabla\psi\|_2 .
\]
For fixed $i$, energy contraction and finite dimensionality give
$\|R_{h_{N_i}}v\|_\infty\le C_i\|\nabla v\|_2$.
The two choices for the new partial sum differ by $2^{-j}u_{N_j}$.
By the triangle inequality one choice gives error at least $B_j$
on the current mesh. The series $u=\sum_j a_j u_{N_j}$ converges
in $C^2$ and $H^1$ and is locally finite off the origin. Later
terms cost at most $B_i\sum_{j>i}2^{-j}\le B_i/2$ on mesh $N_i$,
which proves the claim.
\end{proof}
\section{Fitted meshes for Lipschitz domains}\label{sec:charts}
\begin{proof}[Proof of Lemma~\ref{lem:charts}]
Let $d_0$ be signed distance to the boundary, positive inside. We first construct a smooth vector field $Y$ with
$\nabla d_0\cdot Y\ge c>0$ almost everywhere in a fixed neighborhood of the boundary. In a graph chart with Lipschitz constant $L$ the upward unit vector has this property locally with $c=(1+L^2)^{-1/2}$. Indeed at a differentiability point off the boundary its signed distance gradient is the inward oriented unit vector along a nearest-point segment. At the point of contact the open ball of radius $|d_0|$ cannot contain points of the opposite side. Testing the contact against the downward cone of slopes steeper than $L$ for an interior ball, and the upward cone for an exterior ball, gives the stated lower bound by taking first-order scalar products. Use smaller charts so that nearest points stay in the original charts. A finite smooth partition of unity gives $Y$.

Take a smooth mollification $f$ of $d_0$ at a sufficiently small fixed scale. On a smaller fixed neighborhood $\nabla f\cdot Y\ge c/2$, by uniform continuity of $Y$ and the Lipschitz bound on $d_0$. Use the flow of $Y/(\nabla f\cdot Y)$ from $\Sigma=\{f=0\}$. It gives smooth coordinates $(y,t)$, $y\in\Sigma$, $t=f$, on $|f|<a$ for a fixed small $a>0$. Indeed the velocity is uniformly bounded and $f$ increases at unit speed, so every point in the band runs back to one and only one point of $\Sigma$. We can choose $a$ independent of sufficiently fine mollification, with the band disjoint from a fixed closed interior ball.

Along every such flow line $d_0$ increases at a rate bounded below by a positive constant. To see this even on exceptional lines, integrate the corresponding derivative bound for still finer mollifications of $d_0$ along this fixed flow and pass to the uniform limit. Thus the boundary is $t=b(y)$ with $b$ Lipschitz, by the lower rate and Lipschitz dependence of the flow on $y$. We have $\|b\|_\infty\le\|d_0-f\|_\infty$, arbitrarily small compared with $a$. For $C^m$ boundary, transversality and the implicit function theorem give $b\in C^m$.

Interpolate $f$ by a continuous piecewise affine $p$ on a sufficiently fine uniform simplicial grid in a large box containing $\overline\Omega$ in its interior. Taylor's formula on the grid gives arbitrarily small $\|p-f\|_\infty+\operatorname{Lip}(p-f)$ there. The set $\{p>0\}$ is polyhedral with boundary $\{p=0\}$ since $p$ is strictly increasing along the flow in the band and has the sign of $f$ outside it. Take a smooth cutoff $\chi$ equal to one on $|t|\le a/3$, zero for $|t|\ge2a/3$, with $|\chi'|\le C/a$. In flow coordinates map
\[
 (y,t)\longmapsto
 (y,t+\chi(t)(b(y)+p(y,t)-t)),
\]
where $p(y,t)$ denotes evaluation at the physical flow point. Use the identity elsewhere. The added term has Lipschitz constant in $t$ less than $1/2$ by first making $\|b\|_\infty/a$ small and then refining the grid. This gives a bi-Lipschitz map in the band, with inverse Lipschitz by the same lower slope estimate, and it sends $p=0$ to $t=b(y)$ and $p>0$ to the inside. Smooth coordinates on compact subbands and the identity near the ends give the ambient bounds. On each grid simplex with $C^m$ boundary data the formula using its affine piece of $p$ extends through the closed cell, and the vertical derivative is positive. Cut the grid along $p=0$ and triangulate the resulting convex cells by compatible coning. Restriction of this single map gives the claimed mesh.
\end{proof}
\section{Changing one element of a prescribed background}\label{sec:background}
For inner approximations with controlled geometry we can preserve all boundary cells. The level index below refers to the given background. No compatibility between its different levels is needed.

\begin{theorem}\label{thm:bg}
Let $\Omega$ be bounded, open and nonempty. Suppose that for all sufficiently large $n$ there are polyhedral Lipschitz open sets $D_n\subseteq\Omega$ with fitted affine meshes $\mathcal G_n$. Put $h_n=2^{-n}$, $\Omega_{-r}=\{x\in\Omega:\operatorname{dist}(x,\partial\Omega)>r\}$, and suppose
\begin{align*}
 a_0h_n\le h_T\le b_0 h_n,\qquad h_T/\rho_T&\le\kappa_0\quad(T\in\mathcal G_n),\\
 \Omega_{-C_g h_n^2}\subseteq D_n,\qquad
 d_H(\partial D_n,\partial\Omega)&\le C_g h_n^2 ,
\end{align*}
where $a_0,b_0,\kappa_0>0$, $C_g\ge0$ are fixed and $d_H$ is Hausdorff distance. Fix $d\ge2$ and $k\ge1$. With the same order of constants and grading parameters as in Theorem~\ref{thm:main}, there are levels $n_J$ and meshes on $D_{n_J}$ with uniform shape bound, $h_{\max,J}\to0$, \eqref{eq:grading}--\eqref{eq:signal} and, for $d\ge3$, \eqref{eq:small}. Each mesh replaces just one simplex in a fixed ball compactly contained in $\Omega$ and in every selected domain. All other simplices remain unchanged. The geometric estimates hold with $C_g h_n^2$ replaced by $C_g h_{\max,J}^2/a_0^2$, and
\[
 \operatorname{dist}(x,\partial\Omega)\le (C_g/a_0^2)h_T^2
 \qquad(x\in T\cap\partial D_{n_J}).
\]
The energy projections onto the zero-extended spaces converge strongly on $H^1_0(\Omega)$. If the boundary charts of $D_n$ are uniformly Lipschitz they retain their original constants.
\end{theorem}

\begin{proof}
At a fixed interior point choose a top simplex containing it. At all sufficiently late levels the closed simplex lies in the specified ball by the upper diameter bound and the interior inclusion. We explain why one template for the inner construction suffices even if this host changes shape.

Translate the first vertex to zero and divide by the diameter. The resulting ordered vertex arrays have compact closure consisting of nondegenerate simplices, by the inradius bound. At each shape in that compact set fit a small similarity copy of the enclosing simplex $Q$ strictly inside. To triangulate the intervening region with both boundaries uncut, reserve a thin homothetic shell at each boundary. Partition the remaining middle region by all its boundary hyperplanes, triangulate the convex pieces by coning, and fill each shell by the frustum construction of Section~\ref{sec:response}, now allowing prescribed subdivisions at either end.

The same shell mesh works locally in shape space. Move the host vertices to their new positions, leaving every other vertex fixed, and interpolate the displacement affinely, with zero displacement throughout $Q$. On the original convex host its Lipschitz constant is bounded by a fixed constant times the largest vertex change, by integrating along segments. For small changes the map is injective with two-sided metric bounds. It takes each outer face onto the corresponding face and hence fills the new simplex. Indeed its open interior image is open by invariance of domain, contains an interior point of $Q$ and has boundary confined to the new boundary. Thus the element bounds persist uniformly on a neighborhood. Take a finite subcover. In physical units the inserted similarity has scale comparable to $2^{-n}$ with constants independent of the depth.

Use a fresh depth-$D_J$ filling there. The proof of \eqref{eq:sizes} and \eqref{eq:placed} now applies directly at level $n$, without previous insertions. Choose $n=n_J$ by the same linear schedule, increasing the offset to meet the background threshold. Every cell meeting the boundary is unchanged and has diameter at least $a_0 2^{-n_J}$, giving both geometric statements. Compactly supported smooth functions are approximated by nodal interpolation on the selected domains because their supports eventually lie a fixed distance inside and shape is uniform. Zero extension, density and energy contraction prove convergence. For arbitrary $u\in H^1_0(\Omega)$ the projected field is tested against zero extensions using $a_\Omega$. For our supported inputs this agrees with zero extension of the stage-domain projection and preserves its maximum norm.
\end{proof}

\begin{corollary}\label{cor:bg}
Every bounded nonempty open set with one-sided $C^2$ boundary admits such backgrounds, chosen before $k$, with $\overline{D_n}\Subset\Omega$, $D_n$ homeomorphic to $\Omega$ and uniform one-sided Lipschitz charts.
\end{corollary}
\begin{proof}
Use the backgrounds of Theorem~\ref{thm:inner} \emph{before}
the interior insertion. A finite $C^2$ atlas on smaller charts has
Lipschitz first derivatives. Thus $e(t)=t^2$ there, and the
background diameters are comparable to $2^{-n}$ at every late
level. The inner-core inclusion, boundary error, topology and
uniform charts are precisely those required here.
\end{proof}
\section{Refinement with prescribed element maps}\label{sec:host}

Suppose the map of the chosen element is prescribed, even in the
interior, and is only bi-Lipschitz. The derivative of the inverse map
can then oscillate at the scale of the finest elements of the construction.
We show that large oscillation itself gives a test for instability.
Otherwise a small affine copy in reference coordinates suffices.

We use the fitted mapped meshes and full spaces of
Section~\ref{sec:nested} on their actual bounded open domains $D$.
In particular the specified closed-cell maps are bi-Lipschitz, the
cells cover $\overline D$ with the prescribed face intersections,
their interiors lie in $D$, the boundary is a union of faces and
shared maps agree after affine identification. A refinement of a cell
with map $X$ always uses the maps $X\circ A$, where $A$ takes the
standard simplex affinely to the reference subcell. We call a cell
of diameter $s$ controlled with constant $L$ if
\begin{equation}\label{eq:hostmetric}
 L^{-1}s|x-y|\le |X(x)-X(y)|\le Ls|x-y|.
\end{equation}
For a subdivided cell $T$ write $V(T)$ for all $v\in H^1(T^\circ)$
whose pullbacks on its children belong to $\mathbb P_k$.
No boundary condition is imposed on $\partial T$.
Write $h_{\max},h_{\min}$ for the extreme diameters of the given mesh
and $h'_{\max},h'_{\min}$ for the new ones. Put $\alpha=(d-2)/2$.

\begin{theorem}[Insertion in a single prescribed cell]\label{thm:host}
Fix $d\ge2$, $k\ge1$ and $L\ge1$. There exist structural constants
$c_*,C_E>0$, $0<c\le1$, $0<\rho<1$, $B_*\ge1$ and $\gamma>1$
with the following property. Choose any one top cell $T$ of diameter $s$ satisfying
\eqref{eq:hostmetric}. For every integer $n\ge1$ there is a
refinement within $T$ leaving every outer facet whole and every
other element unchanged. Its new reference simplices are uniformly
shape regular and its new physical cells satisfy \eqref{eq:hostmetric}
with a structural constant and their own diameters. The old full
space is contained in the new one. For the Ritz map $R'$ of the new
space there is a function $0\le W\in C_c^\infty(T^\circ)$ with
\begin{align}
 \|W\|_\infty&=1,\qquad \|R'W\|_\infty\ge c_*\gamma^n,\qquad
 \|\nabla W\|_2\le C_E s^\alpha B_*^n,\label{eq:hostsignal}\\
 \min\{h_{\min},c s\rho^n\}&\le h'_{\min}\le h_{\min},\qquad h_{\max}/2\le h'_{\max}\le h_{\max} .
 \label{eq:hostsize}
\end{align}
More precisely there is a real test $Z$ in the new space, supported
compactly in $T^\circ$, such that
\begin{equation}\label{eq:hostdual}
 a_D(W,Z)\ge c_*\gamma^n s^{d-2},\qquad
 |a_T(v,Z)|\le s^{d-2}\|v\|_{L^\infty(T)}
\end{equation}
for every $v\in V(T)$, even with nonzero outer trace. Polynomial
geometry of any prescribed degree bound is preserved by affine
restriction. The estimates apply separately on varying domains.
The constants depend only on $d,k,L$ and the fixed constructions
for these parameters. No derivative modulus or uniform control on
the other cells is required.
\end{theorem}

\subsection{Transferring a finite construction}

Translate and rescale $T$ by $1/s$ and write $F:\widehat K\to\overline U$
for the resulting map from the closed standard simplex. Both $F$
and $G=F^{-1}$ have Lipschitz constant at most $L$. In this proof
$U$ denotes the open physical cell. First consider the following
finite data on the enclosing simplex $Q$ of Section~\ref{sec:response},
translated so that $0\in Q^\circ$. An affine mesh with a uniform
shape bound has a fixed boundary triangulation and minimum diameter at least
$c_m h$, $0<h\le1$. Let $z$ be a real degree-$k$ finite element
function with zero boundary values and $w\in C_c^\infty(Q^\circ)$
real. Assume
\begin{align}
 \|w\|_\infty&=1,\qquad
 S=a_Q(w,z)\ge S_0>0,\qquad
 \|\nabla z\|_2\le C_z,\qquad \|\nabla w\|_\infty\le C_w/h,
 \label{eq:hostdata}\\
 |a_Q(v,z)|&\le C_R\|v\|_\infty
 \quad\text{for every continuous piecewise $\mathbb P_k$ function $v$}.
 \label{eq:hostreaction}
\end{align}
Here $S$ denotes a scalar pairing. The bounds in the hypotheses
are uniform, including $S_0$. In particular $S\le C/h$.

\begin{lemma}\label{lem:transfer}
There is a shape-regular subdivision of $\widehat K$ retaining
each outer facet, with minimum diameter at least $c h^3/S$.
On the resulting mapped mesh there are a finite element function
$Z$ supported compactly in $U$ and $0\le W\in C_c^\infty(U)$ with
\begin{equation}\label{eq:hostfinite}
 \|W\|_\infty=1,\quad a_U(W,Z)\ge S/2,\quad
 \|\nabla W\|_2\le CS/h,\quad
 |a_U(v,Z)|\le C\|v\|_\infty .
\end{equation}
The last inequality holds for every $v\in V(\overline U)$. The constants may depend on the fixed data bounds,
$Q$, its boundary mesh, $d,k,L$, but are uniform in $h,S,F$.
\end{lemma}

\begin{proof}
Choose a fixed coarse subdivision of $\widehat K$ with whole outer
facets and a simplex $K_0$ whose vertex stars are interior. Two
successive homothetic shells around $K_0$ suffice by
Section~\ref{sec:response}. Let $z_i$, $1\le i\le d$, be the physical
pullforwards of the piecewise linear functions with nodal values
equal to the $i$th coordinate at vertices of $K_0$ and zero elsewhere.
Thus $z_i=G_i$ on $F(K_0)$, and on this fixed subdivision
\[
 \|\nabla z_i\|_2\le C,\qquad |a_U(v,z_i)|\le C\|v\|_\infty
\]
by the reference inverse estimate and \eqref{eq:hostmetric}.
Take $B_j=B(x_0,jR)$ with $\overline B_4\subset F(K_0^\circ)$
and $R>0$ uniform, using the image of an incenter and the inverse
Lipschitz bound. Fix $0\le\chi\le1$ smooth, supported compactly
in $B_3$ and equal to one on $B_2$, with bounded gradient.

Set $\eta=\epsilon h$ and let $r$ be the largest number
$r_*2^{-N}$, $N\ge0$ integral, at most $c_r h^2/S$. Here
$r_*\le\min(R/4,1)$ is a small fixed geometric constant.
The role of $r$ is to test how well the inverse map can be
approximated by its derivative in a ball of this radius. We first
choose $\epsilon>0$ small, then $c_r>0$ small enough that
\begin{equation}\label{eq:hostradius}
 r\asymp h^2/S,\qquad r\le c_1\eta,\qquad
 r\le \eta^2/(32dLS)
\end{equation}
for a sufficiently small fixed $c_1$. This is possible since
$S\ge S_0$ and $h\le1$. Using the Frobenius norm for matrices and $\Delta_y f(x)=f(x+y)-f(x)$ consider
\[
 \mathcal O=\frac1{|B(0,r)|}
 \int_{|y|<r}\int_{B_2}|\Delta_y DG(x)|^2\,dx\,dy .
\]

The two alternatives lead to different tests. Large oscillation
produces a large pairing with one of the coarse coordinate functions
$z_i$. Small oscillation permits insertion of the given mesh of $Q$.

\paragraph{Large oscillation.}
If $\mathcal O>\eta^2$, choose $i,y$ with $|y|<r$ and
$X^2=\int\chi^2|\Delta_y\nabla G_i|^2>\eta^2/d$.
Set $f=\chi^2\Delta_yG_i$, extended by zero, and
$\varphi=f(\cdot-y)-f$. On the support of these differences the
coarse function $z_i$ agrees with $G_i$. Translation gives
\[
 a_U(\varphi,z_i)=
 X^2+2\int\chi\,\Delta_yG_i\,\Delta_y\nabla G_i\cdot\nabla\chi
 \ge X^2-CrX\ge X^2/4
\]
by \eqref{eq:hostradius}. Moreover
$\|\varphi\|_\infty\le2Lr$ and $\|\nabla\varphi\|_2\le2X+Cr$.
Thus $u=8S\varphi/X^2$ and $Z_0=z_i$ have
\[
 \|u\|_\infty\le\tfrac12,\qquad
 a_U(u,Z_0)\ge2S,\qquad
 \|\nabla u\|_2\le CS/\eta .
\]
The support of $u$ is compact in $B_{7/2}$. We keep this coarse
mesh, whose minimum diameter dominates $c h^3/S$.

\paragraph{Small oscillation.}
Suppose $\mathcal O\le\eta^2$. Averaging first over $x\in B_1$
shows that a positive measure set of points $x_*$ there satisfies
\[
 \frac1{|B(x_*,r)|}\int_{B(x_*,r)}
     |DG(x)-DG(x_*)|^2\,dx\le C\eta^2 .
\]
By Rademacher's theorem and preservation of null sets in both
directions, we can choose such a point where $A=DF(p)$,
$p=G(x_*)$, exists and $DG(x_*)=A^{-1}$. Both norms are at most
$L$, and $p$ has distance at least $3R/L$ from $\partial\widehat K$.
Use
\[
 Y(\xi)=F(p+\sigma A^{-1}\xi),\qquad \sigma=r/C_Q,\qquad
 C_Q\ge\max\{1,L^2\max_{\xi\in Q}|\xi|\}.
\]
This maps $Q$ into $\overline B(x_*,r)$. For
$M(\xi)=DF(p+\sigma A^{-1}\xi)A^{-1}$ put
$\mathcal B=|\det M|M^{-1}M^{-T}$. The physical pairing on this
patch pulls back to $\sigma^{d-2}a_{\mathcal B}$, where
$a_{\mathcal B}(u,v)=\int_Q\nabla u\cdot\mathcal B\nabla v$.
Since $|DF(q)-A|\le L^2|DG(F(q))-DG(x_*)|$ almost everywhere,
change of variables bounds $\|M-I\|_{L^2(Q)}^2$ by $C\sigma^{-d}r^d\eta^2$.
The determinant and inverse formulas on this uniformly invertible
bounded set now give $\|\mathcal B-I\|_2\le C\eta$.

Transport $w,z$ by $Y^{-1}$ and extend by zero, multiplying the
transport of $z$ by $\sigma^{2-d}$. Call the resulting functions
$u,Z_0$. Then $\|u\|_\infty=1$ and
$\|\nabla u\|_2\le C\sigma^\alpha/h$. For a function $v$ on $Q$,
\[
 |(a_{\mathcal B}-a_Q)(v,z)|
 \le C\eta\|\nabla v\|_\infty\|\nabla z\|_2 .
\]
For $v=w$ this error is at most $S_0/4$ by choice of $\epsilon$.
For every continuous piecewise $\mathbb P_k$ function on $Q$ the inverse
bound $\|\nabla v\|_\infty\le Ch^{-1}\|v\|_\infty$ controls the
error by $C\|v\|_\infty$. Every $v\in V(\overline U)$ pulls back on
the patch to such a function. Indeed its reference pieces have the
prescribed degree and their traces coincide by Sobolev conformity,
as in Section~\ref{sec:response}. Here one first pulls back by $F$
to $H^1$ on the straight simplex and uses trace agreement there. Thus $a_U(u,Z_0)\ge3S/4$
and the reaction of $Z_0$ is uniformly bounded.

Here is the reference mesh completing this patch. The outer simplex
$p+(r_*/C_Q)A^{-1}Q$ is uniformly separated from $\partial\widehat K$
for small $r_*$. Connect it to $\partial\widehat K$ by a triangulation
leaving outer facets whole and using the specified mesh on the inner
boundary. The parameters $(p,A)$ range in a compact set by clearance
and the singular value bounds. Uniform shapes and positive minimum
sizes for this transition follow from the finite-cover argument of
Appendix~\ref{sec:background}. In this application move the inner
vertices by the affine change of the inner simplex and fix the outer
vertices. Extend the displacement affinely inside the inner simplex
and piecewise affinely in the transition. Its Lipschitz constant is
small for nearby parameters. Between this inner boundary and
$p+\sigma A^{-1}Q$ insert $N$ homothetic shells of ratio $1/2$
matching the fixed boundary pattern at each end. They are scaled
copies of a fixed triangulated shell followed by a uniformly
conditioned linear map. Their minimum size is at least $c\sigma$.
The patch itself has minimum size at least $c\sigma h\ge c' h^3/S$.
All added cells see zero gradient of $Z_0$.

\paragraph{Smooth positive normalization.}
In both cases $u$ is real with $|u|\le1$, supported compactly
in $B_{7/2}$, and $\|\nabla u\|_2\le CS/h$. The supports of $u$
and $Z_0$ are separated from $\partial U$ by a uniform distance.
For $Z_0=z_i$ this follows from the fixed interior stars.
Convolve $u$ with a nonnegative smooth mollifier of sufficiently small
radius to obtain $u_1$ supported in $B_{7/2}$ with
$a_U(u_1,Z_0)\ge S/2$. Only finiteness of $\|\nabla Z_0\|_2$
for this insertion is needed. Convolution preserves the supremum
and gradient upper bounds. Choose $0\le\zeta\le1$ smooth, compactly
supported in $U$, equal to one near the supports of $u_1$ and $Z_0$ and with uniformly
bounded gradient. For instance, mollify the indicator of a slightly
enlarged neighborhood using the uniform clearance. With
\[
 W=(\zeta+u_1)/2,\qquad Z=2Z_0
\]
we have $0\le W\le1$, the desired pairing, and the asserted energy
bound, since $a_U(\zeta,Z_0)=0$. Since $\zeta=1$ on a neighborhood of the compact support of
$u_1$, there are points in that neighborhood outside the support.
Thus $\|W\|_\infty\ge1/2$. Divide $W$ by this maximum. This only
increases the positive pairing and at most doubles the norm bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:host}]
For the construction of Proposition~\ref{prop:criterion} at $J=n$,
let $\tau=\min_i t_i$ and $h=\tau^{D_n}$.
The minimum size is at least $c_m h$. The disjoint smooth profiles
at generation $n$ have scales at least $\tau^n$, so that their
selected sum $w=\widehat w_n$ satisfies
$\|\nabla w\|_\infty\le C\tau^{-n}\le C/h$.
Choose a real unit vector in the response norm maximizing the
pairing with $w$ and use its lift $Z_{D_n}$, with positive sign.
The energy bound in Lemma~\ref{lem:cap} and the fixed collar bound
give a uniform gradient norm. By \eqref{eq:react} we have the full
reaction estimate. Reduce the lift by a positive factor at most one
so its pairing is exactly $S=c_0\gamma^n$.
Lemma~\ref{lem:transfer} therefore applies. Writing $D_n=d_0+b_1n$
with $b_1=2b$ in the notation of Proposition~\ref{prop:criterion},
we can use
\begin{equation}\label{eq:hostbases}
 \rho=\tau^{3b_1}/\gamma,\qquad B_*=\gamma\tau^{-b_1}.
\end{equation}

Returning to $T$ multiplies pairings by $s^{d-2}$ and gradient
norms by $s^\alpha$. Extend the dual and source by zero and divide
the dual by the uniform reaction constant. This gives
\eqref{eq:hostdual}. The dual belongs to the full space by compact
support and the prescribed polynomial pullbacks. Testing the Ritz
identity with it gives \eqref{eq:hostsignal}. Every original pullback
restricts to a polynomial of the same degree bound.

A reference child map of diameter $t$ has singular values comparable
to $t$ by shape regularity. Its physical diameter is comparable to
$st$, and \eqref{eq:hostmetric} follows at the new scale. This
also gives a physical inball of comparable radius as in
Theorem~\ref{thm:nested}. Forward derivative bounds of order $j$
proportional to $s^j$ persist, when supplied, by the factor $O(t^j)$.
For inverse derivatives the factor is $O(t^{-1})$, so bounds
proportional to $s^{-1}$ or $s^{-j}$ also persist for $j\ge1$.

This proves the lower bound for $h'_{\min}$. Subdivision gives
$h'_{\min}\le h_{\min}$ and $h'_{\max}\le h_{\max}$. If a largest cell was replaced, take two points attaining the
diameter of its compact physical closure. Both lie on the boundary,
since an interior point could move slightly farther from the other. Any two outer facet
images intersect since $d\ge2$. Thus some retained facet has diameter
at least $h_{\max}/2$, proving \eqref{eq:hostsize}.
\end{proof}

\subsection{When all other elements must remain unchanged}

Consider a collection of backgrounds with the preceding hypotheses
and a common host bound $L$. To localize the sources, take the host
closures in one fixed compact set interior to all the selected domains.
On a fixed domain as $h_{\max}\to0$ it suffices that they meet a common
compact interior set, by enlarging it slightly. With this localization
all boundary elements are unchanged. A global uniform shape conclusion
requires a uniform shape bound also on the unchanged cells. Any
best approximation estimate on the given mesh survives by inclusion
on that domain. There is no nesting assumption between stages.

\begin{corollary}[Selection from given backgrounds]\label{cor:hostwindow}
Fix $\Lambda>0$, $\nu>1$. Suppose that for some $1\le r<\nu$,
$a>0$, $K_1\ge1$, $K_2\ge0$ and every sufficiently large $t_0$
a background is available with
\begin{equation}\label{eq:hostwindow}
 t_0\le t=\log(1/h_{\max})\le K_1t_0+K_2,\qquad
 h_{\min}\ge\Lambda h_{\max}^\nu,\qquad s\ge a h_{\max}^r .
\end{equation}
Then one-cell replacements give \eqref{eq:grading}--\eqref{eq:signal},
$h_{\max,J}\to0$ and, for $d\ge3$, \eqref{eq:small}.
The available subcollection, $r,a$, the threshold and the window
constants may depend on the grading request. The localization and
the constants of Theorem~\ref{thm:host} precede it.
\end{corollary}

\begin{proof}
Put $b_\rho=\log(1/\rho)$. At depth $n=J$, besides the old minimum
condition, it suffices by \eqref{eq:hostsize} to have
\[
 \log(1/s)+b_\rho J+\log(\Lambda/c)\le\nu t.
\]
Use \eqref{eq:hostwindow} with $t_0$ the maximum of the threshold,
$1,J$ and
\[
 \frac{b_\rho J+\log(\Lambda/(ca))}{\nu-r}.
\]
For $d\ge3$ include $J\log(2B_*)/\alpha$ in this maximum.
Then $h'_{\min}\ge\Lambda h_{\max}^\nu$, $h'_{\max}\le h_{\max}\to0$,
$1+|\log h'_{\min}|\le1+\nu t-\log\Lambda=O_{\Lambda,\nu}(1+J)$,
and $s^\alpha B_*^J\le2^{-J}$ in the indicated dimensions.
The signal is \eqref{eq:hostsignal}.
\end{proof}

In particular if $h_{\max,m}\asymp 2^{-m}$ and both size inequalities
hold at every sufficiently large level, one may take $m=m_0+MJ$
with $2^{(\nu-r)M}\rho>1$ and $2^{-\alpha M}B_*\le1/2$
when $\alpha>0$. Increase $m_0$ to absorb the fixed factors.
The case $s\ge a h_{\max}$ allows the old minimum to saturate the target.
Alternatively a bound $h_{\min}\ge a h_{\max}^r$ with $r<\nu$ suffices for
any controlled host since $s\ge h_{\min}$, after raising the threshold.
If such windows are available for every $r>1$, one can select
a new family for each $\nu>1$.

\paragraph{Sparse scales.}
Even without the window condition, every sufficiently fine member
meeting the two size inequalities in \eqref{eq:hostwindow} can be
processed with $n=\lfloor\delta t\rfloor$. Choose $\delta>0$
with $\delta b_\rho<\nu-r$ and, for $d\ge3$,
$\delta\log(2B_*)\le\alpha/2$. As above $h'_{\min}\ge\Lambda h_{\max}^\nu$,
and \eqref{eq:hostsignal} gives
\[
 \|R'W\|_\infty\ge c_*\gamma^{-1}
       (\Lambda/h'_{\min})^{\delta\log\gamma/\nu}.
\]
The gradient norm is at most $C_E2^{-n}$ for $d\ge3$.
If $h_{\min}\ge a h_{\max}^r$, the sharper $h'_{\min}\ge ca h_{\max}^{r+\delta b_\rho}$
allows $\Lambda,\nu$ in this power bound to be replaced by
$ca,r+\delta b_\rho$.

For a sequence of the localized backgrounds above with
$h_{\max,i}\to0$, consider refinements of just the chosen cell
preserving every outer facet. A single subsequence of such refinements
can eventually satisfy every fixed grading pair and \eqref{eq:strong}
if and only if
\[
 \liminf_i\frac{\log(1/h_{\min,i})}{\log(1/h_{\max,i})}=1.
\]
Indeed $h_{\min,i}\ge h'_{\min,i}\ge\Lambda(h_{\max,i}/2)^\nu$ is necessary on such
a subsequence for each $\nu>1$. Conversely select a subsequence where
the ratio tends to one and set $n=\lfloor t/\log(2+t)\rfloor$.
Then $h'_{\min}\ge c h_{\min}\rho^n$ gives $L_h=t+o(t)$ and all the stated
gradings eventually. The signal is at least
$c_*\exp(c' L_h/\log(2+L_h))$ on a tail. For $d\ge3$ one can
require $n\ge J$ on the $J$th selected mesh and obtain
\eqref{eq:small} since $n=o(t)$. This sparse conclusion does not
give $L_{h_J}=O(J)$.

\paragraph{Affine interior cells.}
Suppose on a fixed domain that $h_{\max}\to0$, physical shapes are uniformly
bounded and each compact interior set eventually meets only cells with
affine maps. The cell containing a fixed interior point is eventually
controlled by shape alone. Direct similarity insertion as in
Appendix~\ref{sec:background} permits $\rho=\tau^{b_1}$ and
$B_*=\max(1,B)$ from Proposition~\ref{prop:criterion}. No distortion
bound on the remaining curved maps is needed. For a compactly supported
smooth function, eventually every nonaffine cell lies outside its
support. The piecewise linear interpolant on the affine cells then
matches zero on the other cells, has compact interior support and
gradient error at most $C h_{\max} |D|^{1/2}\|D^2u\|_\infty$ in $L^2$.
Density proves energy approximation and Ritz convergence, also on
the replacements.

\subsection{When global reference refinement is allowed}

\begin{corollary}\label{cor:hostglobal}
On a fixed bounded nonempty open set $\Omega$, let $\mathcal G_i$,
$i\ge1$, be any sequence of fitted mapped meshes satisfying
\eqref{eq:hostmetric} uniformly on every cell. For each grading
request one can refine every $\mathcal G_i$, preserving the maps
by restriction and retaining its entire space, so that
$h'_{\max,i}\to0$, $h'_{\min,i}\ge\Lambda (h'_{\max,i})^{\nu}$
and the resulting meshes have uniform shapes and metric bounds.
There are witnesses as in \eqref{eq:positive} with
\[
 \|R_{h_i}w_i\|_\infty\ge c_*\gamma^{n_i}
 \ge c' (h'_{\min,i})^{-\beta},\qquad
 L_{h_i}=O(1+n_i),\qquad n_i\ge i,
\]
for some $\beta,c'>0$ which may depend on grading. For $d\ge3$
the gradient norms are at most $C2^{-i}$. One may impose any finite
number of preliminary uniform reference refinements on each mesh
and ensure best approximation and Ritz convergence in $H^1$ for
all fixed $H_0^1$ inputs. If repetition and skipping of supplied
indices are permitted, one can recover \eqref{eq:grading}--\eqref{eq:small}
with consecutive $J$ and the same convergence. The compact
support region, amplification, metric, shape and gradient prefactors
can all be fixed before choosing the grading parameters.
\end{corollary}

\begin{proof}
Use the ordered dyadic rule of Section~\ref{sec:assembly} in reference
coordinates, ordering vertices compatibly on the whole complex.
After $m$ steps the child diameters are comparable to $2^{-m}$ times
the corresponding physical parent diameter by \eqref{eq:hostmetric}.
Their normalized map bounds are uniform. Select a cell incident
to a fixed interior point. A fixed lower threshold on $m$ confines
all these cells to a common compact interior ball, since
$h_{\max,i}\le\operatorname{diam}\Omega$.
Insert at depth $n$ by Theorem~\ref{thm:host}, with the constants
for the refined map bound. Thus
\begin{equation}\label{eq:hostglobal}
 h'_{\max}\le C2^{-m},\quad h'_{\min}\ge c'2^{-m}h_{\min,i}\rho^n,\quad
 \|\nabla W\|_2\le C2^{-\alpha m} B_*^n,\quad
 \|R'W\|_\infty\ge c_*\gamma^n .
\end{equation}

For each fixed background its uniform reference refinements approximate
every $H_0^1$ input by the differentiability and interpolation argument
in Theorem~\ref{thm:nested}, applied on its finitely many reference
simplices. The interpolants agree on all shared faces. Their compactly
supported physical realizations are Lipschitz by pasting the finitely
many Lipschitz restrictions and the zero exterior. This is
the finite closed cover argument of Section~\ref{sec:layer}. Choose a countable dense
list of smooth compactly supported inputs. Increase the prescribed
number $q_i$ of preliminary steps so the first $i$ functions have
best gradient error at most $1/i$ for every $m\ge q_i$ on this
background. These finite requirements survive the insertion by
space inclusion. They imply the asserted convergence by density and
energy best approximation.

Put $a_i=\max\{0,\log(1/h_{\min,i}),q_i\}$,
$n_i=i+\lceil a_i\rceil$ and $m_i=m_0+Mn_i$.
Then $h_{\min,i}\ge e^{-n_i}$ and \eqref{eq:hostglobal} gives
$h'_{\min}\ge c'2^{-m_i}(\rho/e)^{n_i}$.
Choose an integer $M\ge1$ with
$2^{(\nu-1)M}\rho/e>1$ and, when $\alpha>0$,
$2^{-\alpha M}B_*\le1/2$. Increasing $m_0\ge0$ gives all size
and energy assertions as well as $m_i\ge q_i$.
Since $\log(1/h'_{\min})\le C_1+(M\log2+\log(e/\rho))n_i$,
one may take $\beta=\log\gamma/(M\log2+\log(e/\rho))$.
Arbitrarily small given minima prevent a general bound in terms
of $i$ alone, since $h'_{\min}\le h_{\min,i}$.

For consecutive depths let $A_i=i+\max_{j\le i}a_j$ and select
$i(J)=\max\{i:A_i\le J+A_1\}$. This index tends to infinity.
Now $h_{\min,i(J)}\ge e^{-A_1-J}$ and $q_{i(J)}\le J+A_1$.
Take $n=J$, $m=m_0+MJ$ and increase $m_0$ to absorb the factor
$e^{-A_1}$ and meet the preliminary requirements. This proves
the last assertion.
\end{proof}

Alternatively one can process every member before the grading
parameters are specified. Keep $n_i$ and take
$m_i=m_0+\lceil n_i(M_E+\log_2(n_i+2))\rceil$ with $M_E\ge1$
satisfying the energy condition when $\alpha>0$. Then
\eqref{eq:hostglobal} gives
\[
 \log(h'_{\min}/(h'_{\max})^\nu)\ge
 (\nu-1)n_i\log(n_i+2)-C_\nu(1+n_i)\longrightarrow\infty .
\]
Here $L_{h_i}\le C n_i\log(n_i+2)$, so the signal is at least
$c_*\exp(c' L_{h_i}/\log(2+L_{h_i}))$. Indeed if $n_i<L_{h_i}$
replace $\log(n_i+2)$ in the upper bound by $\log(L_{h_i}+2)$.
The convergence and energy conclusions persist.

\subsection{Fixed geometric realizations}

\begin{corollary}\label{cor:hostfixed}
Fix $d\ge2$ and a finite compatible fitted bi-Lipschitz realization
of $\Omega$. For every $k\ge1$ there are nested affine reference subdivisions keeping all its maps
by restriction, with all the conclusions of Theorem~\ref{thm:nested}
concerning instability, shape, metric and convergence. For $d\ge3$
the input in Corollary~\ref{cor:fixed} can again be chosen before
$k$ and grading. The restrictions retain the supplied regularity,
which may be only bi-Lipschitz.

If each supplied mesh is an affine reference subdivision of a member of a fixed finite family of
such realizations, a uniform physical shape bound suffices for
Corollary~\ref{cor:hostglobal}, and approximation holds automatically
as the maximum tends to zero. The structural constants and compact support region can be chosen
in common for a fixed finite family by taking finite extrema and a
finite union, respectively. The nested constructions can be made
separately within each realization. No common refinement or inclusion
between unrelated realizations is implied.
\end{corollary}

\begin{proof}
For a fixed macro map and a reference subcell of diameter $t$ the
physical diameter is comparable to $t$. A physical shape bound gives
a physical inball of radius at least $c t$. Its inverse image contains
a reference ball of comparable radius, by the distance from its center
to the reference subcell boundary and the forward Lipschitz bound.
Thus reference shapes and normalized maps are uniformly controlled.
This argument is uniform over finitely many macro maps. For any
sequence with shrinking maximum, approximation follows as in
Corollary~\ref{cor:hostglobal} by nodal interpolation in fixed macro
coordinates. For a finite family, a subsequence on which approximation
failed would contain an infinite subsequence using one realization.

For nesting in a single realization choose the simplex $K$ and the
sites $A_m$ with pairwise disjoint interiors of Section~\ref{sec:assembly} in the
reference coordinates of one macro cell. Their images have diameters
comparable to $2^{-m}$. Use Theorem~\ref{thm:host} at $A_{m_J}$ with
$n=J$ after refining the previous mesh to level $m_J$, as in
Section~\ref{sec:nested}. At creation every new reference element
has diameter between $c2^{-m_J}\rho^J$ and $C2^{-m_J}$ with uniform
shape. Indeed the proof of Lemma~\ref{lem:transfer} gives this lower
bound for each new simplex separately. For later descendants compare
directly to their creation simplex by the ordered refinement rule.
Thus \eqref{eq:sizes} and \eqref{eq:placed} hold with $\rho,B_*$
in place of $\rho_0,B$. At each stage \eqref{eq:hostdual} is used
only for the fresh insertion. The same choice of levels proves
the assertions. For the common input use the disjoint sites of
Corollary~\ref{cor:fixed}, with the same replacements of constants.
The other smooth sources have zero pairing with the current dual by
disjoint support in the fixed geometry, so the series and subsequence
argument there applies verbatim.
\end{proof}
\section{Approximation criteria and boundary scales}\label{sec:criteria}
\subsection{A coordinate test on a given mesh}\label{sec:coord}
The estimates below are useful when the mapped exterior of a local
replacement is supplied independently. Fix $d\ge2$, $k\ge1$. Let $\Omega$ be bounded and
let the exact compatible meshes have $h_{\max}\to0$. Each element map
is individually bi-Lipschitz. Write $I_h$ for unconstrained degree-$k$
nodal interpolation in reference coordinates and $X_h=I_h(\mathrm{id})$.
Two cells are neighbors if they share a vertex.

\begin{proposition}\label{prop:coord}
On each compact interior region suppose
\[
 h_T\|DX_T^{-1}\|_{L^\infty(T)}\le C,\qquad
 h_T\asymp h_S\quad(S\text{ a neighbor of }T),
\]
with local constants, enlarging the compact set once for neighbors.
Then energy approximation of every $H_0^1$ function by the full spaces
is equivalent to $\|DX_h-I_d\|_{L^2(K)}\to0$ for each $K\Subset\Omega$,
and hence to strong Ritz convergence for all such functions.
If the inverse bound is global, one can replace $K$ by $\Omega$
in the coordinate test.
\end{proposition}
\begin{proof}
For sufficiency, subtract the affine tangent of a compactly supported
smooth function at one point of each cell. Its linear part produces
the coordinate defect times the slope. The remainder has nodal values
$O(h_T^2)$ and gradient $O(h_T)$. The inverse bound gives $O(h_T)$
for its interpolated gradient. Only cells in a fixed compact region
contribute. Use density and energy best approximation. A global
inverse bound gives $|DX_h|\le C$ by subtracting a constant from
the coordinate data on each cell, so compact exhaustion gives the
last assertion.

For necessity let $v=p\circ X_T^{-1}$ with $p\in\mathbb P_k$.
With $Y=X_T^{-1}$, the change of variables and the cofactor bound give
\[
 \|Dp\|_{L^1(\widehat T)}
 \le C\int_T |Dv|\,|DY|^{d-1}
 \le C h_T^{1-d/2}\|Dv\|_{2,T}.
\]
Here $|T|\le C h_T^d$, while $\int_T|\det DY|=|\widehat T|$
gives the reverse volume bound. By polynomial norm equivalence and
the inverse bound,
$\|Dv\|_{\infty,T}\le C h_T^{-d/2}\|Dv\|_{2,T}$.

Let $P_T$ be the union of the neighbors including $T$.
Volume and size comparability bound their number and patch overlap.
For cells meeting $K$ the patch lies strictly inside $\Omega$
eventually. The reference-linear function equal to one at all
vertices of $T$ and zero at all others has gradient bounded by
$C/h_T$ on the patch and vanishes outside. Its zero extension is
Lipschitz for this mesh by the finite closed cover argument of
Section~\ref{sec:layer}. Its weak gradient thus satisfies the same
almost everywhere bound on the whole space. Mollification gives
the Lipschitz constant $C/h_T$ independently of the mesh.
Thus the $c h_T$ neighborhood of $T$ lies in $P_T$.

Approximate smooth cutoff coordinates equal to $x$ near these
patches by a vector $v_h$ of elements of $V_h$. Put $e=v_h-x$ there,
$z_T=h_T^{-d/2}\|De\|_{2,P_T}$. Cover $T$ by balls of radius
$r=c h_T/8$ centered at a maximal $r$-separated subset of $T$.
There are boundedly many by packing. Centers at distance at most
$3r$ form a connected graph by connectedness of $T$.
The doubled balls are in $P_T$ and adjacent ones overlap in a ball
of radius $r/2$. Poincaré on the doubled balls and comparison of
means over their overlaps give, for one common constant $b_T$,
\[
 \|e-b_T\|_{L^2(\text{union of doubled balls})}
 \le C h_T^{1+d/2} z_T .
\]
On each doubled ball $e$ is Lipschitz with constant $C(1+z_T)$
by the polynomial estimate and conformity. If a nodal deviation
from $b_T$ has magnitude $M h_T$, it is at least half as large
on a ball of radius $c' h_T\min(1,M/(1+z_T))$ about the node.
The preceding integral bound yields
$M\le C(z_T^{2/(d+2)}+z_T)$. Since $I_he=v_h-X_h$, differentiation
and the inverse bound give
\[
 \|DX_h-I_d\|_{2,T}^2
 \le C h_T^d(z_T^{4/(d+2)}+z_T^2).
\]
The sum of $h_T^d$ is bounded. Bounded overlap gives
$\sum h_T^d z_T^2\le C\eta^2$, where $\eta$ is the total gradient
error for the cutoff coordinates. Hölder's inequality bounds the
squared defect on $K$ by $C(\eta^{4/(d+2)}+\eta^2)$, as required.
\end{proof}

On shape-regular affine meshes, vertex neighbors in the interior
automatically have comparable sizes. A uniform lower bound on solid
angles bounds their number, and a chain across facets through the
vertex compares their diameters. The argument uses $d\ge2$ and
does not justify dropping the neighbor hypothesis for curved cells.

\subsection{Small clusters of exceptional elements}
\begin{proposition}\label{prop:clusters}
Let $d\ge2$, $k\ge1$ and let $\Omega$ be a fixed bounded nonempty
open set. Consider finite fitted meshes as in Section~\ref{sec:coord},
with individually bi-Lipschitz cell maps and $h_{\max}\to0$.
Assume uniform physical shape regularity and local size comparability
at shared vertices. Let $E_h$ be the union of nonaffine cells.
Suppose $|E_h\cap K|\to0$ on every compact interior set and that
each whole vertex-connected cluster of nonaffine cells meeting $K$
has at most $N_K$ cells. Then all $H_0^1$ functions admit energy
approximation, with no uniform metric bound on the exceptional maps.
The same conclusion holds for a face-to-face partition with common
physical vertices but possibly different face parametrizations,
using the actual $H_0^1$ intersection with the cellwise polynomial
pullback spaces.
\end{proposition}
\begin{proof}
Let $u$ be smooth with compact support. For every cluster meeting
that support choose one point of the cluster and assign its value
of $u$ to every cluster vertex. Use zero on the remaining clusters.
At other vertices take the actual value of $u$. Take the cluster
constant on each nonaffine element and interpolate affinely elsewhere.
The traces agree as physical functions, even at an interface with
a constant cell. The function is compactly supported for fine meshes,
by the cluster bound and a fixed interior buffer. Pasting gives
membership in $H_0^1$.

For any affected affine cell of size $s$, the change at its vertices
is bounded by $Cs\|\nabla u\|_\infty$ since the bounded chain of
neighbors has comparable sizes. Its gradient is thus bounded by
$C\|\nabla u\|_\infty$. Each relevant nonaffine cell and all its
neighbors fit in a ball of volume comparable to the volume of that
cell by the inball and size bounds. Hence for a fixed compact buffer $K$
the error in gradient norm is at most
\[
 C\|\nabla u\|_\infty |E_h\cap K|^{1/2}
 +C h_{\max}|\Omega|^{1/2}\|D^2u\|_\infty .
\]
This proves the claim by density.
\end{proof}

\paragraph{Application to instability.}
For backgrounds with a common quasi-uniformity constant, supplied
with $h_{\max,m}\asymp 2^{-m}$ at all late levels or with their maxima in every sufficiently
late window of \eqref{eq:hostwindow}, assume the volume and cluster
bounds hold uniformly as $h_{\max}\to0$. Then the same volume argument leaves
an affine cell away from exceptional stars in a fixed ball. Inserting
there as in Appendix~\ref{sec:background} retains approximation and
gives \eqref{eq:mesh}--\eqref{eq:small} in the applicable dimensions.
Indeed, quasi-uniformity gives both size inequalities in
\eqref{eq:hostwindow} on a tail, and the new cells are affine.
The old space is included even for nonmatching parametrizations,
since the substitution leaves the physical facets whole.

In $d\ge3$ fix the degree and grading. To obtain one continuous
input on the selected sequence, choose cells successively in a ball
away from all previous closed cells. Their total volume, even after
doubling their enclosing balls, is less than half the available
volume by taking the initial scale small and the logarithmic lower
threshold linear in $j$. The current diameter need not decrease
monotonically. To avoid the previous cells also exclude their
$2h_{\max,j}$ neighborhoods, of total volume bounded by
$C\sum_{i<j} h_{\max,i}^d+Cj h_{\max,j}^d$.
Now sum the disjoint sources with weights $1/j$ as in
Section~\ref{sec:layer}. The lower bound is $c\gamma^j/j$.
Taking $j=2J$ recovers a bound $c'\gamma^J$ while retaining
$L_{h_J}=O(1+J)$.

\subsection{When only some boundary scales are favorable}\label{sec:favorable}
Suppose $\Omega$ has one-sided $C^q$ boundary. Fix a bi-Lipschitz
ambient realization $G$ as in the proof of Theorem~\ref{thm:poly},
regular $C^q$ on each of the finitely many closed simplices, with
an interior ball on which $G$ is the identity. After one sufficiently
fine uniform subdivision, a whole closed simplex lies in this ball.
This gives the affine simplex needed for insertion. Restricting $G$
to the smaller simplices can only decrease the oscillation of its
derivatives at each scale. Use $\omega=\omega_q$
from \eqref{eq:budget}. For the realization of Appendix~\ref{sec:charts}
one may instead take the maximum modulus of the $q$th derivatives of
the boundary graphs in fixed charts, augmented by $t$. Indeed implicit differentiation
of the flow equation for the height gives a bound
$C(\omega(Ct)+t)$ for the volume modulus. At order $q$ the highest
derivative enters linearly with bounded coefficients. For $q=1$
the first derivative is a quotient with denominator bounded away
from zero. Lower derivatives for $q\ge2$ and smooth chart factors
contribute $O(t)$.

For each $0<\epsilon<1$ consider
\[
 \mathcal G_\epsilon=
 \{r\in\mathbb N:\omega(2^{-r})\le 2^{-(1-\epsilon)r}\}.
\]
The following two assertions are equivalent.
\begin{enumerate}[label=(\roman*),nosep]
\item For every $\epsilon\in(0,1)$, $\mathcal G_\epsilon$ has positive lower density.
\item For every $\epsilon\in(0,1)$, some $C_\epsilon>1$ makes
$\mathcal G_\epsilon$ meet $[R,C_\epsilon R]$ for all large $R$.
\end{enumerate}
Indeed a lower density greater than $a>0$ allows $C_\epsilon>1/a$
by counting. Conversely, a good $r$ for $\epsilon/2$ supplies all
integers in $[r,Ar]$ for $\epsilon$ by monotonicity, where
$A=(1-\epsilon/2)/(1-\epsilon)>1$. Find such an $r$ between
$R/(AC_{\epsilon/2})$ and $R/A$ to get a positive fraction below $R$.

Under this window condition the growth and geometric conclusions
of Theorem~\ref{thm:poly} hold with scales selected after grading.
Choose $1<s<\nu$ and $\epsilon$ with $s(q-\epsilon)>q$.
At generation $J$ take $r\in\mathcal G_\epsilon$ between
$M(J+N)$ and $C_\epsilon M(J+N)$. Use level $r$ plus a fixed
offset for the fine mesh to absorb the argument factor in
$\omega(Ct)$ and level $m=\lfloor r/s\rfloor$ for the coarse
simplex. Then \eqref{eq:budget} meets the required powers.
For $q=1$ the nearest point is within $C\delta b(\delta)$
of the matched point, hence within $C\delta$. Its normal variation
is bounded by $C\omega(C\delta)$ using the same offset. For the
volume modulus, this follows on each boundary piece from the
uniform rank of the tangential derivative and the Lipschitz inverse
of $G$. Across pieces use the finite chain in a graph chart proved
in Appendix~\ref{sec:fitnormals} with no exceptional seams.
The new minimum is at least $c2^{-r}\rho^J$. Since
$\nu m-r\ge(\nu/s-1)r-\nu$, large $M,N$ give the grading and
energy estimates with logarithm $O(1+J)$. If levels repeat, use
disjoint balls of radii proportional to $2^{-J}$ inside a fixed
interior ball, increasing $M$ so a cell fits in each.
All estimates are for the physical maximum diameter.

\paragraph{Why upper density one does not suffice.}
Even in the plane, for any fixed solution degree $k$, there is a
$C^1$ domain for which uniformly shape-regular straight meshes with
$h_{\max}\to0$ cannot simultaneously satisfy \eqref{eq:grading}
(including the linear bound on $L_h$), \eqref{eq:positive}--\eqref{eq:signal}
and the matched $O(h_{\max})$ normal estimate under uniformly
bi-Lipschitz boundary correspondences. Put
\[
 R_j=2^{4^j},\quad A_j=\sqrt{R_j},\qquad
 g(x)=\sum_{j\ge1} 2^{-A_j}\sin(2\pi 2^{R_j}x).
\]
On a straight portion of a smooth bounded domain insert the graph
of a small multiple of $\int_0^x g(s)\,ds$, with a smooth cutoff
equal to one on a smaller interval. Uniform convergence gives $C^1$
regularity. For $R_j\le r<R_{j+1}$ the augmented slope modulus
is at most $C(2^{R_j-r}+2^{-A_{j+1}}+2^{-r})$ by splitting at $j$.
The cutoff contributes only a Lipschitz term and a bounded factor.
The intervals $[2R_j/\epsilon,A_{j+1}/2]$ are therefore favorable
eventually. Indeed $A_{j+1}=R_j^2$, so the relative fraction
of favorable indices up to $\lfloor A_{j+1}/2\rfloor$ tends to
one. The same conclusion holds for the flow realization, since
the argument dilation in $\omega(Ct)$ costs only a fixed shift
of the dyadic index and one may start with $\epsilon/2$.

In the uncut patch every interval of length $2\cdot2^{-R_j}$ contains
opposite extrema of the $j$th sine. Over a half period the preceding
terms vary by $O(2^{R_{j-1}-R_j})$, and the tail is
$O(2^{-A_{j+1}})$. Thus the true normals vary by at least $c2^{-A_j}$.
Under a uniformly bi-Lipschitz correspondence the inverse image of
an edge meeting the image of the patch centre lies in the patch
for fine meshes. Its horizontal length is at least $c h_{\min}$
by shape regularity and the graph slope. Here the preimage is a connected graph arc, and the edge length
is bounded below by the diameter of its adjacent triangle times
a shape constant. The edge normal is constant,
and the almost everywhere comparison extends to the ends by continuity
of the true normal. An $O(h_{\max})$ matched normal estimate implies
\[
 h_{\min}\ge C_0 2^{-R_j}\quad\Longrightarrow\quad
 h_{\max}\ge c_0 2^{-A_j}.
\]
Consequently grading excludes
$A_j+C_1<\log_2(1/h_{\max})<R_j/\nu-C_2$.

On the other hand on any shape-regular affine mesh in a fixed ball,
for fixed $k$ and a smooth compactly supported input,
\[
 \|R_hu\|_\infty\le C h_{\min}^{-1-d/2}\|u\|_\infty .
\]
Indeed integrate by parts on each simplex. The volume Laplacian
and the facet gradients of a test polynomial have combined $L^1$
norm at most $C h_T^{-1}|T|^{1/2}\|\nabla v\|_{2,T}$ by scaling.
Sum and test with $R_hu$, then use ambient Poincaré after zero
extension and the polynomial inverse inequality. Thus
\eqref{eq:grading} and \eqref{eq:signal} for unit inputs force
$cJ-C\le\log_2(1/h_{\max,J})\le CJ+C$. Taking
$J=\lfloor R_j^{3/4}\rfloor$ contradicts the excluded interval.
This argument needs matched normals. It makes no claim about a
nearest-point estimate alone.

\paragraph{Changing the boundary correspondence.}
In Theorem~\ref{thm:mixed}, pointwise fixation of $S$ gives
\[
 |(\Theta-\mathrm{id})(x)|\le
 \operatorname{Lip}(\Theta-\mathrm{id})\operatorname{dist}(x,S)
 \quad(S\ne\varnothing).
\]
Setwise preservation alone does not give this inequality.
On the unit cube, for $0<\epsilon<1$, the map
$(x,y,z)\mapsto(x+\epsilon x(1-x),y,z)$ preserves
the edges setwise but displaces $(1/2,r,0)$ by $\epsilon/4$ for
arbitrarily small $r$. The physical cube itself is unchanged in this example.
If a homeomorphism $P:\partial\Omega\to\partial\Omega$
with $P(S)=S$ agrees with $\Theta$ on $S$ and meets the same displacement
and Lipschitz estimates relative to the identity, use $\Theta P^{-1}$
on the boundary instead. It fixes $S$ pointwise, has the same orders
by composition, and maps onto the same boundary. The small displacement
extends to an ambient perturbation by the clipped extension argument
of Theorem~\ref{thm:inner}, preserving the outward side by continuity
from fixed interior points. This comparison leaves the finite element
space unchanged.
\section{Fitting boundary nodes and preserving seams}\label{sec:fitgeometry}

We prove the geometric assertions used in Section~\ref{sec:fitproof}.
First we extend the prescribed boundary parameters into the volume.
Next we interpolate. On a Lipschitz boundary the derivatives of a
nodal interpolant can have errors of order one. We handle this by
interpolating a scalar height before interpolating physical positions.

\subsection{A fixed realization respecting the boundary pieces}
Use the smooth flow coordinates $\Psi(y,t)$ of Appendix~\ref{sec:charts}
with $y\in\Sigma$, $|t|<a$, and the interior on the side
$t>g(y)$. Here $g$ denotes the height called $b$ in Appendix~\ref{sec:charts}. Put $R=a/2$. Choose a smooth cutoff $\chi$ equal to one
near zero, supported in $|t|<R/2$, with $|\chi'|\le C/R$.
As there, take $\|g\|_\infty$ sufficiently small compared with $R$.
For any Lipschitz height $z$ with $\|z\|_\infty\le\|g\|_\infty$ set
\[
 L_z(\Psi(y,t))=\Psi(y,t+\chi(t)z(y)),
\]
using the identity elsewhere. The vertical derivative lies between
$1/2$ and $3/2$. The maps and inverses are uniformly Lipschitz
for bounded height Lipschitz constants. The graph $t=z(y)$ bounds
the image under $L_z$ of the smooth domain $\{f>0\}$ of Appendix~\ref{sec:charts}.

For Theorem~\ref{thm:straight} take the smooth parametrizations
$y_\sigma(u)$ of $\Sigma$ from Section~\ref{sec:layer}.
For Theorem~\ref{thm:mixed} take instead
\[
 (y_\sigma(u),g_\sigma(u))=\Psi^{-1}(\beta_\sigma(u)).
\]
Projection along the flow on a Lipschitz height graph has Lipschitz
inverse $y\mapsto\Psi(y,g(y))$. Thus $y_\sigma$ is bi-Lipschitz
and has full rank up to the faces by continuity from the interior.
Both components have the given piecewise regularity and
$g_\sigma=g\circ y_\sigma$. We retain this parametrization
through all subsequent subdivisions.

\paragraph{Joining the prisms to an affine core.}
The inner surface $t=R$ has maps $K_\sigma(u)=\Psi(y_\sigma(u),R)$.
On one sufficiently fine compatible subdivision put $P_\sigma=I_1K_\sigma$
and define $e(K_\sigma(u))=P_\sigma(u)-K_\sigma(u)$.
Both the supremum and Lipschitz norm of $e$ tend to zero on this
surface. Indeed $C^1$ interpolation gives this on each parameter
simplex by affine subtraction. The inverse charts transfer the
estimate to the surface. For nearby points paste along a short
surface path by the finite closed cover argument of
Section~\ref{sec:layer}, and for distant points use the value estimate.

Choose a smooth $\zeta$ supported in $|t-R|<R/4$ with $\zeta(R)=1$.
The ambient displacement
\[
 E(\Psi(y,t))=\zeta(t)e(\Psi(y,R))
\]
extended by zero has Lipschitz constant less than $1/2$ after the
one-time refinement. Hence $T=\mathrm{id}+E$ is an ambient
bi-Lipschitz homeomorphism, fixing the outer graphs. The core
$T(\{f\ge R\})$ has exactly the polyhedral boundary $P_\sigma$.
To mesh it, cut a bounding box by finitely many hyperplanes
resolving the boundary simplices and their faces. Each open
full-dimensional chamber lies entirely inside or outside the core.
Take the inside chambers and triangulate by compatible coning,
resolving an interior simplex for the construction of
Appendix~\ref{sec:fitrefine} by further subdivision if necessary.
Any further cuts of the $P_\sigma$ pull back affinely. On these
smaller pieces retain the restrictions of $P_\sigma$ and $e$.

Use identity maps on this polyhedral core. Attach prisms $0\le t\le R$
with maps
\begin{equation}\label{eq:prismfit}
 \mathcal F[z](u,t)=\Psi(y_\sigma(u),t+\chi(t)z(y_\sigma(u)))
                 +\zeta(t)e(K_\sigma(u)).
\end{equation}
These maps equal $T\circ L_z$ applied to the original flow prisms.
Indeed the increasing vertical map fixes the entire support strip
of $\zeta$. Thus the inner trace is precisely $P_\sigma$, the outer
trace is the prescribed graph, and the prisms and core fit bijectively.
Write $\mathcal F[z]$ also for the map on the whole complex. Its restrictions to the prisms are uniformly bi-Lipschitz. The exact
realization is $F=\mathcal F[g]$. In the mixed case \eqref{eq:prismfit}
is $C^{q,1-}$ on each fixed piece, including its closed faces.
The ambient extension need only be Lipschitz.

Use the ordered product triangulation of Section~\ref{sec:layer}
and its uniform refinements, with the ordering induced by the core
on each inner facet. Choose the interior simplex strictly inside
the core with its vertices away from that interface. At level $r$
all prism cells have diameter comparable to $\delta=2^{-r}$.
Each projects onto a single tangential simplex of that level.

\subsection{The Lipschitz case}
On the tangential mesh interpolate $g\circ y_\sigma$ with degree
$q$, obtaining a continuous height $z_r$ on $\Sigma$. Subtracting
a constant on each simplex gives
$\|z_r-g\|_\infty\le C_q\delta$ and $\operatorname{Lip}z_r\le C_q$.
For $q=1$ we have $\|z_r\|_\infty\le\|g\|_\infty$. For $q>1$ allow
$\|z_r\|_\infty\le\|g\|_\infty+C_q\delta$ in the construction of
$L_z$, using the strict margin in the cutoff bound and sufficiently
large $r$. Uniform metric bounds still hold.

Let $I_q$ now denote volume nodal interpolation. On a product
simplex the projection of a degree-$q$ node is a tangential
degree-$q$ node. Its barycentric weights are obtained by adding the
two weights on the vertical edge. Hence
\[
 F_r=I_q F=I_q \mathcal F[z_r].
\]
The second equality permits an estimate unavailable from the
Lipschitz bound on $F$ alone. On a unit reference simplex the
variables $u,t,z_r(y_\sigma(u))$ are polynomials of degree at most
$q$ with oscillations and first derivatives $O(\delta)$.
The outer function of these variables in \eqref{eq:prismfit} is
smooth on each fixed piece, since $y_\sigma$ is smooth here and
$e\circ K_\sigma=P_\sigma-K_\sigma$. Its affine Taylor polynomial
in these variables is reproduced by $I_q$. The remainder is
$O(\delta^2)$ in value and first derivatives on the unit simplex,
by the chain rule. Boundedness of the fixed nodal basis then gives
\[
 \|F_r-\mathcal F[z_r]\|_\infty\le C\delta^2,\qquad
 \|D(F_r-\mathcal F[z_r])\|_\infty\le C\delta
\]
in the original prism coordinates. The difference vanishes on
the affine core.

The intermediate domain has boundary $t=z_r(y)$ and uniform
one-sided graph charts by the projection argument in
Theorem~\ref{thm:inner}. In those charts nearby points of the closure
are joined by paths of length at most a constant times their distance.
Consequently the displacement $F_r\circ(\mathcal F[z_r])^{-1}-\mathrm{id}$ has
global Lipschitz constant $O(\delta)$ on the intermediate closure.
Here we paste the cell bounds on these paths and use the value
estimate for distant points. Extend its components by the clipped
Lipschitz extension of Theorem~\ref{thm:inner}. Here and below,
multiply the extended displacement by a fixed smooth cutoff equal
to one on a ball containing all the closures under consideration.
This keeps both orders and fixes the far exterior. Adding the identity
gives an ambient homeomorphism $A_r$ by contraction. Its small
Lipschitz perturbation preserves the uniform graph charts.

On the true domain the required ambient map is the restriction of
\[
 \Theta=A_r\circ T\circ L_{z_r}\circ L_g^{-1}\circ T^{-1}.
\]
Indeed this sends $F$ to $F_r$ throughout the prisms and fixes
the affine core. Its displacement is $O(\delta)$ by the height
estimate. This proves \eqref{eq:linearfit} at scale $\delta$.
Polynomial norm equivalence after constant subtraction gives all
forward derivative bounds $C_jh_T$ on unit reference cells.
The whole-cell metric bounds give the inball and determinant bounds.
Normalize the image by its diameter and differentiate the inverse
identity as in Section~\ref{sec:polynomial} to get the inverse bounds.

\subsection{Normals and the role of the seams}\label{sec:fitnormals}
\paragraph{The intermediate case of a $C^1$ boundary.}
With the smooth charts $y_\sigma$ of the Lipschitz construction,
the flow height $g$ is now $C^1$ by transversality. Thus $F$ is
piecewise $C^1$. On each cell subtract the affine tangent of $F$
before interpolating with any fixed degree $q$. Uniform continuity
of the derivative gives errors $o(\delta)$ in value and $o(1)$
in derivative. Pasting on short paths in the true domain gives
$\operatorname{Lip}(\Theta-\mathrm{id})=o(1)$ on its closure.
The position estimate holds on the whole ambient space as well.
Indeed, affine subtraction for the height gives
$\|z_r-g\|_\infty=o(\delta)$, so the formula for $L_z$ gives
$\|L_{z_r}-L_g\|_\infty=o(\delta)$. Now use the fixed Lipschitz
bound of $T$ and $\|A_r-\mathrm{id}\|_\infty=O(\delta^2)$.
Tangential differentiation as in Section~\ref{sec:polynomial}
gives $o(1)$ matched normal error. Since every nearest point lies
within $o(\delta)$ of the matched point, uniform continuity of the
true normal suffices. Here $\delta\asymp h_{\max,J}$ by
\eqref{eq:fitmesh} with $r_J=m_J$.

\paragraph{Higher orders on smooth pieces.}
For Theorem~\ref{thm:mixed} we interpolate $F$ directly. The Taylor argument of
\eqref{eq:budget} gives errors $C\delta b(\delta)$ in value and
$Cb(\delta)$ in first derivatives on the prisms. In this notation
$b(\delta)$ denotes the interpolation bound of \eqref{eq:budget},
with $\omega_q$ taken over the fixed volume pieces of $F$.
As above, paste on short paths in the true domain and extend
the displacement by clipping. The resulting ambient map agrees
with $F_r\circ F^{-1}$ on $\overline\Omega$, preserves uniform charts,
and is the identity on the core. The proof of
Theorem~\ref{thm:poly} gives \eqref{eq:polymap} and the remaining
metric bounds. The boundary nodes are the values of $\beta$,
and polynomial reproduction on the selected original faces gives
$\Theta|_S=\mathrm{id}$.

Off $S$ the common normal is continuous by finite closed pasting.
In a Lipschitz graph chart its transverse component is bounded
away from zero. The weak graph gradient is almost everywhere the
negative quotient of the horizontal and transverse components.
This continuous representative makes the graph $C^1$, as is seen
by local mollification. At almost every matched point $y=\Theta(x)$
tangential differentiation gives the normal error $O(b(\delta))$,
as in Section~\ref{sec:polynomial}. We can exclude all original
seams and their images from this almost everywhere assertion.

For every nearest $p\in\Gamma$ to $y$, write $e_r=\Theta-\mathrm{id}$.
Then
\[
 |p-x|\le 2|e_r(x)|\le C\delta b(\delta),\qquad
 |p-x|\le 2\operatorname{Lip}(e_r)\operatorname{dist}(x,S)
                  \quad(S\ne\varnothing).
\]
Lift the line segment between the graph coordinates of $x,p$.
The resulting path lies in $\overline B(x,C|p-x|)$, disjoint
from $S$ once $2C\operatorname{Lip}(e_r)<1$ by the second bound.
In particular $p$ and $x$ lie in the same component of $\Gamma\setminus S$.
With $S=\varnothing$ only the first bound is needed.

Use the fixed boundary pieces after the one-time core subdivision,
so each is the trace of a single fixed volume piece. Their inverse
images along this path cover the parameter interval and have connected intersection graph.
A simple chain from the first piece to the last uses at most the
fixed number of these pieces. At the intersections the normals
agree. Telescoping along this chain estimates $|n(p)-n(x)|$ by
a fixed multiple of the largest piecewise normal modulus at
$C|p-x|$, regardless of how often the path crosses a seam.
For $q\ge2$ the piece normals are Lipschitz. For $q=1$ their
modulus is bounded by $C\omega_1(Ct)$ at distance $t$, by full rank
of the tangent matrices and the inverse chart bounds. Since
$C|p-x|=o(\delta)$ the same modulus in \eqref{eq:budget} suffices.
This proves the required $O(b(\delta))$ estimate simultaneously
for all nearest points.

\paragraph{Why the sharp edges must be treated separately.}
Consider the surface patch $z=|y-f(x)|$ in three dimensions,
where $f(x)=x^{q+1}$ on a short interval with $|f'|\le1$.
Parametrize its two faces by
$(x,t)\mapsto(x,f(x)+t,|t|)$, separating $t\ge0$ and $t\le0$.
Use a square grid of width $h$ aligned with $t=0$ and split each
square by a diagonal. In each vertical strip the degree-$q$ triangle
interpolant replaces $f$ by its one-dimensional interpolant $f_h$,
since the nodes project to the $q+1$ equispaced abscissae.
Thus all geometry nodes are exact. The position and matched normal
errors are $O(h^{q+1})$ and $O(h^q)$ by Taylor subtraction.

Take an interior abscissa where $e=f_h(x)-f(x)>0$, exchanging
the two sides by reflection if necessary. Such a nonzero error
occurs on every interval. The point
$Y=(x,f(x)+3e/4,e/4)$ lies on the approximate minus face.
The true plus face contains $(x,f(x)+e/2,e/2)$ at distance
$e/\sqrt8$ from $Y$. Every point of the true minus face has
$y-f(x)\le0$, so its distance from $Y$ is at least $3e/(4\sqrt2)$
since $(x,y,z)\mapsto y-f(x)$ is $\sqrt2$-Lipschitz. The strict gap persists on
an open patch. All nearest points there lie on the opposite face,
whose unit normal differs by a fixed positive amount in the
$y$ component. This local example explains the use of the
distance to $S$ in the proof.
\section{Nested reference meshes with two refinement levels}\label{sec:fitrefine}

The first step is a subdivision of a single simplex.
Section~\ref{sec:polynomial} uses it once for each background.
We then iterate it to prove \eqref{eq:fitmesh}--\eqref{eq:fitinput}.
The boundary
needs the fine level $r_J$ for accuracy. The instability example
needs a simplex at the coarser level $m_J$ to control the physical
maximum diameter. At each step we reserve just one simplex for
future insertions. Its interior can be triangulated freely because
the preceding mesh has no faces there.

\subsection{Two prescribed simplices inside one simplex}
Use the ordered coordinates of Section~\ref{sec:assembly} on a
simplex strictly inside the affine core. In these fixed affine
coordinates it is
\[
 P=\{0\le x_1\le\cdots\le x_d\le1\},\quad
 p=(1,\ldots,d)/(d+1).
\]
The coordinate change here describes the triangulation only.
We make all similarity insertions in physical coordinates.
Write $\mathbf1=(1,\ldots,1)$ and set
\[
 P_m=p+2^{-m}(P-p),\qquad
 Q_m=p+2^{-m}(2\mathbf1+P-p).
\]
The $Q_m$ have disjoint closures even for consecutive integer
levels, since $(3-p_1)/2<2-p_1$ in the first coordinate relative
to $p$. For all large $m$ they lie inside $P$. They accumulate
only at $p$.

\begin{lemma}\label{lem:step}
Let $b\ge a\ge a_0(d)$ be integers. There is a uniformly
shape-regular subdivision of $P$ with the level-$b$ ordered
boundary grid, containing $P_a$ and $Q_a$ as whole simplices,
with diameters between $c2^{-b}$ and $C2^{-a}$.
\end{lemma}
\begin{proof}
First fit a grid in an inner half-size copy. Set
$N=2^{a-1}$, $z_j=\lfloor(N-1)p_j\rfloor$ and
\[
 o=p+\left(p-\frac{z+p}{N}\right),\qquad P(\lambda)=o+\lambda(P-o).
\]
Then $|o-p|\le\sqrt d/N$, so $o$ has uniform clearance from
every facet for large $a$. On $P(1/2)$ take the image of the
level-$(a-1)$ ordered grid. The two cells of the original grid
$(z+P)/N$ and $(z+2\mathbf1+P)/N$ exist since the $z_j$ are
strictly increasing and $z_d+3\le N$ for large $N$.
Under $x\mapsto(o+x)/2$ their images are exactly $P_a,Q_a$.
The small adjustment of $o$ makes their positions independent of
the earlier history.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.57cm,y=0.57cm,font=\small]
 \foreach \u/\v in {0/0,8/0,0/8}{
   \draw[ink!50] (3,2)--(\u,\v);
 }
 \foreach \r in {0.5,0.5625,0.625,0.6875,0.75,0.8125,0.875,0.9375,0.973214,0.991071,1}{
  \draw[ink!60,thin] ({3*(1-\r)},{2*(1-\r)})--++({8*\r},0)--++({-8*\r},{8*\r})--cycle;
 }
 \draw[thick] (0,0)--(8,0)--(0,8)--cycle;
 \filldraw[fill=ink!7,draw=ink,thick] (1.5,1)--(5.5,1)--(1.5,5)--cycle;
 \fill[ink] (2.666667,2.666667) circle(2pt) node[left] {$p$};
 \fill (3,2) circle(1.8pt) node[below right] {$o$};
 \node at (4,-.8) {Transition layers};
 \begin{scope}[xshift=65mm]
  \foreach \i in {1,...,7}{
   \draw[black!40,thin] (\i,0)--(\i,{8-\i}) (0,\i)--({8-\i},\i) (\i,0)--(0,\i);
  }
  \draw[ink,thick] (0,0)--(8,0)--(0,8)--cycle;
  \filldraw[fill=ink!35,draw=ink,thick] (2,3)--(3,3)--(2,4)--cycle;
  \filldraw[fill=orange!50,draw=orange!80!black,thick] (4,1)--(5,1)--(4,2)--cycle;
  \fill[ink] (2.33333,3.33333) circle(1.6pt);
  \draw (2.65,3.35)--(4.8,4.7) node[right] {$P_a$};
  \draw (4.65,1.35)--(6.5,2.5) node[right] {$Q_a$};
  \node at (4,-.8) {Enlarged inner triangle};
 \end{scope}
\end{tikzpicture}
\caption{The step $a=4$, $b=6$ in the plane, drawn in coordinates
$(x_1,1-x_2)$. Only the layer outlines are shown on the left.
The inner grid on the right reserves $P_a$ for the next step
and uses $Q_a$ for the current insertion.}
\label{fig:fitstep}
\end{figure}
Figure~\ref{fig:fitstep} illustrates the two cells.
It remains to reach $P(1)$ with the required trace. Use copies
$P(\lambda)$ with the following radii and face grids.
\begin{enumerate}[nosep]
\item From $1/2$ to $1-2^{-a}$ use $2^{a-1}-1$ layers of thickness
$2^{-a}$, retaining face level $a-1$ on each copy.
\item In the remaining interval use $L=b-a+1$ layers. In layer
$j=1,\ldots,L$ increase the radius by
$2^{-a}2^{-j}/(1-2^{-L})$ and the face level from $a+j-2$
to $a+j-1$.
\end{enumerate}
The radii end at one and the final level is $b$. Over each inner
face simplex form the convex frustum to its homothetic outer copy.
Prescribe the two base grids and triangulate lateral faces in
increasing dimension by coning from vertex averages, then cone
each frustum. This is the coning rule of Section~\ref{sec:response}.
The outer base has either the same grid or one extra level.
Adjacent frusta induce identical subdivisions on their shared
lateral faces.

In each layer the radius increment is comparable to the tangential
grid size. The component of every radial vector $x-o$, $x$ on
a facet of $P$, along its facet normal is bounded below in modulus
by the clearance of $o$. After scaling by the grid size, all bases
thus have bounded shape, with bounded relative translations and
uniformly positive separation, also on all lateral subfrusta.
The normalized configurations lie in a compact family of
nondegenerate frusta. Their vertex averages have uniformly positive
relative clearance. Induction on dimension gives uniform shape
of the cones and the asserted diameter bounds.
\end{proof}

\subsection{Refinement and the minimum diameter}
Initially reserve $P_0=P$. At step $J$ put
$a=m_J-m_{J-1}$, $b=r_J-r_{J-1}$. Refine all cells outside
$P_{m_{J-1}}$ by $b$ ordered levels. The new interface size is
comparable to
\[
 \tau_J=2^{-m_{J-1}-b},\qquad
 \delta_J\le\tau_J\le t_J .
\]
Apply Lemma~\ref{lem:step} scaled to the reserved simplex.
This matches its boundary exactly and leaves $P_{m_J}$ available
for the next step. In $Q_{m_J}$ insert the depth-$D_J$ construction
of Section~\ref{sec:assembly}, keeping every outer facet whole.
All steps are simplicial subdivisions of the preceding mesh.

To see that the orders agree, choose vertex heights on $P$
in the required order and linearly independent over $\mathbb Q$.
Extend them to the initial complex as in Section~\ref{sec:layer}.
All transition vertices have rational barycentric coordinates in
$P$, including the coning points. Use the original affine height
there, giving distinct heights at distinct such vertices. The
homothetic copies inherit the same order. Only the interior
vertices of an insertion require new generic heights. Subsequent
ordered refinements use the inherited piecewise affine height.
Thus the exterior induces the specified face grid at each step
and in the prisms it gives precisely the direct level-$r_J$ grid.

An element created inside $P_{m_{i-1}}$ at step $i$, outside $P_{m_i}$,
has diameter at least $c\tau_i$ in the transition or
$c t_i\rho_0^i$ in the insertion, and at most $Ct_i$ in both.
Here $t_i=2^{-m_i}$ denotes the coarse mesh scale.
Its descendants gain a factor comparable to $2^{-(r_J-r_i)}$
by one comparison with the creation simplex. The same argument
starts at level zero for the original exterior cells. As $r_i-m_i$
is nondecreasing, transition descendants have diameter at least
$c\tau_i2^{-(r_J-r_i)}=c\delta_J 2^{r_{i-1}-m_{i-1}}\ge c\delta_J$.
The upper bound follows from $t_i2^{-(r_J-r_i)}\le t_J$. Hence
\begin{equation}\label{eq:fitpast}
 h_{\min,J}\ge c\delta_J
       \min\left\{1,\min_{1\le i\le J}2^{r_i-m_i}\rho_0^i\right\}
       \ge c\delta_J\rho_0^J,\qquad h_{\max,J}\le C t_J .
\end{equation}
All comparisons pass to physical diameters by the uniform metrics.
The reserved simplex gives the reverse maximum bound. The same
one-time comparison gives uniform shapes. Finally the whole local
test is supported inside $Q_{m_J}$ and the exterior is unrestricted
in \eqref{eq:react}. Applying \eqref{eq:placed} at the physical
scale $t_J$ proves \eqref{eq:fitinput}. A fixed compact subset of
the interior of the core contains the original $P$ and hence all
these sites.

\subsection{Other regularity and grading choices}\label{sec:weakerfit}

The proof separates the cost of resolving the boundary from the
cost of the interior insertion. We record the resulting variants
of Theorem~\ref{thm:mixed}, always with the same two seam conditions.
The table gives sufficient ranges for the full position and normal
orders and strong instability, including lifted nesting.
\begin{center}
\begin{tabular}{@{}lll@{}}
\hline
Regularity on each piece & Geometry degree & Grading exponent\\
\hline
$C^{q,1}$ & $q\ge1$ & $\nu>1$\\
$C^{q,\alpha}$, $0<\alpha<1$ & $q\ge1$ & $\nu>q/(q-1+\alpha)$\\
$C^{q-1,1}$ & $q\ge2$ & $\nu>q/(q-1)$\\
$C^q$ & $q\ge2$ & $\nu\ge q/(q-1)$\\
\hline
\end{tabular}
\end{center}
For $C^{q,1}$ one may take $r_J=m_J$. In the next two rows the
interpolation bound $b(\delta)$ can be taken to be $C\delta^\lambda$,
with $\lambda=q-1+\alpha$ or $q-1$, respectively. For the latter
use Taylor subtraction through order $q-1$ with Lipschitz highest
derivatives. This gives value and gradient remainders of orders
$\delta^q$ and $\delta^{q-1}$ and the required $q$th derivative
bound for the interpolant by polynomial scaling. The normals on
each piece are Lipschitz in this case. In both rows choose
$q/\lambda<s<\nu$ and $r_J=\lceil sm_J\rceil$. The proof in
Section~\ref{sec:fitproof} applies with the harmless rounding factor
two in the minimum estimate.

\paragraph{The endpoint for $C^q$.}
Set $p=q/(q-1)$. Now $b(\delta)=o(\delta^{q-1})$.
For $\nu>p$ the preceding argument works with $\lambda=q-1$.
For $\nu=p$ put $\kappa=\log_2(1/\rho_0)$ and take
\[
 m_J=N+MJ,\qquad r_J=\lceil p m_J-A\rceil,\qquad J\ge1 .
\]
Choose $M\ge a_0$ with $(p-1)M>\kappa$ and the same energy bound
as before. For $A\ge0$ and $(p-1)N\ge A$ we have
$r_i-m_i\ge\kappa i$ at every positive stage. Equation~\eqref{eq:fitpast}
gives $h_{\min,J}\ge c\delta_J$, hence
$h_{\min,J}/h_{\max,J}^p\ge c'2^{A-1}$. First take $A$ large
enough for $\Lambda$, then increase $N$. For this fixed $A$,
$b(\delta_J)/t_J^q\to0$ as $m_J\to\infty$, so the geometry constants
remain structural. Starting at $m_0=r_0=0$ is essential here.
This argument uses the vanishing modulus of the $q$th derivatives.

\paragraph{Choosing the minimum diameter.}
More generally, for $r_J=\lceil s m_J\rceil$ with $s\ge1$
and $m_J=N+MJ$, $N\ge0$, \eqref{eq:fitpast} gives
\[
 h_{\min,J}\ge c\min\{\delta_J,t_J\rho_0^J\}.
\]
Indeed the exponents $r_i-m_i-\kappa i$ differ by less than one
from the affine function $(s-1)N+((s-1)M-\kappa)i$.
Its minimum on $[0,J]$ is attained at an endpoint.
In particular, for $s>1$ a sufficiently large slope $M$ gives
$h_{\min,J}\ge c\delta_J$. The construction in
Section~\ref{sec:fitproof} uses the weaker bound in \eqref{eq:fitmesh}
so that the boundary levels can be fixed before grading.

\paragraph{Favorable scales on several pieces.}
For a piecewise $C^q$ presentation, including $q=1$, one also
obtains all $\nu>1$ under the lower density condition of
Appendix~\ref{sec:favorable}. Use the common augmented modulus
of the $q$th derivatives of the finitely many parameter maps.
Formula \eqref{eq:prismfit} bounds the volume modulus by
$C(\omega(Ct)+t)$ by composition on each fixed piece.
Choose $1<s<\nu$ and $0<\epsilon<1$ with $s(q-\epsilon)>q$.
Choose successive indices in $\mathcal G_\epsilon$ greedily,
with gaps at least $L$, starting sufficiently late. Add the same
fixed offset to each to absorb the dilation in $\omega(Ct)$,
calling the results $r_J$. At most $L$ good integers are used
or skipped per selection after the start, so positive lower
density gives $r_J=O(1+J)$. Set $m_J=\lfloor r_J/s\rfloor$.
Then $b(\delta_J)\lesssim 2^{-(q-\epsilon)r_J}=o(t_J^q)$.
Take $L$ sufficiently large that the increments satisfy the
hypotheses of Lemma~\ref{lem:step}, the coarse increments meet
the energy requirement and $(1-1/s)L\ge\kappa$.
Starting with $r_1\ge L$ gives $r_i-m_i\ge\kappa i$.
Thus $h_{\min,J}\ge c\delta_J$ and $\nu m_J-r_J\to\infty$.
Increasing the first threshold enforces the multiplier $\Lambda$.
This last selection gives the fixed inputs on each chosen family
in $d\ge3$ without asserting a common input before grading.

\end{document}